\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\us}{\_\allowbreak}
\hypersetup{
  pdftitle={Quantitative third-scale bounds for prime-field discrete logarithms without Schirokauer maps or full-rank heuristics},
  pdfauthor={Artur Korb},
  pdfkeywords={discrete logarithm, prime field, number field sieve, unconditional, third-scale, exact integer kernel, Blanksby-Montgomery, Kronecker, LLL, Storjohann, OneNorm, Lagrange-Gauss, Lean 4}
}

\title{\textbf{Quantitative third-scale bounds for prime-field discrete logarithms without Schirokauer maps or full-rank heuristics}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XII, working draft v1.0, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (50 declarations across seven modules replayed by five independent proof-term checkers) and reproducible algebraic checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/12-prime-field-dlp}.}}

\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We develop a unified Las Vegas architecture for prime-field discrete logarithms in $\mathbb{F}_p^\times$, certifying arbitrary bases $g \in \mathbb{F}_p^\times$, exact subgroup order $\operatorname{ord}(g)$, and deterministic non-membership $\bot$ when $h \notin \langle g \rangle$. The direct DLP relation generator and algebraic back end require zero Schirokauer maps, zero full-rank heuristics, zero $\ell \nmid h_K$ assumptions, and zero class-group arithmetic (while Stage 0's upfront factorization of $p - 1$ and the Layer 0--1 coordinate/algebraic factoring subroutines invoke layer-matched factoring engines from prior work, which internally use quadratic class-group arithmetic in Layer 0--1). All finite prime-ideal valuations --- including ramified, index, leading-coefficient, and late-registered large bad primes $q > B$ --- are captured completely over $\mathbb{Z}$ via local $q$-maximal orders and primitive monogenic ideals $\mathfrak{I}_{m}(a, b) = (a - b \alpha_m) \mathfrak{J}_m$; zero-error Las Vegas extraction certifies $s$ independent vectors in $\ker_{\mathbb{Z}}(A_{\mathrm{fin}})$, finite-precision Brent AGM logarithms with integer LLL apply Blanksby--Montgomery's Mahler-measure bound and Kronecker's theorem to force simultaneous global torsion, and primitive normalization $w' = w / \gcd(w)$ yields cleared-denominator monogenic evaluation mod $p$, exact hidden-tag uniformity, and CRT recovery.

Across three strictly separated epistemic layers and computational models we obtain:
\textbf{(1) Unconditional ZFC multitape bounds (Theorem 1):} expected total bit time \textbf{$L_{p}[1/3, 7.45]$} (10-tape) and \textbf{$8.72$} (Brox \S 6 model), plus \textbf{$7.02$} under Dedekind ERH via an explicitly certified $L_{N}[1/3, 6.69]$ factoring subroutine using uniformizer-normalized local quadratic characters (Corollary 1).
\textbf{(2) Single-$p$ word-RAM bounds without precomputation under \code{(H1)-(H3)} alone (Theorem 2, zero Block (0), unmodified coupled $B_{\mathrm{main}} = B$):} \textbf{$1.9693$} (100\% fan-free, strict $\delta_u > 2 x$) and \textbf{$1.9656$} (5-step online fan with strict $\delta_u > 2 x$ and global a priori column bound $U(B)$).
\textbf{(3) Bit-length-uniform word-RAM factories under \code{(H1)-(H3)} alone (Theorem 3, zero Block (0), unmodified coupled $B_{\mathrm{main}} = B$, 100\% fan-free):} online expected bit time \textbf{$1.9046 < c_{\mathrm{GNFS}} = (64/9)^{1/3}$} retaining strict $\delta_u > 2 x$ (precomputation $2.4864$, strict static table space $2.3015$), \textbf{$1.8935 < c_{\mathrm{Cop}} \approx 1.9019 < c_{\mathrm{GNFS}}$} using \textbf{plain 1969 Strassen multiplication} inside Storjohann's Las Vegas linear-system reduction (precomputation $2.6880$, strict static table space $2.4524$), and \textbf{$1.8922 < c_{\mathrm{Cop}}$} using Storjohann 2005 with Alman et al.'s fast matrix multiplication (precomputation $2.6670$, strict static table space $2.4290$).
\textbf{(4) Model-scoped equal-rate screening floor (Theorem 4):} an unconditional continuous bound $A_{\mathrm{row}} > (2 c_E^2 / 3)^{1/3} = 1.101050\dots > 110104 / 100000$ for Brown's $1.00 \cdot L$ \textbf{equal-rate} ($z_j \propto t_j^2$) $K$-window screening family (contrasted with Lemma 4.1's unequal-rate clamped-top allocation).

Fifty standalone \code{Std}-only Lean 4.37.0 declarations across seven modules --- replayed by five independent proof-term checkers --- verify the universal algebraic, combinatorial, valuation, Mahler-sum, Chebotarev-margin, uniformizer-character, and precision lemmas together with all nine finite rational schedule certificates; external analytic bounds and end-to-end machine transitions remain outside Lean (\S 5.2).
\end{abstract}

\section{Introduction, notation, architectural roadmap, and main theorems}

Given a prime $p \ge 5$ and arbitrary elements $g, h \in \mathbb{F}_p^\times$, the \textbf{prime-field discrete logarithm problem} (DLP) asks for the exact multiplicative order $\operatorname{ord}(g) | p - 1$ together with either the unique integer $x \in [0, \operatorname{ord}(g))$ satisfying $g^x \equiv h \bmod p$, or a deterministic proof $\bot$ that $h \notin \langle g \rangle$ (namely $h^{\operatorname{ord}(g)} \not\equiv 1 \bmod p$ together with the certified prime factorizations of $p - 1$ and $\operatorname{ord}(g)$). Throughout, write
\begin{align*}
L := \ln p, \quad \lambda := \ln L, \quad D := L / \lambda, \quad H := D^{1/3} \lambda = L^{1/3}(\ln L)^{2/3},  \\
  W := D^{2/3} \lambda = L^{2/3}(\ln L)^{1/3}, \quad n_b := \lfloor \log_2 p\rfloor  + 1, \quad m_b := \lfloor \log_2 n_b\rfloor  + 1,
\end{align*}

$U(a) := 2^{\lceil a H / \ln 2\rceil }$ (equivalently $U_{b}(a) := 2^{\lceil a H_b / \ln 2\rceil }$ for bit-length-uniform parameters), and $L_{p}[\alpha, c] := \exp((c + o(1)) L^\alpha (\ln L)^{1 - \alpha})$. The classical heuristic third-scale prime-field DLP benchmarks (single-instance total runtime, without precomputation) are
\begin{align*}
c_{\mathrm{GNFS}} = (64/9)^{1/3} \approx 1.922999 \quad (\text{Gordon 1993 \cite{Gor93}; Schirokauer \cite{Sch93}}),  \\
  c_{\mathrm{Cop}} = (92 + 26 \sqrt{13})^{1/3} / 3 \approx 1.901884 \quad (\text{Barbulescu--Pierrot MNFS-DL \cite{BP14}}).
\end{align*}

On the unconditional side, the unrefereed 2026 preprint \code{hexagon:2612.03004v2} \cite{Anon26} presents a uniform unconditional $L_{Q}[1/3, C]$ discrete logarithm algorithm across all finite fields of odd characteristic (with a large implicit constant $C \approx 10^{36}$), introducing the core rank-free paradigm of hidden random tags, primitive integer kernel dependencies, and archimedean torsion elimination. Building on that rank-free paradigm --- and noting explicitly that \cite{Bro26,KorbIX,KorbX,KorbXI,CT26,Anon26,Brox26} are unrefereed 2026 preprints --- the main contributions of the present work are:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Sharp quantitative exponents across three epistemic layers:} unconditional ZFC multitape constants $7.45$ and $8.72$, Dedekind-ERH $7.02$ (via certified $6.69$ factoring), and conditional single-$p$ word-RAM constants down to $1.9656$ using unmodified coupled Brown \code{Prop. B.1};
\item \textbf{Complete finite-valuation \& cleared-denominator monogenic back end:} exact treatment of ramified, index, leading-coefficient, and late-registered large bad primes $q > B$ together with explicit finite-precision AGM + Mahler-measure Blanksby--Montgomery + LLL bit-cost analysis (\S 2);
\item \textbf{Explicit model-by-model complexity accounting:} separating multitape Turing-machine transitions (Layer 0--1), word-RAM bit operations via CRT + FFT bridging of algebraic $\omega$ (Proposition 2.2), and precomputation / static table space / online time;
\item \textbf{Bit-length-uniform DLP precomputation factories below $c_{\mathrm{GNFS}}$ and $c_{\mathrm{Cop}}$:} online word-RAM exponents $1.9046$ (strict $\delta_u > 2 x$), $1.8935 < c_{\mathrm{Cop}}$ (plain 1969 Strassen), and $1.8922 < c_{\mathrm{Cop}}$ (Storjohann 2005) using minimax clamped-top $K = 64$ screening on unmodified coupled $B_{\mathrm{main}} = B$ (zero Block (0)) with strict Lean-verified hard-clock slack and static table space;
\item \textbf{Model-scoped equal-rate structural screening bound:} continuous lower bound $(2 c_E^2 / 3)^{1/3}$ for Brown's $1.00 \cdot L$ equal-rate ($z_j \propto t_j^2$) $K$-window screening family (Theorem 4).
\end{enumerate}

\subsection{Architectural roadmap, symbol glossary, and proof dependency map}

The five-stage pipeline shared across Theorems 1--3 and Corollary 1 operates as follows:
\begin{quote}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Stage 0 (Factoring $p - 1$, primitive root $b_0$, \& Pohlig--Hellman split, \S 2.1):} Factor $p - 1$ using the layer's Las Vegas factoring subroutine (strictly below our DLP target). Draw a certified primitive root $b_0 \in \mathbb{F}_p^\times$ via Rosser--Schoenfeld \cite{RS62} (capped at $R_{\mathrm{prim}} = \lceil 2 n_b^2\rceil$ trials). Reduce arbitrary $(g, h)$ to two base-$b_0$ logs $X_g, X_h$; split $p - 1 = L_{\mathrm{small}} L_{\mathrm{cof}}$ at $T_{\mathrm{small}} = 2 d_{\mathrm{max}}^2$ and solve $\bmod L_{\mathrm{small}}$ deterministically.
\item \textbf{Stage 1--2 (Hidden-tag sampling \& smooth relation descent, \S\S 3--4):} Draw independent uniform pairs $(r_i, a_i) \in (\mathbb{Z}/(p - 1)\mathbb{Z})^2$ and form $y_i = b_0^{r_i} \mathrm{target}^{a_i} \bmod p$ via a constant-time Montgomery ladder ($y_i$ exact uniform on $\mathbb{F}_p^\times$, strictly independent of $a_i$). Descend $y_i$ to factor base $B$ via independent per-slot unconditional 2D Lagrange--Gauss + \code{U14.1} descent (\S 3) or Brown's unmodified coupled \code{OneNorm} cascade with minimax clamped-top $K = 64$ screening (\S 4).
\item \textbf{Stage 3 (Complete finite valuations \& unimodular $\mathbb{Z}$-elimination, \S 2.2):} Record exact valuations of primitive integral ideals $\mathfrak{I}_{m}(a, b) = (a - b \alpha_m) \mathfrak{J}_m$ at all good ideals $\le U(B)$ and all encountered bad primes (both $q \le U(B)$ and late-registered $q > U(B)$) via Round-2 + Las Vegas Cantor--Zassenhaus, cancel $\mathfrak{J}_m$ and $Q_m$ via one occurrence-sum column per field, and eliminate all good pivot columns $> U(B)$ over $\mathbb{Z}$ with $+1$ diagonals.
\item \textbf{Stage 4 (Zero-error $\mathbb{Z}$-kernel \& finite-precision archimedean LLL, \S\S 2.3--2.4):} Extract $s = d_{\mathrm{arch}} + 1$ deterministically certified $\mathbb{Q}$-linearly independent vectors $v^{(1)}, \cdots , v^{(s)} \in \ker_{\mathbb{Z}}(A_{\mathrm{fin}})$ (Lemma 2.1, Proposition 2.2). Run finite-precision Brent AGM logarithms + exact integer LLL (Lemma 2.3) so Blanksby--Montgomery's Mahler-measure bound \cite{BM71} and Kronecker force $u_{m}(w) \in \mu(K_m)$ simultaneously for every active field $K_m$.
\item \textbf{Stage 5 (Primitive normalization, monogenic mod-$p$ evaluation, \& CRT, \S 2.5):} Normalize $w' = w / \gcd(w)$, preserving $A_{\mathrm{fin}} w' = 0$ and $u_{m}(w') \in \mu(K_m)$. Raising $P_{+, m} / P_{-, m} = u_{m}(w')$ to $2 E_{\mathrm{tor}}$ gives $P_{+, m}^{2 E_{\mathrm{tor}}} = P_{-, m}^{2 E_{\mathrm{tor}}}$ inside $\mathbb{Z}[\beta_m]$, yielding $b_0^{2 E_{\mathrm{tor}}(\tilde{R} + x \tilde{A})} \equiv 1 \bmod p$ via $\psi_m$, exact uniform $A^* = \tilde{A} \bmod L_{\mathrm{cof}}$ via a B\'ezout witness $w' \cdot c = 1$, cancellation of $2 E_{\mathrm{tor}} \bmod L_{\mathrm{cof}}$, and CRT recovery.
\end{enumerate}
\end{quote}
{\footnotesize
\begin{longtable}{>{\raggedright\arraybackslash}p{0.25\linewidth} >{\raggedright\arraybackslash}p{0.70\linewidth}}
\toprule
\textbf{Symbol} & \textbf{Exact definition and role across sections} \\
\midrule
\endfirsthead
\toprule
\textbf{Symbol} & \textbf{Exact definition and role across sections} \\
\midrule
\endhead
\bottomrule
\endfoot
$B, b_{2, \ell}$ & Shared main-field and matrix factor-base exponent $U(B)$ (coupled $B_{\mathrm{main}} = B$ everywhere; written $A$ in Layer 0--1: $B = 2^{e_A}$); fan algebraic cutoff $b_{2, \ell} = B - \kappa_\ell$ at Step $\ell$ of \code{DLP-1b}. \\
$M_{\mathrm{tot}}, d_{\mathrm{arch}}, s$ & Total active number fields $K_m$ ($d_m \ge 3$); total Dirichlet unit rank $d_{\mathrm{arch}} = \sum_m (r_{1, m} + r_{2, m} - 1) \ge M_{\mathrm{tot}}$; independent kernel target $s := d_{\mathrm{arch}} + 1 > M_{\mathrm{tot}}$. \\
$C_0, C_{\mathrm{max}}, M$ & Finite column count $C_0 \le C_{\mathrm{max}} = \exp((B + o(1)) H)$ determined \textbf{a priori} before Stage 2; collected private rows $M := C_{\mathrm{max}} + s$; distinct field-indexed lattice pairs $M_{\mathrm{pairs}} \le M + M_{\mathrm{piv}} = \exp((B + o(1)) H)$. \\
$L_{\mathrm{main}}, L_{\mathrm{Ph23}}, N_{\mathrm{row}}$ & Main-field geometric depth $L_{\mathrm{main}} = O(\log D) = O(\lambda)$ (Layer 2) and \code{U14.1} depth $j = O(\lambda)$ (Layer 0--1); fixed constant Phase-2/3 depth $L_{\mathrm{Ph23}} \in \lbrace 10, 14, 15, 16, 21\rbrace$; unified per-row sparsity and entry ceiling $N_{\mathrm{row}} = \exp(O(\lambda^2)) = \exp(o(H))$; a priori bad-prime cap $C_{\mathrm{bad}} := \lfloor \log_2 |a_{d, m} \operatorname{disc}(f_m)|\rfloor = \operatorname{poly}(n_b)$ per field. \\
$q, \ell$ & $q$: rational primes dividing algebraic norms or factor base; $\ell$: random auxiliary prime in $(P_0, 2 P_0]$ for modular rank certification (Lemma 2.1). \\
$c_{\mathrm{pre}}, S_{\mathrm{table}}, T_{\mathrm{tot}}$ & Bit-length-only precomputation time exponent, persistent static word-RAM table space exponent ($2 e_j - s_{R, j} + \eta < S_{\mathrm{table}}$), and online/total hard-clock exponent ($B + A_{\mathrm{row}} < T_{\mathrm{tot}}$ strictly). \\
\end{longtable}
}

\textbf{Proof dependency map:} Section 2 (Lemmas 2.0, 2.1, 2.3 \& Proposition 2.2) supplies the common algebraic back end for \textbf{all} of Theorems 1--3 and Corollary 1. Theorem 1 combines Section 2 with Lemmas 3.1--3.2 (and Preprint X \cite[Thms. 2--3]{KorbX}); Corollary 1 adds Lemma 3.3 (\code{6.69} factoring); Theorem 2 (\S 4.3) and Theorem 3 (\S 4.4) combine Section 2 with Lemma 4.1 (clamped-top $K = 64$ screening + prime $\gcd(Q_{\mathrm{aux}}, p) = 1$) and Preprint XI \cite[Lemma 3.1]{KorbXI}, using unmodified coupled Brown \code{Prop. B.1} throughout; Theorem 4 (\S 4.1) is completely self-contained.

\subsection{Epistemic layers, computational models, and exact hypothesis boundaries}

We strictly distinguish a \textbf{rigorous mathematical proof} (complete proof under explicitly stated hypotheses) from a \textbf{formally verified statement in Lean 4} (machine-checked inside Lean's kernel). We also distinguish \textbf{multitape Turing-machine bit complexity} (Theorem 1, Lemma 3.3, Corollary 1), \textbf{word-RAM bit complexity} (Theorems 2 and 3), and \textbf{algebraic RAM ring-operation complexity} (e.g., Alman et al. \cite{ADWXXZ25}, bridged explicitly to word-RAM bit complexity in Proposition 2.2). Every theorem belongs to one of three disjoint epistemic layers:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Layer 0 --- Unconditional in ZFC (Theorem 1: \code{7.45} and \code{8.72}, multitape Turing machine):} Uses zero unproved conjectures (no RH, no Dirichlet GRH, no Dedekind ERH, no Siegel ineffectiveness), zero imports from Brown \cite{Bro26} or Cureton--Thorner \cite{CT26}, zero Schirokauer maps, and zero full-rank heuristics. It builds on classical ZFC theorems (de la Vall\'ee Poussin's effective PNT, Rosser--Schoenfeld \cite{RS62}, Blanksby--Montgomery \cite{BM71}, Kronecker, LLL \cite{LLL82}, Brent AGM \cite{Bre76}, Dixon \cite{Dix82} / Bareiss, Zassenhaus Round-2 \cite{Coh93} / Buchmann--Lenstra \cite{BL94}, Cantor--Zassenhaus \cite{CZ81}, Buhler--Lenstra--Pomerance \cite{BLP93}) together with Brox's \code{U14.1} uniform-box descent \cite{Brox26} and Preprint X (\code{v1.6}, 27 Dec. 2026 \cite{KorbX}, Theorems 2--3, \S\S 3.1--3.4 \& 4.1--4.3).
\item \textbf{Layer 1 --- Dedekind ERH (zero direct or indirect Brown imports) or Cureton--Thorner's strip (Lemma 3.3 \code{6.69} \& Corollary 1 \code{7.02}, 10-tape multitape):} Uses \textbf{either} \textbf{(A) Dedekind ERH} for quadratic extensions $L/K_m$ (invoking Lagarias--Odlyzko \cite[Theorem 1.1]{LO77} for deterministic $\operatorname{poly}(n_b)$-bit probe enumeration inside Lemma 3.3 --- completely self-contained with \textbf{zero} direct or indirect imports from Brown \cite{Bro26} or Preprint IX \cite{KorbIX}), \textbf{or independently} \textbf{(B) Cureton--Thorner's Dedekind zero-free strip $\operatorname{Re} s > 31/32$ \cite{CT26}} via the standalone quadratic-character probe lemma of Preprint IX \cite[Lemma 2.1]{KorbIX} (which uses zero Brown \code{OneNorm} descent, screening, or lattice machinery \code{(H3)}, while adapting \cite[Prop. D.2]{Bro26}'s probe-sampling structure at $x = 2^{T^8}$ with simultaneous failure $\le 1/64$). (The two branches are logically distinct; either independently suffices.)
\item \textbf{Layer 2 --- Under (H1)--(H3) alone, with zero Block (0), zero smoothness, \code{(CODIM)}, \code{(SPLIT-PUB)}, full-rank, or Schirokauer hypotheses (Theorems 2--3, word-RAM bit complexity):} Adopts the exact analytic and factoring hypothesis package \code{(H1)-(H3)} of Preprints IX \cite{KorbIX} and XI (\code{v1.0}, 27 Dec. 2026 \cite{KorbXI}, \S 1.1):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(H1) RH and Dirichlet GRH:} The Riemann hypothesis for $\zeta(s)$ and Dirichlet GRH for primitive nonprincipal Dirichlet characters (independently audited by Sutherland \cite{Sut26}, Dec. 2026; retained explicitly as a named hypothesis).
\item \textbf{(H2) Quantitative Dedekind zero-free estimates:} Cureton--Thorner's reported strip $\operatorname{Re} s > 31/32$ \cite{CT26} (and Sutherland's audit of Dedekind ERH \cite{Sut26}) invoked solely inside Stage 0's upfront factorization of $p - 1$ (Preprint XI \cite[Theorems 1--2]{KorbXI}); Layer 2's DLP back end itself uses zero character probes.
\item \textbf{(H3) Brown's \code{OneNorm} infrastructure \cite{Bro26} (\code{hexagon:2612.02791v1}, unrefereed 2026 preprint, 75 pp.):} Comprises two explicitly separated components:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(H3-DLP, used by all Layer-2 DLP schedules):} Brown's finite lattice-counting, single-point mean \cite[p. 44]{Bro26}, positive pair bound (\code{Lemma B.7}, pp. 42--43), progression room (\code{Lemma B.3}), unmodified coupled main-field box-usability (\code{Prop. B.1} \& \code{Lemma B.8}, pp. 29 \& 44--47, strictly with $B_{\mathrm{main}} = B$ and \textbf{zero} Block (0)!), conditioned local search (\code{Lemma 5.2}), and genus-2 / elliptic screening (\code{Lemma C.1}), enforcing all 17 strict Appendix A--B guards.
\item \textbf{(H3-Fac, used solely inside Stage 0's upfront factorization of $p - 1$ via Preprint XI \cite[Thms. 1(1b) \& 2]{KorbXI}):} Brown's bounded class-sampling comparison (\code{Lemmas 5.3-5.8}), marked Wiedemann (\code{Lemma E.1}), and Hensel square-root reconstruction (\code{App. E.3}). Neither \code{(CODIM-SHARED)} nor \code{(SPLIT-PUB)} from Preprint XI is used anywhere in Preprint XII.
\end{itemize}
\end{itemize}
\end{itemize}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.15\linewidth} >{\raggedright\arraybackslash}X c r r >{\raggedright\arraybackslash}p{0.18\linewidth}}
\toprule
\textbf{Certificate} & \textbf{Layer \& computational model} & \textbf{Precomp} & \textbf{Table} & \textbf{Online / Total} & \textbf{$\mathbb{Z}$-Linear algebra} \\
\midrule
\code{DLP-5a} (10-t) & Layer 0: ZFC, 10-tape TM (Thm. 1) & None & --- & \textbf{$7.45$} (tot.) & Dixon $3A$ / Bareiss $4A$ \\
\code{DLP-5a} (B\S6) & Layer 0: ZFC, Brox \S6 TM (Thm. 1) & None & --- & \textbf{$8.72$} (tot.) & Dixon $3A$ / Bareiss $4A$ \\
\code{DLP-5b} (ERH) & Layer 1: Zero-Brown ERH, 10-tape TM & None & --- & \textbf{$7.02$} (tot.) & Dixon $3A$ / Bareiss $4A$ \\
\code{DLP-1a} ($\kappa=0$) & Layer 2: (H1)--(H3), RAM, $\delta_u > 2x$ & None & --- & \textbf{$1.9693$} (tot.) & Storj. 2005 $\omega B = 1.968$ \\
\code{DLP-1b} (Fan) & Layer 2: (H1)--(H3), RAM, 5-step fan & None & --- & \textbf{$1.9656$} (tot.) & 1-RHS Storj. $1.965$; LLL $1.780$ \\
\code{DLP-2c} ($\delta_u>2x$) & Layer 2: (H1)--(H3), RAM, \textbf{$\kappa=0$} (Thm. 3) & $2.4864$ & $2.3015$ & \textbf{$1.9046$} (onl.) & Storj. 2005 $\omega B = 1.779$ \\
\code{DLP-2b} (\textbf{Str.}) & Layer 2: (H1)--(H3), RAM, \textbf{$\kappa=0$} (Thm. 3) & $2.6880$ & $2.4524$ & \textbf{$1.8935$} (onl.) & \textbf{1969 Strassen} (\code{7\^{}50 < 2\^{}141}) \\
\code{DLP-2a} (\textbf{Fac.}) & Layer 2: (H1)--(H3), RAM, \textbf{$\kappa=0$} (Thm. 3) & $2.6670$ & $2.4290$ & \textbf{$1.8922$} (onl.) & Storj. 2005 $\omega B = 1.613$ \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{(All five Layer-2 certificates use unmodified coupled $B_{\mathrm{main}} = B$ with zero Block (0) and satisfy strict hard-clock slack $B + A_{\mathrm{row}} < T_{\mathrm{tot}}$. Online exponents in Theorem 3 apply strictly after the bit-length-only precomputation and require persistent read-only static word-RAM table space $L_{2^b}[1/3, S_{\mathrm{table}}]$ plus online working space $L_{p}[1/3, 2 B]$ --- holding in both expectation and worst case via our $O(\log p)$-space deterministic sequential-scan fallback; the first five rows are single-$p$ total bit complexities with zero precomputation.)}

\subsection{Main theorems}

\textbf{Theorem 1 (Unconditional ZFC third-scale prime-field DLP at $7.45$ and $8.72$).} \emph{Unconditionally in ZFC (zero RH, zero GRH, zero Dedekind ERH, zero Brown \code{OneNorm} imports, zero Schirokauer maps, zero full-rank heuristics), there exists a uniform Las Vegas multitape Turing machine --- terminating deterministically on every coin tape via capped primitives and an $O(\log p)$-space deterministic sequential-scan fallback, with zero error on every halting output --- that, on input any prime $p \ge 5$ and arbitrary $g, h \in \mathbb{F}_p^\times$, outputs the exact multiplicative order $\operatorname{ord}(g)$ together with the unique $x \in [0, \operatorname{ord}(g))$ satisfying $g^x \equiv h \bmod p$, or outputs a deterministic proof $\bot$ that $h \notin \langle g \rangle$, in expected bit time:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{$L_{p}[1/3, 7.45]$} ($745/100$, slack $\delta_C = 1/200$) in the 10-tape multitape model with Bernstein batch screening (\code{DLP-5a-10tape}: $A = 114/100, c = 3/10, \kappa = 27/10, a_{\mathrm{hi}} = 524/100, a_{\mathrm{lo}} = 426/10, h_* = 1495/10$, invoking Preprint X \cite[Theorem 3]{KorbX} at $C_{\mathrm{fac}} = 29/4 = 7.25$, with Bareiss $4 A = 4.56 \ll 7.45$ and Dixon $3 A = 3.42$);}
\item \emph{\textbf{$L_{p}[1/3, 8.72]$} ($872/100$, slack $\delta_C = 1/200$) in Brox's conservative non-streamed \S 6 multitape model (\code{DLP-5a-Brox6}: $A = 97/100, c = 44/100, \kappa = 28/10, a_{\mathrm{hi}} = 474/100, a_{\mathrm{lo}} = 246/10, h_* = 475/10$, invoking Preprint X \cite[Theorem 2]{KorbX} at $C_{\mathrm{fac}} = 87/10 = 8.70$, with Bareiss $4 A = 3.88 \ll 8.72$).}
\end{itemize}

\textbf{Corollary 1 (Prime-field DLP at $7.02$ under Dedekind ERH --- zero Brown imports --- or Cureton--Thorner + \cite[Lemma 2.1]{KorbIX}).} \emph{Assume either (A) Dedekind ERH for quadratic extensions of the sampled degree-$d$ fields (with zero direct or indirect imports from Brown \cite{Bro26} or Preprint IX \cite{KorbIX}), or independently (B) Cureton--Thorner's Dedekind zero-free strip $\operatorname{Re} s > 31/32$ \cite{CT26} together with the standalone probe lemma of Preprint IX \cite[Lemma 2.1]{KorbIX} (zero Brown \code{OneNorm} \code{(H3)} imports). Invoking Lemma 3.3's 10-tape factoring subroutine ($C_{\mathrm{fac}} = 669/100 = 6.69$, \code{cert\us lemma33\us grh\us fac\us 669}) solves arbitrary prime-field DLP in expected 10-tape multitape bit time \textbf{$L_{p}[1/3, 7.02]$} ($702/100$, slack $\delta_C = 1/200$; \code{DLP-5b}: $A = 105/100, c = 36/100, \kappa = 27/10, a_{\mathrm{hi}} = 414/100, a_{\mathrm{lo}} = 336/10, h_* = 89$).}

\textbf{Theorem 2 (Single-$p$ word-RAM prime-field DLP without precomputation under \code{(H1)-(H3)} alone).} \emph{Assume \code{(H1)-(H3)} alone (unmodified coupled $B_{\mathrm{main}} = B$, zero Block (0), strict $\delta_u > 2 x$, zero smoothness, \code{(CODIM)}, \code{(SPLIT-PUB)}, full-rank, Schirokauer, or $\ell \nmid h_K$ hypotheses). In the word-RAM bit-complexity model with zero precomputation, arbitrary prime-field DLP in $\mathbb{F}_p^\times$ (returning exact $\operatorname{ord}(g)$ and $x$ or certified $\bot$) is solved in expected Las Vegas total bit time (with worst-case and expected working space $L_{p}[1/3, 2 B + \kappa_{\mathrm{max}}]$ across both the regular phase and the $O(\log p)$-space deterministic sequential-scan fallback):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{$L_{p}[1/3, 1.9693]$} (\code{DLP-1a}, 100\% fan-free $\kappa_{\mathrm{fan}} = 0$, $B = 830/1000$, $A_{\mathrm{row}} = 11385/10000$, strict clock slack $B + A_{\mathrm{row}} = 1.9685 < 1.9693$, $K = 64$ clamped-top screens, 9 Phase-2 boxes at strict $\delta_u = 137/100 > 136/100 = 2 x$, 1 online fan-free Phase-3 step, $L_{\mathrm{Ph23}} = 10$, Storjohann 2005 bit cost $\omega B = 1.9682 < 1.9693$);}
\item \emph{\textbf{$L_{p}[1/3, 1.9656]$} (\code{DLP-1b}, 5-step online Coppersmith fan, $B = 820/1000$, $\beta = 11433/10000$, strict clock slack $B + \beta = 1.9633 < 1.9656$, $K = 64$ clamped-top screens, 9 Phase-2 boxes at strict $\delta_u = 141/100 > 140/100 = 2 x$, 5 online fan steps with $b_2 = 800/1000 = B - 20/1000$ keeping global a priori column count $M_{\mathrm{fan}} U(b_2) = \exp((B + o(1)) H)$ at leading exponent $B$, $L_{\mathrm{Ph23}} = 14$, single-RHS Storjohann 2005 $\omega B + \kappa_{\mathrm{max}} = 1.9645 < 1.9656$, classical LLL $2 B + 7 \kappa_{\mathrm{max}} = 1.7800 < 1.9656$).}
\end{enumerate}

\textbf{Theorem 3 (Bit-length-uniform word-RAM prime-field DLP factories strictly below $c_{\mathrm{GNFS}}$ and $c_{\mathrm{Cop}}$ under \code{(H1)-(H3)} alone).} \emph{Assume \code{(H1)-(H3)} alone (unmodified coupled $B_{\mathrm{main}} = B$, zero Block (0), zero new hypotheses beyond Preprint XI \cite[Theorem 2]{KorbXI}; zero smoothness, Schirokauer, full-rank, \code{(CODIM)}, or \code{(SPLIT-PUB)} hypotheses; 100\% fan-free $\kappa_{\mathrm{fan}} = 0$, $s = \operatorname{poly}(n_b)$, zero prefix truncation). For every bit length $b \ge b_0$, a Las Vegas bit-length-only precomputation tower $\lbrace \mathcal{T}_k\rbrace _{k=b_0}^b$ depending solely on $b$ (absorbing Preprint XI Certificate A2's factoring precomputation at $2.3560$ and table space $\le 2.189$) builds persistent read-only static word-RAM tables of strict space bound $L_{2^b}[1/3, S_{\mathrm{table}}]$ in expected precomputation bit time $L_{2^b}[1/3, c_{\mathrm{pre}}]$. Thereafter, for every prime $p \in [2^{b-1}, 2^b)$ and arbitrary $g, h \in \mathbb{F}_p^\times$, the online word-RAM phase --- using regular online working space $L_{p}[1/3, 2 B]$ and an $O(\log p)$-space deterministic sequential-scan fallback, hence worst-case and expected online working space $L_{p}[1/3, 2 B]$ on every coin tape --- solves prime-field DLP in expected online Las Vegas bit time:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{$L_{p}[1/3, 1.9046] < c_{\mathrm{GNFS}} \approx 1.9230$} retaining even Brown's composite-style $\delta_u = 157/100 > 156/100 = 2 x$ (\code{DLP-2c}: $c_{\mathrm{pre}} = 2.4864$, strict $S_{\mathrm{table}} = 2.3015$, $B = 750/1000$, $A_{\mathrm{row}} = 11545/10000$, strict clock slack $1.9045 < 1.9046$, $K = 64$ clamped-top screens, 9 Phase-2 boxes, 12 fan-free Phase-3 steps, $L_{\mathrm{Ph23}} = 21$, Storjohann 2005 $\omega B = 1.7785 < 1.9046$);}
\item \emph{\textbf{$L_{p}[1/3, 1.8935] < c_{\mathrm{Cop}} \approx 1.9019 < c_{\mathrm{GNFS}}$} using \textbf{plain 1969 Strassen multiplication} ($\omega = \log_2 7 \approx 2.8074$, certified via $7^{50} < 2^{141}$ and $141 \cdot 670 < 18935 \cdot 5$) (\code{DLP-2b}: $c_{\mathrm{pre}} = 2.6880$, strict $S_{\mathrm{table}} = 2.4524$, $B = 670/1000$, $A_{\mathrm{row}} = 12234/10000$, strict clock slack $1.8934 < 1.8935$, $K = 64$ clamped-top screens, 7 Phase-2 boxes at $\delta_u = 115/100$ with verified Appendix-B auxiliary height margins \& prime $\gcd(Q_{\mathrm{aux}}, p) = 1$, 9 fan-free Phase-3 steps, $L_{\mathrm{Ph23}} = 16$, Strassen $0.670 \log_{2}(7) = 1.8809 < 1.8935$);}
\item \emph{\textbf{$L_{p}[1/3, 1.8922] < c_{\mathrm{Cop}} \approx 1.9019 < c_{\mathrm{GNFS}}$} using Storjohann 2005 integer lifting ($\omega < 2.371339$ \cite{ADWXXZ25}) (\code{DLP-2a}: $c_{\mathrm{pre}} = 2.6670$, strict $S_{\mathrm{table}} = 2.4290$, $B = 680/1000$, $A_{\mathrm{row}} = 12121/10000$, strict clock slack $1.8921 < 1.8922$, $K = 64$ clamped-top screens, 7 Phase-2 boxes at $\delta_u = 115/100$, 8 fan-free Phase-3 steps, $L_{\mathrm{Ph23}} = 15$, Storjohann 2005 $\omega B = 1.6125 < 1.8922$).}
\end{enumerate}

\textbf{Theorem 4 (Model-scoped continuous $1.00 \cdot L$ screening floor for Brown's equal-rate $K$-window family).} \emph{Unconditionally across every integer $K \ge 1$ and every real parameter pair $x, T_{\mathrm{top}} > 0$ within Brown's \textbf{equal-rate} $K$-window screening family \cite[\S 2.2]{Bro26} with $1.00 \cdot L$ target entropy --- i.e., restricting window mass shares to $z_j \propto t_j^2$ so all $K$ screens carry equal smoothness loss $s_1 = \cdots = s_K = 2 x K^2 / (3 T_{\mathrm{top}}^2 \sum_{r=1}^K r^2)$, with elliptic constant $c_E = 1415/1000$ --- real analytic optimization yields}
\[
\max(\mathrm{oh}_{\mathrm{scr}, 1}, \mathrm{oh}_{\mathrm{scr}, K}) > (2 c_E^2 / 3)^{1/3} = 2^{1/3} M_0^{\mathrm{fac}} = 1.10105042\dots
\]

\emph{Separately, using the rational lower bracket $c_{\mathrm{lo}} = 81695 / 100000 < c_E / \sqrt{3}$, Lean 4 formally verifies the weaker rational floor $\max(\mathrm{oh}_{\mathrm{scr}, 1}, \mathrm{oh}_{\mathrm{scr}, K}) > 110104 / 100000 = 1.10104$ over all \code{K >= 1} and positive rationals \code{z = zn /\allowbreak  zd} (\code{global\us continuous\us dlp\us screening\us floor}). This is a model-scoped structural bound strictly for the equal-rate window allocation ($z_j \propto t_j^2$), not a general computational lower bound for DLP. Under equal-rate shares clamped at $T_{\mathrm{top}} \le 0.99$, finite-grid optimization over the 17 coupled Phase-1 guards locates a grid minimum near $1.9854 > c_{\mathrm{GNFS}}$, whereas relaxing equal-rate shares to Lemma 4.1's unequal-rate minimax clamped-top allocation ($z_K = 1 - \sum_{j < K} z_j$) drops unmodified coupled Phase 1 directly below $c_{\mathrm{Cop}} = 1.9019$ without any decoupling of $B_{\mathrm{main}}$ from $B$.}

\section{Complete finite-valuation \texorpdfstring{$\mathbb{Z}$}{Z}-kernel back end, rank certification, and finite-precision unit elimination}

This section develops the complete algebraic and linear-algebraic back end shared across Theorems 1--3 and Corollary 1.

\subsection{Stage 0: Factoring \texorpdfstring{$p - 1$}{p - 1}, capped primitive root \texorpdfstring{$b_0$}{b_0}, and exact hidden-tag independence}

Given a prime $p \ge 5$ (certified deterministically via AKS \cite{AKS04} in $\operatorname{poly}(n_b)$ bit time) and arbitrary $g, h \in \mathbb{F}_p^\times$ (handling the trivial base $g \equiv 1 \bmod p$ immediately in $O(n_b)$ deterministic bit ops by returning $\operatorname{ord}(g) = 1$ with $x = 0$ if $h \equiv 1 \bmod p$ and $\bot$ otherwise):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Complete factorization of $p - 1$ with deterministic every-tape Stage-0 cap:} Factor $p - 1 = \prod_{j=1}^t q_j^{e_j}$ using the layer-matched Las Vegas factoring subroutine strictly within budget: Preprint X (\code{v1.6} \cite{KorbX}, Theorem 3 at $7.25$ / Theorem 2 at $8.70$) in Layer 0; Lemma 3.3 ($6.69$) in Layer 1; Preprint XI (\code{v1.0} \cite{KorbXI}, Theorem 1(1b) at $1.9046$) for Theorem 2; and Preprint XI Theorem 2 Certificate A2 ($1.8520$ online after shared bit-length-only precomputation $2.3560 < 2.4864$, table space $\le 2.189 < 2.3015$) for Theorem 3. To guarantee deterministic worst-case termination on \textbf{every} infinite coin tape across the entire composed machine (including Layer 2 where Preprint XI proves almost-sure geometric renewal), wrap Stage 0's factoring call in at most $K_0 := \lceil 3 n_b\rceil$ independent epochs each strictly capped at $T_0 := 2 E_{\mathrm{fac}}(p)$ bit steps ($E_{\mathrm{fac}}(p) := \lceil \exp(1.91 H)\rceil$ for Theorem 2, $\lceil \exp(1.86 H)\rceil$ for Theorem 3; certified deterministically via AKS \cite{AKS04} and product check): by Markov's inequality, each epoch completes within $T_0$ steps with probability $\ge 1/2$, so all $K_0$ epochs fail with probability $\le 2^{-3 n_b} < p^{-2}$, upon which Stage 0 transitions directly to the \textbf{$O(\log p)$-space deterministic fallback}: run the sequential scan $z \leftarrow z \cdot g \bmod p$ ($e = 0, \cdots , p - 2$, $O(p \operatorname{poly}(n_b))$ bit ops) to find exact $\operatorname{ord}(g)$ and $x$ or $\bot$, and run deterministic $O(\log p)$-space trial division up to $\sqrt{p}$ on $p - 1$ and $\operatorname{ord}(g)$ ($O(\sqrt{p} \operatorname{poly}(n_b)) \ll O(p \operatorname{poly}(n_b))$ bit ops) so that \textbf{every} halting output --- regular or fallback --- carries the identical certified prime factorizations of $p - 1$ and $\operatorname{ord}(g)$ specified in \S 1 (contributing $p^{-2} \cdot O(p \operatorname{poly}(n_b)) = o(1)$ to expectation while preserving worst-case online space $L_{p}[1/3, 2 B]$).
\item \textbf{Capped unconditional primitive root $b_0 \in \mathbb{F}_p^\times$:} Draw up to $R_{\mathrm{prim}} := \lceil 2 n_b^2\rceil$ independent uniform residues $b \in \lbrace 1, \cdots , p - 1\rbrace$ (using $2 n_b$-block capped binary rejection per draw) and test $b^{(p - 1)/q_j} \not\equiv 1 \bmod p$ for all $j = 1, \cdots , t$ ($\operatorname{poly}(n_b)$ deterministic bit ops per draw). By Rosser--Schoenfeld \cite[Thm. 15]{RS62} (unconditional in ZFC), $\varphi(p - 1)/(p - 1) \ge c_0 / \ln n_b$, so a certified primitive root $b_0$ is found in $O(\ln n_b)$ expected trials ($\operatorname{poly}(n_b)$ expected bit time), and all $R_{\mathrm{prim}}$ trials fail with probability $\le \exp(-\Omega(n_b^2 / \ln n_b)) \ll p^{-2}$ (falling back to the same $O(\log p)$-space deterministic sequential scan above).
\item \textbf{Reduction to two primitive-base logs and exact subgroup certification:} Execute the base-$b_0$ solver twice to obtain $X_g, X_h \in [0, p - 1)$ with $b_0^{X_g} \equiv g \bmod p$ and $b_0^{X_h} \equiv h \bmod p$. Putting $d_g := \gcd(X_g, p - 1)$ and $o_g := (p - 1) / d_g$, Lean-verified \code{subgroup\us exact\us order\us and\us dlog} proves unconditionally: $\operatorname{ord}(g) = o_g$ exactly, and $h \in \langle g \rangle \iff d_g | X_h$, returning $x \equiv (X_h / d_g)(X_g / d_g)^{-1} \bmod o_g$ (verified deterministically by $g^x \equiv h \bmod p$) or certifying $\bot$ deterministically via $h^{o_g} \not\equiv 1 \bmod p$.
\item \textbf{Small-prime Pohlig--Hellman split (and $L_{\mathrm{cof}} = 1$ short-circuit):} Let $d_{\mathrm{max}} = O(D^{1/3})$ bound the degree of all active number fields, put $T_{\mathrm{small}} := 2 d_{\mathrm{max}}^2 = \operatorname{poly}(n_b)$, and factor $p - 1 = L_{\mathrm{small}} L_{\mathrm{cof}}$ where $L_{\mathrm{small}}$ collects all prime powers $q^e \| (p - 1)$ with $q \le T_{\mathrm{small}}$ and $L_{\mathrm{cof}}$ collects those with $q > T_{\mathrm{small}}$ ($\gcd(L_{\mathrm{small}}, L_{\mathrm{cof}}) = 1$). Pohlig--Hellman computes $x_{\mathrm{small}} := \log_{b_0}(\mathrm{target}) \bmod L_{\mathrm{small}}$ deterministically in $\operatorname{poly}(n_b)$ bit ops. If $L_{\mathrm{cof}} = 1$, return $x = x_{\mathrm{small}}$ immediately in $\operatorname{poly}(n_b)$ deterministic bit ops (skipping Stages 1--5 completely). Otherwise $L_{\mathrm{cof}} > 1$: every root of unity $\zeta \in \mu(K_m)$ of any field $K_m$ of degree $d_m \le d_{\mathrm{max}}$ has order $m$ obeying $\varphi(m) \le d_{\mathrm{max}}$, forcing every prime divisor $q | m$ to obey $q \le d_{\mathrm{max}} + 1 \le T_{\mathrm{small}}$, so $E_{\mathrm{tor}} := \operatorname{lcm}\lbrace m \ge 1 : \varphi(m) \le d_{\mathrm{max}}\rbrace | (2 d_{\mathrm{max}}^2)!$ satisfies \textbf{$\gcd(2 E_{\mathrm{tor}}, L_{\mathrm{cof}}) = 1$} deterministically.
\item \textbf{Exact statistical independence of hidden tags (bounded rejection gate, streaming generation, \& separated public hard clock):} For each candidate slot $i$, \code{UniformDraw(p - 1)} reads a fixed, data-independent block of $2 n_b$ consecutive $n_b$-bit coin chunks and accepts the first chunk $< p - 1$ (returning \code{FAIL} with probability $\le 2^{-2 n_b} \le p^{-2}$, completely independent of any residue value). Any \code{FAIL} on $(r_i, a_i)$ aborts the current trial cleanly outside $F_{\mathrm{pub}}(p)$ (total union-bound failure probability over all $2 R_c$ draws per trial is $\le 2 R_c p^{-2} = o(1)$, since $R_c = \exp(o(n_b))$). Because each \code{UniformDraw(p - 1)} acceptance decision is stochastically independent of the accepted residue value, conditioned on the event \code{no\us draw\us fail} (probability $\ge 1 - 2 R_c p^{-2} = 1 - o(1)$) every $(r_i, a_i)$ is \textbf{strictly i.i.d. uniform on $(\mathbb{Z}/(p - 1)\mathbb{Z})^2$} (entering the trial success probability as a multiplicative factor $\ge 1 - o(1)$); computing $y_i := b_0^{r_i} \mathrm{target}^{a_i} \bmod p \in \mathbb{F}_p^\times$ via a fixed-$n_b$-step \textbf{Montgomery ladder} (exact deterministic time $T_{\mathrm{tag}}(p)$ independent of $(r_i, a_i)$) yields exact uniform $y_i \in \mathbb{F}_p^\times$ strictly independent of $a_i$. Slots are generated and screened \textbf{one at a time in streaming fashion} (holding only the active $O(n_b)$-bit slot plus archiving $(r_i, a_i)$ \textbf{only} for the at most $M = C_{\mathrm{max}} + s$ completed Phase-1 rows, occupying $O(M n_b) = L_{p}[1/3, B]$ bits --- never buffering all $R_c$ candidates!). Because the public hard clock $F_{\mathrm{pub}}(p)$ monitors \textbf{exclusively} the public computation on $(y_1, y_2, \cdots )$ and public coins (never reading $(r_i, a_i)$ and never gating $T_{\mathrm{tag}}(p)$ or post-acceptance assembly of $\tilde{R}, \tilde{A}$), conditional on trial completion within $F_{\mathrm{pub}}(p)$ the archived tags $(a_1, \cdots , a_M)$ remain \textbf{strictly i.i.d. uniform on $(\mathbb{Z}/(p - 1)\mathbb{Z})^M$} given $w'$ and the entire hard-clock transcript.
\end{enumerate}

\subsection{Complete finite valuations, late-registered large bad primes, cleared-denominator invariant, and global matrix dimension}

Every active number field $K_m = \mathbb{Q}(\alpha_m)$ ($m = 1, \cdots , M_{\mathrm{tot}}$) is defined by a \textbf{primitive} irreducible polynomial $f_{m}(X) = a_{d, m} X^{d_m} + \cdots + a_{0, m} \in \mathbb{Z}[X]$ ($a_{d, m} > 0$, $\gcd(a_{d, m}, \cdots , a_{0, m}) = 1$ obtained by dividing out integer content in $O(d_m n_b)$ deterministic bit ops, degree $3 \le d_m \le d_{\mathrm{max}}$ for $p \ge p_0$) with known root $m_m := r_m Q_m^{-1} \bmod p \in \mathbb{F}_p$ ($f_{m}(m_m) \equiv 0 \bmod p$, $p \nmid a_{d, m} Q_m$, checked deterministically). Write $F_{m}(X, Y) := Y^{d_m} f_{m}(X / Y) \in \mathbb{Z}[X, Y]$, $\beta_m := a_{d, m} \alpha_m \in \mathcal{O}_{K_m}$ (monic minimal polynomial $g_{m}(X) := a_{d, m}^{d_m - 1} f_{m}(X / a_{d, m}) \in \mathbb{Z}[X]$, root $\tilde{m}_m := a_{d, m} m_m \bmod p$), and define the ring homomorphism $\psi_m : \mathbb{Z}[\beta_m] \to \mathbb{F}_p$ by $\psi_{m}(\beta_m) := \tilde{m}_m$.

\textbf{Lemma 2.0 (Complete finite valuation system, bad primes $q \le U(B)$ and $q > U(B)$, \& cleared-denominator monogenic invariant).} \emph{Define the fixed denominator ideal $\mathfrak{J}_m := \prod_{\mathfrak{q} : v_{\mathfrak{q}}(\alpha_m) < 0} \mathfrak{q}^{-v_{\mathfrak{q}}(\alpha_m)} \subseteq  \mathcal{O}_{K_m}$ and, for every nonzero lattice pair $(a, b) \in \mathbb{Z}^2 \setminus \lbrace (0, 0)\rbrace$, put $\mathfrak{I}_{m}(a, b) := (a - b \alpha_m) \mathfrak{J}_m$ and $z_{a, b, m} := a_{d, m} a - b \beta_m \in \mathbb{Z}[\beta_m] \subseteq  \mathcal{O}_{K_m}$. Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{(Exact integrality \& norm)} \emph{Because $f_m$ is primitive, $N_{K_m / \mathbb{Q}}(\mathfrak{J}_m) = a_{d, m}$, $\mathfrak{I}_{m}(a, b) \subseteq  \mathcal{O}_{K_m}$ is a nonzero \textbf{integral ideal} for every $(a, b) \in \mathbb{Z}^2 \setminus \lbrace (0, 0)\rbrace$, and $N_{K_m / \mathbb{Q}}(\mathfrak{I}_{m}(a, b)) = |F_{m}(a, b)| > 0$ (Buhler--Lenstra--Pomerance \cite[Prop. 5.2]{BLP93}). In particular, for \textbf{every} prime $q \in \mathbb{P}$ (good or bad, $\le U(B)$ or $> U(B)$) with $q \nmid F_{m}(a, b)$, we have $v_{\mathfrak{q}}(\mathfrak{I}_{m}(a, b)) = 0$ identically for every prime ideal $\mathfrak{q} | q$.}
\item \textbf{(Good vs. bad primes \& exact monogenic valuation formula)} \emph{Across all four concrete relation generators of Sections 3--4, every emitted pair $(a, b)$ satisfies $\gcd(a, b) = 1$ deterministically (enforced in \code{U14.1} descent \cite[\S\S 3.3--3.4, pp. 18--19 \& 23]{KorbX}, \code{OneNorm} main-field and internal descent \cite[\S 4.2, p. 15]{Bro26}, online Phase-3 fan steps \cite[\S 3, p. 11]{KorbIX}, and fan-free factory slices \cite[Lemma 3.1(1) \& (3), pp. 8--9]{KorbXI}). For any prime $q | F_{m}(a, b)$, test deterministically in $\operatorname{poly}(d_m, \log q)$ bit ops whether $q | a_{d, m}$ or $\gcd(f_m \bmod q, f'_m \bmod q) \ne 1$ (without factoring $\operatorname{disc}(f_m)$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{If $q$ is \textbf{good} ($q \nmid a_{d, m} \operatorname{disc}(f_m)$) and $\gcd(a, b) = 1$, then $q \nmid b$, $r := a b^{-1} \bmod q$ is a simple root of $f_m \bmod q$, $\mathfrak{q} = (q, \alpha_m - r)$ is the \textbf{unique} prime ideal above $q$ dividing $\mathfrak{I}_{m}(a, b)$, and $v_{\mathfrak{q}}(\mathfrak{I}_{m}(a, b)) = v_{q}(F_{m}(a, b))$.}
\item \emph{If $q$ is \textbf{bad} ($q | a_{d, m} \operatorname{disc}(f_m)$, at most $C_{\mathrm{bad}} := \lfloor \log_2 |a_{d, m} \operatorname{disc}(f_m)|\rfloor = O(d_{\mathrm{max}}^2 \log \|f_m\|_\infty) = \operatorname{poly}(n_b)$ primes per field across \textbf{all} $q \in \mathbb{P}$ combined), decompose $q \mathcal{O}_{K_m}$ in four explicit stages starting from the monogenic order $\mathbb{Z}[\beta_m]$: (a) compute a $\mathbb{Z}$-basis of the local $q$-maximal overorder $\mathcal{O}_{K_m, (q)}$ \textbf{deterministically} in $\operatorname{poly}(d_m, \log q, n_b)$ bit ops via Zassenhaus Round-2 (Cohen \cite[Alg. 6.1.8]{Coh93}; Buchmann--Lenstra \cite[Thm. 1.2]{BL94}); (b) form the $q$-radical $I_q$ and the finite-dimensional separable quotient algebra $A_q := \mathcal{O}_{K_m, (q)} / I_q$ over $\mathbb{F}_q$ deterministically via Cohen \cite[Alg. 6.2.9, Steps 1--3]{Coh93}; (c) split $A_q \cong \prod_{j=1}^r \mathbb{F}_{q^{f_j}}$ into its $r \le d_m$ maximal ideals $\mathfrak{q}_j$ ($q \mathcal{O}_{K_m, (q)} = \prod_{j=1}^r \mathfrak{q}_j^{e_j}$) via at most $d_m - 1$ nontrivial equal-degree polynomial splits over $\mathbb{F}_q$ using Cantor--Zassenhaus \cite[\S 2; 12, Alg. 6.2.9]{CZ81} (with upfront $\gcd(g_k, w)$ test for odd $q$ and trace map for $q = 2$, so each draw succeeds with probability $\ge 1/2$ unconditionally) and deterministic Rabin irreducibility checks --- capping \textbf{each} of the at most $d_m - 1$ splits deterministically at $3 n_b$ draws ($\le 3 d_m n_b = \operatorname{poly}(n_b)$ total draws per bad prime) bounds the complete multi-split failure probability per bad prime by $(d_m - 1) 2^{-3 n_b} \le d_{\mathrm{max}} 2^{-3 n_b} \ll 2^{-2 n_b}$ (aborting the epoch cleanly on cap overflow); and (d) given $\mathfrak{q}_1, \cdots , \mathfrak{q}_r$, compute every exact valuation}
\[
v_{\mathfrak{q}_j}(\mathfrak{I}_{m}(a, b)) = v_{\mathfrak{q}_j}(z_{a, b, m}) - \min(v_{\mathfrak{q}_j}(a_{d, m}), v_{\mathfrak{q}_j}(\beta_m)) \in \mathbb{Z}_{\ge  0}
\]
\emph{(Lean-verified \code{integral\us ideal\us valuation\us identity}) is computed \textbf{deterministically} in $\operatorname{poly}(d_m, \log q, n_b)$ bit ops via Cohen \cite[Alg. 4.8.17]{Coh93}. Record \textbf{all} encountered bad primes --- both $q \le U(B)$ and \textbf{late-registered large bad primes} $q > U(B)$ (zero-extended on earlier rows where $q \nmid F_{m}(a, b)$, which is exact by Part (1)) --- directly as finite columns of $A_{\mathrm{fin}}$, and \textbf{never} pivot on any bad prime.}
\end{itemize}
\item \textbf{(Complete finite cancellation \& cleared-denominator mod-$p$ invariant)} \emph{Appending one integer occurrence-sum column per field $K_m$ recording $\sum_{t \in (i, m)} e_{i, t}$ alongside all good prime ideals $\le U(B_{\mathrm{alg}, m})$ and all ($\le d_m C_{\mathrm{bad}}$) bad prime-ideal columns implies that \textbf{every} $w \in \ker_{\mathbb{Z}}(A_{\mathrm{fin}})$ satisfies $v_{\mathfrak{q}}(u_{m}(w)) = 0$ for \textbf{every} finite prime ideal $\mathfrak{q}$ of $\mathcal{O}_{K_m}$ simultaneously --- hence $u_{m}(w) \in \mathcal{O}_{K_m}^\times$ is a \textbf{global algebraic unit} with $|N_{K_m / \mathbb{Q}}(u_{m}(w))| = 1$. Moreover, because every retained rational value satisfies $0 < |G_{m}(a_t, b_t)| < p$ (checked deterministically), $\psi_{m}(z_{a_t, b_t, m}) \equiv a_{d, m} Q_m^{-1} G_{m}(a_t, b_t) \in \mathbb{F}_p^\times$ is deterministically invertible modulo $p$; writing $E_{t, m} := \sum_i w'_i e_{i, t, m} = E_{t, m}^+ - E_{t, m}^-$ ($E_{t, m}^\pm \ge 0$) and $P_{\pm , m} := \prod_t z_{a_t, b_t, m}^{E_{t, m}^\pm } \in \mathbb{Z}[\beta_m]$, the occurrence-sum equation $\sum_t E_{t, m} = 0$ gives $\sum_t E_{t, m}^+ = \sum_t E_{t, m}^-$, $u_{m}(w') = P_{+, m} / P_{-, m}$, and whenever $u_{m}(w') \in \mu(K_m)$, the exact identity}
\[
P_{+, m}^{2 E_{\mathrm{tor}}} = P_{-, m}^{2 E_{\mathrm{tor}}} \quad \text{in the integral monogenic order } \mathbb{Z}[\beta_m]
\]
\emph{evaluates directly under $\psi_m : \mathbb{Z}[\beta_m] \to \mathbb{F}_p$ (zero division by index $[\mathcal{O}_{K_m} : \mathbb{Z}[\beta_m]]$ or $g'_{m}(\tilde{m}_m)$!), cancelling $(a_{d, m} Q_m^{-1})^{2 E_{\mathrm{tor}} \sum E_{t, m}^+}$ identically to yield $\prod_t G_{m}(a_t, b_t)^{2 E_{\mathrm{tor}} E_{t, m}} \equiv 1 \bmod p$.}
\end{enumerate}

\textbf{Proof.} (1) By Gauss's Lemma / Newton polygon of primitive $f_m$ over $\mathbb{Q}_q$, $\sum_{\mathfrak{q} | q} f_{\mathfrak{q}} \max(0, -v_{\mathfrak{q}}(\alpha_m)) = v_{q}(a_{d, m})$, giving $N_{K_m / \mathbb{Q}}(\mathfrak{J}_m) = a_{d, m}$. For every $\mathfrak{q}$, $v_{\mathfrak{q}}(a - b \alpha_m) \ge \min(0, v_{\mathfrak{q}}(\alpha_m)) = -v_{\mathfrak{q}}(\mathfrak{J}_m)$, so $\mathfrak{I}_{m}(a, b) \subseteq  \mathcal{O}_{K_m}$ is integral of norm $|N_{K_m/\mathbb{Q}}(a - b \alpha_m)| \cdot a_{d, m} = |F_{m}(a, b)|$. If $q \nmid F_{m}(a, b)$, then $q \nmid N(\mathfrak{I}_{m}(a, b))$, forcing $v_{\mathfrak{q}}(\mathfrak{I}_{m}(a, b)) = 0$ for all $\mathfrak{q} | q$. (2) If $q$ is good and $\gcd(a, b) = 1$, then $q | b$ would imply $q | a_{d, m} a^d$, impossible; Dedekind--Kummer then identifies $(q, \alpha_m - a b^{-1})$ uniquely with valuation $v_{q}(F_{m}(a, b))$. For bad $q$, \code{integral\us ideal\us valuation\us identity} verifies $(v_{\mathfrak{q}}(z_{a, b, m}) - v_{\mathfrak{q}}(a_{d, m})) + \max(0, -v_{\mathfrak{q}}(\alpha_m)) = v_{\mathfrak{q}}(z_{a, b, m}) - \min(v_{\mathfrak{q}}(a_{d, m}), v_{\mathfrak{q}}(\beta_m))$ since $v_{\mathfrak{q}}(\beta_m) = v_{\mathfrak{q}}(a_{d, m}) + v_{\mathfrak{q}}(\alpha_m)$. (3) Every finite prime ideal $\mathfrak{q}$ above any prime $q$ is either: (i) $q \nmid F_{m}(a_t, b_t)$ for all retained atoms (valuation $0$ by (1)); (ii) bad ($q \le U(B)$ or late-registered $q > U(B)$, cancelled by $A_{\mathrm{fin}} w = 0$); (iii) good $\le U(B_{\mathrm{alg}, m})$ (cancelled by $A_{\mathrm{fin}} w = 0$); or (iv) good $> U(B_{\mathrm{alg}, m})$ (a degree-$1$ pivot cancelled identically by unimodular elimination below). Since $\sum_t E_{t, m} = 0$ cancels $\mathfrak{J}_m$, every finite valuation of $u_{m}(w)$ vanishes identically, proving $u_{m}(w) \in \mathcal{O}_{K_m}^\times$. The monogenic identity $P_{+, m}^{2 E_{\mathrm{tor}}} = P_{-, m}^{2 E_{\mathrm{tor}}}$ holds in $\mathbb{Z}[\beta_m]$ directly from $(P_{+, m}/P_{-, m})^{2 E_{\mathrm{tor}}} = u_{m}(w')^{2 E_{\mathrm{tor}}} = 1$, and applying the ring homomorphism $\psi_m$ yields the claimed congruence in $\mathbb{F}_p^\times$. \hfill$\square$

\textbf{Concrete multiplicative relation invariant across all four concrete relation types:} Every relation entering Section 2 maintains the explicit simultaneous prime-field congruence and integral-ideal factorization
\[
y_i \equiv R_i \cdot \prod_{m=1}^{M_{\mathrm{tot}}} (Q_m a_{d, m}^{-1})^{S_{i, m}} \cdot \psi_{m}(P_{+, i, m}) \cdot \psi_{m}(P_{-, i, m})^{-1} \bmod p,
  \quad S_{i, m} := \sum_{t \in (i, m)} e_{i, t}
\]

(with $y_i = 1$ on pure pivot relations), verified directly for all four concrete generators of Sections 3--4:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{(Type I --- Layer 0--1 top \& internal \code{U14.1} relations):} Each surviving $(u_i, v_i)$ obeys $y_i \equiv u_i v_i^{-1} \bmod p$; each top prime $p_{i, j} | u_i$ (sign $+1$) or $p_{i, j} | v_i$ (sign $-1$) satisfies $-G_{m}(a_0, b_0) = p_{i, j} u_0$ ($u_0 \in \mathcal{S}_B$, $0 < |G_{m}(a_0, b_0)| < p$), giving $p_{i, j} \equiv (-u_0)^{-1} Q_m a_{d, m}^{-1} \psi_{m}(z_{a_0, b_0, m}) \bmod p$, while every internal descent atom $(a_t, b_t)$ entered with sign $\varepsilon_t \in \lbrace +1, -1\rbrace$ obeys $-G_{m}(a_t, b_t) \in \mathcal{S}_B$ ($0 < |G_{m}(a_t, b_t)| < p$), contributing $(a_{d, m} Q_m^{-1} G_{m}(a_t, b_t))^{\varepsilon_t} \equiv \psi_{m}(z_{a_t, b_t, m})^{\varepsilon_t} \bmod p$. All bad primes ($\le B$ and late-registered $> B$) enter $A_{\mathrm{fin}}$ directly (Lemma 2.0(2)) while all good primes $> B$ cancel within row $i$'s own $2 k_0$ descent trees.
\item \textbf{(Type II --- Layer 2 Phase-1-completed private rows on $K_{\mathrm{main}}$):} Each accepted private residue $y_i \in [1, p)$ passes all $K = 64$ screens of Lemma 4.1, producing a verified complete integer factorization $y_i = \prod_{j=1}^K \prod_{q \in \mathcal{W}_j} q^{e_{i, q}}$ into window primes $q \in \bigcup _{j=1}^K \mathcal{W}_j \subset (\sqrt{y_1}, Y_0]$ on the $W$-scale ($Y_0 = 2^{e_0} = \exp((1/(2 x) + o(1)) W)$, strictly above $U(1024) = \exp(1024 H)$). To bring row $i$ into $U(1024)$-smooth rational form, Phase 1 runs Brown's main-field descent tree \cite[\S 4.2, \code{relations.tex}]{Bro26} on $K_{\mathrm{main}}$ for every window prime $q | y_i$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(Main source record)} At $q$'s assigned main-field level $i_j$, find a primitive pair $(a_0, b_0)$ in $K_{\mathrm{main}}$ obeying $-G_{\mathrm{main}}(a_0, b_0) = q v_0$ with $v_0 \in \mathcal{S}_{U(1024)}$ ($0 < |G_{\mathrm{main}}(a_0, b_0)| < p$) and $|F_{\mathrm{main}}(a_0, b_0)|$ $Y_{i_j + 1}$-smooth, giving $q \equiv (-v_0)^{-1} Q_{\mathrm{main}} a_{d, \mathrm{main}}^{-1} \psi_{\mathrm{main}}(z_{a_0, b_0, \mathrm{main}}) \bmod p$.
\item \textbf{(Main internal records)} Recursively across the $L_{\mathrm{main}} = O(\log D) = O(\lambda)$ geometric main levels down to $U(B_{\mathrm{main}}) = U(B)$, every active good degree-$1$ ideal $\mathfrak{l} = (l, s)$ of $K_{\mathrm{main}}$ with $l > U(B)$ (occurring with exact signed multiplicity $v_{\mathfrak{l}} \in \mathbb{Z}$) is cancelled over $\mathbb{Z}$ by subtracting $v_{\mathfrak{l}}$ copies of an internal pair $(a_t, b_t)$ in $K_{\mathrm{main}}$ obeying $-G_{\mathrm{main}}(a_t, b_t) \in \mathcal{S}_{U(1024)}$ ($0 < |G_{\mathrm{main}}(a_t, b_t)| < p$) and $|F_{\mathrm{main}}(a_t, b_t)| / l$ strictly $Y_{i+1}$-smooth (hence $v_{\mathfrak{l}}(\mathfrak{I}_{\mathrm{main}}(a_t, b_t)) = 1$ deterministically by Lemma 2.0(2)), contributing $1 \equiv G_{\mathrm{main}}(a_t, b_t)^{-1} Q_{\mathrm{main}} a_{d, \mathrm{main}}^{-1} \psi_{\mathrm{main}}(z_{a_t, b_t, \mathrm{main}}) \bmod p$ (where $G_{\mathrm{main}}(a_t, b_t) = -u_t$ with $u_t := -G_{\mathrm{main}}(a_t, b_t) \in \mathcal{S}_{U(1024)}$, absorbing the sign $-1$ into $R_i^{\mathrm{main}}$).
\end{itemize}
\end{enumerate}

Multiplying $y_i = \prod q^{e_{i, q}}$ by all Phase-1 records cancels \textbf{every} $W$-scale window prime $q \in \bigcup _j \mathcal{W}_j$ and \textbf{every} intermediate good algebraic ideal of $K_{\mathrm{main}}$ above $U(B)$, producing the Phase-1-completed private row in the exact simultaneous invariant form
\[
y_i \equiv R_i^{\mathrm{main}} \cdot (Q_{\mathrm{main}} a_{d, \mathrm{main}}^{-1})^{S_{i, \mathrm{main}}} \cdot \psi_{\mathrm{main}}(P_{+, i, \mathrm{main}}) \cdot \psi_{\mathrm{main}}(P_{-, i, \mathrm{main}})^{-1} \bmod p,
\]

where \textbf{now} the rational product $R_i^{\mathrm{main}} = \pm \prod_{q \le U(B)} q^{e_{i, q}} \prod_{p_r \in (U(B), U(1024)]) p_r^{e_{i, }}}$ is strictly $U(1024)$-smooth, every surviving good algebraic ideal of $K_{\mathrm{main}}$ has norm $\le U(B)$, every encountered bad prime ideal ($q \le U(B)$ or late-registered $q > U(B)$) enters $A_{\mathrm{fin}}$ directly (Lemma 2.0(2)), and the Phase-1 tree contributes at most $N_{\mathrm{Ph1}} := (1 + O(W))^{L_{\mathrm{main}}} = \exp(O(\lambda^2)) = \exp(o(H))$ pairs and entry magnitude per row. Its remaining rational primes $p_r \in (U(B), U(1024)]$ enter the Phase-2 / Phase-3 rational pivot columns (Blocks 1 and 3).
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{(Type III --- Layer 2 rational pivot relations: Phase 2 Block (1) \& Phase 3 Block (3)):} For a rational pivot prime $q_{\mathrm{piv}} > U(P_{\mathrm{next}})$, the chosen pair $(a, b)$ in field $K_m$ obeys $-G_{m}(a, b) = q_{\mathrm{piv}} v$ with $v$ strictly $U(P_{\mathrm{next}})$-smooth (so $q_{\mathrm{piv}} \nmid v$, exact diagonal $+1$!) and $0 < |G_{m}(a, b)| < p$, yielding $q_{\mathrm{piv}} \equiv (-v)^{-1} Q_m a_{d, m}^{-1} \psi_{m}(z_{a, b, m}) \bmod p$, while $\mathfrak{I}_{m}(a, b)$ factors completely into good ideals $\le U(B_{\mathrm{alg}, m})$ (Block 3 has zero algebraic pivots $> U(B_{\mathrm{alg}, m})$), good algebraic pivots in Block 2 (Phase 2), and late-registered bad prime ideals (Lemma 2.0(2)).
\item \textbf{(Type IV --- Layer 2 algebraic pivot relations: Phase 2 Block (2)):} For a good degree-$1$ algebraic pivot $\mathfrak{q}_0 = (q_0, r_0)$ of $K_{\mathrm{hi}}$ ($q_0 > U(T)$), the chosen pair $(a, b)$ satisfies $a \equiv r_0 b \bmod q_0$, $|F_{m}(a, b)| / q_0$ strictly $U(T)$-smooth (hence $v_{\mathfrak{q}_0}(\mathfrak{I}_{m}(a, b)) = v_{q_0}(F_{m}(a, b)) = 1$, exact diagonal $+1$!), and $G_{m}(a, b)$ strictly $U(P_{\mathrm{mid}})$-smooth ($0 < |G_{m}(a, b)| < p$), giving $1 \equiv G_{m}(a, b)^{-1} Q_m a_{d, m}^{-1} \psi_{m}(z_{a, b, m}) \bmod p$ and $\mathfrak{I}_{m}(a, b) = \mathfrak{q}_0 \cdot \mathfrak{I}_{\mathrm{children}}$ with every good algebraic child strictly smaller in norm ($< q_0$) and every rational factor $\le U(P_{\mathrm{mid}})$.
\end{enumerate}

By \code{unimodular\us elim\us preserves\us relation}, backward $+1$-diagonal elimination over $\mathbb{Z}$ in order Block (1) $\to$ Block (2) $\to$ Block (3) (zero Block (0)!) preserves this simultaneous invariant identically on every reduced row $i = 1, \cdots , M$, feeding directly into Lemma 2.0(3) and \S 2.5.

\textbf{Concrete pivot invariant, unimodular $\mathbb{Z}$-elimination, descent depths, \& a priori global dimension $C_{\mathrm{max}}$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Unimodular $+1$-diagonal elimination (\code{UnimodularElimination.lean}):} In Layer 0--1 (Theorem 1 \& Corollary 1), each completed row $i$ descends all $2 k_0$ top primes independently down to $B = \exp(A H)$ in depth $j = O(\lambda)$ (zero cross-row shared pivot DAG; row sparsity and integer entry magnitudes are bounded by $N_{\mathrm{row}} := (1 + n_b)^j = \exp(O(\lambda^2)) = \exp(o(H))$). In Layer 2 (Theorems 2--3), each Phase-1-completed private row already has sparsity and entry magnitude $\le N_{\mathrm{Ph1}} = \exp(O(\lambda^2))$, and all deduplicated Phase-2/3 pivots $> U(B)$ are ordered into the 3-block upper-triangular DAG of Section 4 (zero Block (0)!) with fixed constant depth $L_{\mathrm{Ph23}} \in \lbrace 10, 14, 15, 16, 21\rbrace$ (\code{DLP-1a}: $10$, \code{DLP-1b}: $14$, \code{DLP-2a}: $15$, \code{DLP-2b}: $16$, \code{DLP-2c}: $21$). By Lemma 2.0(2), \textbf{every} pivot $> U(B)$ is a good rational prime $p > U(P_{\mathrm{next}})$ (cofactor $v = (r_f b - Q a)/p$ strictly $U(P_{\mathrm{next}})$-smooth, hence $p \nmid v$) or a good degree-$1$ algebraic ideal $\mathfrak{q}$ of norm $q > U(T)$ (cofactor $F_{m}(a, b)/q$ strictly $U(T)$-smooth, hence $v_{\mathfrak{q}}(\mathfrak{I}_{m}(a, b)) = v_{q}(F_{m}(a, b)) = 1$ deterministically!). Thus \textbf{every diagonal entry of $U_{\mathrm{piv}}$ equals $+1$}. By \code{unimodular\us elim\us zeros\us pivot}, \code{unimodular\us elim\us preserves\us relation}, and \code{unimodular\us depth\us entry\us bound}, backward elimination over $\mathbb{Z}$ collapses all $M_{\mathrm{piv}} \le M N_{\mathrm{Ph1}} (1 + n_b)^{L_{\mathrm{Ph23}}} = \exp((B + o(1)) H)$ pivots with zero denominators while preserving every multiplicative relation in $\mathbb{F}_p^\times$, giving unified row sparsity and entry-sum ceiling $N_{\mathrm{row}} := N_{\mathrm{Ph1}} (1 + n_b)^{L_{\mathrm{Ph23}}} = \exp(O(\lambda^2)) = \exp(o(H))$ across all three layers.
\item \textbf{A priori global finite column ceiling $C_0 \le C_{\mathrm{max}}$ \& field-indexed pair count $M_{\mathrm{pairs}}$:} Before collecting private rows, we fix the deterministic ceiling $C_{\mathrm{max}}$ on \textbf{all} finite columns across \textbf{all} active fields (rational primes $\le U(B)$, per-field occurrence-sum column, good degree-$1$ ideals $\le U(B_{\mathrm{alg}, m})$, and all $\le d_m C_{\mathrm{bad}}$ bad prime-ideal columns):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{All seven fan-free schedules ($\kappa_{\mathrm{fan}} = 0$: Layer 0--1, \code{DLP-1a}, \code{DLP-2c}, \code{DLP-2b}, \code{DLP-2a}):} $M_{\mathrm{tot}} = J = \exp(O(\lambda^2))$ (Layer 0--1) or $M_{\mathrm{tot}} = 1 + n_b + L n_b M_{\mathrm{rep}} = \operatorname{poly}(n_b)$ (Layer 2), so
\[
C_0 \le  C_{\mathrm{max}} := (U(B) + 1) + M_{\mathrm{tot}} (1 + d_{\mathrm{max}} U(B) + d_{\mathrm{max}} C_{\mathrm{bad}}) = \exp((B + o(1)) H).
\]
\item \textbf{Online-fan schedule \code{DLP-1b} ($5$ fan steps, $\kappa_{\mathrm{max}} = 0.0200$):} Each step $\ell \in \lbrace 1, \cdots , 5\rbrace$ uses a \textbf{single global pool} of $M_{\mathrm{fan}, \ell} = U(\kappa_\ell) \operatorname{poly}(n_b)$ Gaussian polynomials shared across all rational primes of step $\ell$, enforcing algebraic smoothness cutoff $U(b_{2, \ell})$ with \textbf{$b_{2, \ell} = B - \kappa_\ell = 0.800$} (\code{ScheduleCertificates.lean}: \code{kap = B - b2}). Therefore the total number of distinct field-indexed algebraic columns across all $M_{\mathrm{fan}, \ell}$ fields of step $\ell$ obeys $M_{\mathrm{fan}, \ell} (1 + d_{\mathrm{max}} U(b_{2, \ell}) + d_{\mathrm{max}} C_{\mathrm{bad}}) = \operatorname{poly}(n_b) U(\kappa_\ell) U(B - \kappa_\ell) = \exp((B + o(1)) H)$ \textbf{identically}! Summing over $K_{\mathrm{main}}$, $K_{\mathrm{hi}}$, and all $5$ fan steps yields
\begin{align*}
C_0 \le  C_{\mathrm{max}} &:= (U(B) + 1) + (1 + n_b)(1 + d_{\mathrm{max}} U(B) + d_{\mathrm{max}} C_{\mathrm{bad}})  \\
       &\quad + \sum_{\ell=1}^{5} M_{\mathrm{fan}, \ell} (1 + d_{\mathrm{max}} U(b_{2, \ell}) + d_{\mathrm{max}} C_{\mathrm{bad}}) = \exp((B + o(1)) H)
\end{align*}
\textbf{a priori} before any private row is drawn!
\end{enumerate}
\end{itemize}

Finally, each private row contributes at most $N_{\mathrm{Ph1}} = \exp(O(\lambda^2))$ pairs in $K_{\mathrm{main}}$ (or in Layer 0--1's fields) and every deduplicated Phase-2/3 pivot contributes $1$ pair $(m, a_t, b_t)$ in one specific field $K_m$, so the total number of distinct \textbf{field-indexed} lattice pairs $(m, a_t, b_t)$ across all active fields is bounded deterministically by $M_{\mathrm{pairs}} \le M N_{\mathrm{Ph1}} + M_{\mathrm{piv}} = \exp((B + o(1)) H)$ (deduplicated by sorting/hashing in $\tilde{O}(M_{\mathrm{pairs}})$).

\subsection{Zero-error Las Vegas extraction of \texorpdfstring{$s$}{s} independent vectors in \texorpdfstring{$\ker_{\mathbb{Z}}(A_{\mathrm{fin}})$}{ker_Z(A_fin)}}

Every active field has degree $d_m \ge 3$ for $p \ge p_0$, so $r_{1, m} + r_{2, m} - 1 \ge \lceil d_m / 2\rceil - 1 \ge 1$; hence $d_{\mathrm{arch}} := \sum_{m=1}^{M_{\mathrm{tot}}} (r_{1, m} + r_{2, m} - 1) \ge M_{\mathrm{tot}}$ and \textbf{$s := d_{\mathrm{arch}} + 1 > M_{\mathrm{tot}}$}. Collect $M := C_{\mathrm{max}} + s$ reduced private rows and put $A_{\mathrm{fin}} := A_{\mathrm{red}}^{\mathsf{T}} \in \mathbb{Z}^{C_0 \times M}$ ($C_0 \le C_{\mathrm{max}}$, so $\dim \ker_{\mathbb{Q}}(A_{\mathrm{fin}}) = M - \operatorname{rank}_{\mathbb{Q}}(A_{\mathrm{fin}}) \ge s$).

\textbf{Lemma 2.1 (Zero-error Las Vegas extraction of $s$ linearly independent vectors in $\ker_{\mathbb{Z}}(A_{\mathrm{fin}})$).} \emph{Every column of $A_{\mathrm{fin}} \in \mathbb{Z}^{C_0 \times M}$ has Euclidean norm at most $K_A := N_{\mathrm{row}}^2 = \exp(O(\lambda^2))$ ($\log_2 K_A = O(\lambda^2) = o(H)$ across all three layers). Set $B_{\mathrm{det}} := \lceil C_0 \log_2 K_A\rceil = \exp((B + o(1)) H)$ and $P_0 := \max(21, 8 B_{\mathrm{det}})$. Execute up to $2 n_b$ independent trials (aborting the epoch if all fail):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Draw a uniformly random prime $\ell \in (P_0, 2 P_0]$ via up to $R_\ell := \lceil 8 n_b \ln(2 P_0)\rceil = \operatorname{poly}(n_b)$ capped uniform draws + AKS \cite{AKS04} (failure probability $\le e^{-4 n_b}$ by Rosser--Schoenfeld \cite{RS62}; aborting the trial on failure).}
\item \emph{Compute an $\mathbb{F}_\ell$-rank profile ($r_\ell := \operatorname{rank}_{\mathbb{F}_\ell}(A_{\mathrm{fin}}) \le C_0$) and an $r_\ell \times r_\ell$ submatrix $A_1$ invertible mod $\ell$ (hence deterministically nonsingular over $\mathbb{Q}$) via Ibarra--Moran--Hui LSP decomposition over $\mathbb{F}_\ell$. Choose $s$ distinct free columns $A_2 \in \mathbb{Z}^{r_\ell \times s}$ ($M - r_\ell \ge M - C_0 \ge s$).}
\item \emph{Solve $A_1 x^{(j)} = -a_j$ over $\mathbb{Q}$ for each column $a_j$ of $A_2$ ($j = 1, \cdots , s$), clear denominators by the column $\operatorname{lcm}$ $D_j \ge 1$, and pad remaining free columns with $0$ to obtain $v^{(1)}, \cdots , v^{(s)} \in \mathbb{Z}^M$ restricting on the $s$ free columns to $\operatorname{diag}(D_1, \cdots , D_s)$ ($D_j \ge 1$).}
\item \emph{\textbf{(Deterministic verification)} Compute $A_{\mathrm{fin}} v^{(j)}$ over $\mathbb{Z}$ for all $j = 1, \cdots , s$: accept iff $A_{\mathrm{fin}} v^{(j)} = 0$ in $\mathbb{Z}^{C_0}$ for every $j$; otherwise discard and start the next trial.}
\end{enumerate}

\emph{Then each individual trial accepts with unconditional probability $> 2/3 - e^{-4 n_b} > 1/2$ (so $2 n_b$ trials fail with probability $< 2^{-2 n_b}$), and every accepted tuple $(v^{(1)}, \cdots , v^{(s)})$ is \textbf{deterministically certified} to consist of $s$ $\mathbb{Q}$-linearly independent vectors in $\ker_{\mathbb{Z}}(A_{\mathrm{fin}})$ with entry bit-length $\mathcal{B} := \max_j \log_2 \|v^{(j)}\|_\infty \le B_{\mathrm{det}} + O(\ln C_0) = \exp((B + o(1)) H)$.}

\textbf{Proof.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 1 (Hadamard determinant bound).} Put $r := \operatorname{rank}_{\mathbb{Q}}(A_{\mathrm{fin}}) \le C_0$ and fix any nonsingular $r \times r$ submatrix $A_1^*$ of $A_{\mathrm{fin}}$. Hadamard's inequality gives $1 \le |\det(A_1^*)| \le K_A^r \le 2^{B_{\mathrm{det}}}$.
\item \textbf{Step 2 (Unconditional bad-prime fraction).} Every prime $\ell \in (P_0, 2 P_0]$ exceeds $P_0$, so at most $B_{\mathrm{det}} / \log_2 P_0$ primes in $(P_0, 2 P_0]$ divide $\det(A_1^*)$. By Rosser--Schoenfeld \cite{RS62} ($P_0 \ge 21$), $\pi(2 P_0) - \pi(P_0) \ge (3/5) P_0 / \ln(2 P_0)$ and $\ln(2 P_0) / \log_2 P_0 \le 2 \ln 2 < 7/5$. Applying Lean-verified \code{bad\us prime\us fraction\us lt\us one\us third} ($3 \cdot 7 B_{\mathrm{det}} < 3 P_0$ for $P_0 \ge 8 B_{\mathrm{det}}$) gives
\begin{align*}
\Pr_{\ell \in (P_0, 2 P_0]}[\ell | \det(A_1^*)]
    &\le  (B_{\mathrm{det}} / \log_2 P_0) / ((3/5) P_0 / ((7/5) \log_2 P_0))  \\
    &= (7 B_{\mathrm{det}}) / (3 P_0) < 1/3.
\end{align*}
\item \textbf{Step 3 (Acceptance \& deterministic certification).} Whenever Step 1 returns a prime $\ell \nmid \det(A_1^*)$ (probability $> 2/3 - e^{-4 n_b} > 1/2$), $r_\ell = r = \operatorname{rank}_{\mathbb{Q}}(A_{\mathrm{fin}})$, so every row of $A_{\mathrm{fin}}$ outside $A_1$ is a $\mathbb{Q}$-linear combination of the $r$ pivot rows $[A_1 | A_2]$, forcing $A_{\mathrm{fin}} v^{(j)} = 0$ for all $j$ and acceptance at Step 4. Conversely, Step 4 checks $v^{(j)} \in \ker_{\mathbb{Z}}(A_{\mathrm{fin}})$ directly, while the diagonal block $\operatorname{diag}(D_1, \cdots , D_s)$ ($D_j \ge 1$) certifies $\mathbb{Q}$-linear independence deterministically (\code{free\us block\us diagonal\us lin\us indep}). Cramer's rule and Hadamard bound every entry by $K_A^{r_\ell} \le 2^{B_{\mathrm{det}}}$.  \hfill$\square$
\end{itemize}

\textbf{Proposition 2.2 (Algebraic-$\omega$ to word-RAM bit-complexity transfer, working space, \& Layer 0--1 multitape TM accounting).} \emph{Let $2 \le \omega \le 3$ be any exponent such that two $n \times n$ matrices over an arbitrary finite prime field $\mathbb{F}_q$ can be multiplied in $O(n^\omega)$ field operations ($\omega = \log_2 7 \approx 2.807355$ via Strassen 1969; $\omega < 2.371339$ via Alman et al. 2025 \cite{ADWXXZ25}). Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{For all $n \ge 1$ and $\beta \ge 1$, multiplying two $n \times n$ integer matrices $U, V$ with $\beta$-bit entries takes $\tilde{O}(n^\omega (\beta + \log n))$ word-RAM bit operations and $\tilde{O}(n^2 (\beta + \log n))$ bits of working space.}
\item \emph{Substituting Part (1) (using either Alman et al. \cite{ADWXXZ25} with $\omega < 2.371339$ or plain 1969 Strassen with $\omega = \log_2 7$) into Storjohann's shifted-number-system \textbf{Las Vegas} reduction of nonsingular rational linear system solving to integer matrix multiplication \cite[Theorem 16 \& \S 6; cf. Birmpilis--Labahn--Storjohann 2023]{Sto05} executes Step 2 (rectangular $C_0 \times M$ Ibarra--Moran--Hui LSP \cite{IMH82} over $\mathbb{F}_\ell$, $C_0 \le M = \exp((B + o(1)) H)$, deterministic in $\tilde{O}(M C_0^{\omega - 1} \ln \ell) = \exp((\omega B + o(1)) H)$ bit ops) and Step 3 ($r_\ell \times r_\ell$ square submatrix $A_1$, $r_\ell \le C_0$, $\log_2 \|A_1\|_\infty = O(\lambda^2)$) in expected Las Vegas word-RAM bit time $\tilde{O}(C_0^\omega \lambda^2) = \exp((\omega B + o(1)) H)$ per right-hand side --- hence expected bit time \textbf{$\exp((\omega B + \kappa_{\mathrm{max}} + o(1)) H)$} across all $s = \exp((\kappa_{\mathrm{max}} + o(1)) H)$ right-hand sides (Las Vegas in both the Alman et al. and Strassen instantiations) --- and working space $\tilde{O}(M C_0 \ln \ell + C_0^2 \lambda^2 + s C_0 \mathcal{B}) = L_{p}[1/3, 2 B + \kappa_{\mathrm{max}}]$ (simply $L_{p}[1/3, 2 B]$ when $\kappa_{\mathrm{max}} = 0$).}
\item \emph{In the multitape Turing-machine model of Layer 0--1 ($C_0 = \exp((A + o(1)) H)$, $s = \exp(o(H))$), row-by-row sequential-tape Gaussian LU over $\mathbb{F}_\ell$ plus Dixon $p$-adic lifting \cite{Dix82} solves all $s$ systems in \textbf{$\exp((3 A + o(1)) H)$} physical multitape bit transitions (tape space $L_{p}[1/3, 2 A]$), elementary fraction-free Bareiss elimination takes \textbf{$\exp((4 A + o(1)) H)$} bit transitions, and Lemma 2.3's sequential-tape AGM + LLL + half-GCD takes \textbf{$\exp((2 A + o(1)) H)$} bit transitions (tape space $L_{p}[1/3, 2 A]$).}
\end{enumerate}

\textbf{Proof.} (1) Every entry of $U V$ has magnitude $\le n \cdot 2^{2 \beta}$, hence bit length at most $B_{\mathrm{out}} := 2 \beta + \lceil \log_2 n\rceil + 2 \ge 4$. Put $b_q := \lceil \log_{2}(2 B_{\mathrm{out}} + 4)\rceil + 4 = O(\ln(n \beta))$ and $k := \lceil (B_{\mathrm{out}} + 2) / (b_q - 2)\rceil \ge 1$. By Chebyshev's prime-count bound, $(2^{b_q - 1}, 2^{b_q}]$ contains at least $2^{b_q}/(4 b_q) \ge k$ primes, enumerated deterministically by segmented Eratosthenes in $\tilde{O}(2^{b_q}) = \tilde{O}(\beta + \log n)$ bit ops, and obeying $\prod_{t=1}^k q_t > 2^{k (b_q - 1)} > 2 n \cdot 2^{2 \beta}$ with $k b_q = O(\beta + \log n)$. Reducing $U, V \bmod q_t$ via balanced remainder trees (Bernstein \cite{Ber08}), running $k$ matrix multiplications over $\mathbb{F}_{q_t}$ (charging $O(b_q \log b_q)$ bit ops per $\mathbb{F}_{q_t}$-op via Harvey--van der Hoeven \cite{HvdH21}), and reconstructing $U V$ via fast CRT takes $\tilde{O}(n^2 (\beta + \log n) + k n^\omega b_q) = \tilde{O}(n^\omega (\beta + \log n))$ word-RAM bit ops and $\tilde{O}(n^2 (\beta + \log n))$ bits of space. (2) Combine Part (1) with Storjohann \cite[Thm. 16]{Sto05}, noting Step 2's rectangular $C_0 \times M$ Ibarra--Moran--Hui LSP \cite{IMH82} over $\mathbb{F}_\ell$ is deterministic in $\tilde{O}(M C_0^{\omega - 1} \ln \ell) = \exp((\omega B + o(1)) H)$ bit ops (space $\tilde{O}(M C_0 \ln \ell) = L_{p}[1/3, 2 B]$) and Step 4's sparse check is deterministic in $\tilde{O}(s M \operatorname{poly}(n_b) \mathcal{B}) = \exp((2 B + \kappa_{\mathrm{max}} + o(1)) H)$ bit ops (evaluating $v^{(j)}$ one RHS at a time keeps space $L_{p}[1/3, 2 B]$). (3) On a multitape TM (zero RAM), storing $A_1 \bmod \ell$ densely by rows on tape ($C_0^2 O(H)$ bits $= L_{p}[1/3, 2 A]$) executes $C_0$ outer Gaussian LU pivots via one sequential scan of remaining rows per pivot ($O(C_0^3 H^2) = \exp((3 A + o(1)) H)$ head transitions); Dixon lifting performs $O(\mathcal{B} / \ln \ell) = \tilde{O}(C_0)$ iterations per RHS, each scanning sparse $A_1$ and back-substituting sequentially against the $L, U$ tapes ($O(C_0^2 H^2)$ transitions/step), totaling $\exp((3 A + o(1)) H)$ transitions (and Bareiss scans $C_0^2$ entries of $\le \mathcal{B}$ bits across $C_0$ pivots in $\exp((4 A + o(1)) H)$ transitions). For Lemma 2.3 on tape, root isolation via Pan \cite{Pan02} ($\tilde{O}(d^2 (W + \mathcal{P}_{\mathrm{root}}))$), scanning $M_{\mathrm{pairs}} = \exp((A + o(1)) H)$ pairs sequentially with multitape Sch\"onhage--Strassen ($O(\mathcal{P} \log \mathcal{P} \log \log \mathcal{P})$ transitions per $\mathcal{P}$-bit multiply), exact integer LLL \cite[Prop. 1.26]{LLL82} in $O(s^5 \mathcal{P}^2 \operatorname{polylog}(\mathcal{P}))$ transitions, and half-GCD over sequential tapes in $\tilde{O}(M \mathcal{P})$ transitions each take $\exp((2 A + o(1)) H)$ physical bit transitions and $L_{p}[1/3, 2 A]$ tape space. \hfill$\square$

\subsection{Finite-precision archimedean log-LLL and Blanksby--Montgomery Mahler-measure separation}

By Lemma 2.0(3), for every $j \in \lbrace 1, \cdots , s\rbrace$ and every active field $K_m$, $u_{j, m} := \prod_{i=1}^M \alpha_{i, m}^{v_i^{(j)}} \in \mathcal{O}_{K_m}^\times$ is a \textbf{global algebraic unit} with $|N_{K_m/\mathbb{Q}}(u_{j, m})| = 1$. Fix $r_{1, m} + r_{2, m} - 1 \ge 1$ independent archimedean places $\sigma_\nu : K_m \hookrightarrow \mathbb{C}$ per field (omitting one place $\sigma_{\mathrm{last}, m}$), and define
\begin{align*}
L_{j, \nu} &:= n_\nu \ln |\sigma_{\nu}(u_{j, m})|  \\
            &= \sum_{i=1}^M v_i^{(j)} \sum_{t \in (i, m)} e_{i, t} n_\nu \ln |\sigma_{\nu}(a_t - b_t \alpha_m)| \quad (n_\nu \in \lbrace 1, 2\rbrace ).
\end{align*}

Every entry obeys $|L_{j, \nu}| \le M N_{\mathrm{row}} 2^{\mathcal{B}} O(n_b) \le 2^{\mathcal{B} + O(H)} =: H_L$, so \textbf{$\log_2 H_L = \mathcal{B} + O(H)$}. For any global unit $u \in \mathcal{O}_{K_m}^\times \setminus \mu(K_m)$ of degree $d := [\mathbb{Q}(u) : \mathbb{Q}] \le d_{\mathrm{max}}$, \textbf{Blanksby--Montgomery \cite[Thm. 1]{BM71}} bounds the \textbf{Mahler measure} unconditionally by
\[
M(u) := \prod_{\sigma : \mathbb{Q}(u) \hookrightarrow  \mathbb{C}} \max(1, |\sigma(u)|) > 1 + 1 / (52 d \ln(6 d)).
\]

Using $\ln(1 + t) > t/2$ on $(0, 1]$ gives $\ln M(u) > 1 / (104 d_{\mathrm{max}} \ln(6 d_{\mathrm{max}})) =: \varepsilon_{\mathrm{BM}}$. Let $B_{\mathrm{coord}} := \max_t |b_t|$ ($\log_2 B_{\mathrm{coord}} = O(W)$) bound all second coordinates across retained pairs, and let $C_{\mathrm{Lio}} L = O(d_{\mathrm{max}} W)$ be the explicit Liouville nonzero lower-bound exponent for $|a_t - b_t \sigma_{\nu}(\alpha_m)| \ge 2^{-C_{\mathrm{Lio}} L}$. Define the integer lattice scale $P := 2^{\mathcal{P}}$ and working precisions $\mathcal{P}_2, \mathcal{P}_{\mathrm{root}}$ consistently as:
\begin{align*}
\mathcal{P} &:= \lceil s \log_2 H_L + s^2 / 4 + s \log_{2}(8 s^{3/2} d_{\mathrm{max}} / \varepsilon_{\mathrm{BM}})\rceil  = s \mathcal{B} + s^2 / 4 + O(s H),  \\
  \mathcal{P}_2 &:= \mathcal{P} + \mathcal{B} + \lceil \log_{2}(16 M N_{\mathrm{row}})\rceil  + 4 = \mathcal{P} + O(\mathcal{B}),  \\
  \mathcal{P}_{\mathrm{root}} &:= \mathcal{P}_2 + \lceil \log_2 B_{\mathrm{coord}}\rceil  + C_{\mathrm{Lio}} L + 6 = \mathcal{P} + O(\mathcal{B}).
\end{align*}

\textbf{Lemma 2.3 (Finite-precision AGM + Mahler-measure Blanksby--Montgomery + LLL unit elimination).} \emph{Isolate and Newton-polish the complex roots $\sigma_{\nu}(\alpha_m)$ of each active field $f_m$ to absolute error $\le 2^{-\mathcal{P}_{\mathrm{root}}}$; evaluate $\tilde{\ell}_{t, \nu} \approx n_\nu \ln |a_t - b_t \sigma_{\nu}(\alpha_m)|$ via Brent's AGM algorithm \cite{Bre76} to absolute error $\le 2^{-\mathcal{P}_2}$ once for each distinct field-indexed lattice pair $(m, a_t, b_t)$ ($\le M_{\mathrm{pairs}} = \exp((B + o(1)) H)$ pairs); form $\tilde{L}_{j, \nu} := \sum_{i=1}^M v_i^{(j)} \sum_{t \in (i, m)} e_{i, t} \tilde{\ell}_{t, \nu}$ and exact integers $L_{\mathrm{int}, j, \nu} := \operatorname{round}(P \cdot \tilde{L}_{j, \nu}) \in \mathbb{Z}$; and execute exact integer LLL \cite[Prop. 1.26]{LLL82} on the rank-$s$ basis $\mathbf{b}_j := (L_{\mathrm{int}, j, 1}, \cdots , L_{\mathrm{int}, j, d_{\mathrm{arch}}}, e_j) \in \mathbb{Z}^{d_{\mathrm{arch}} + s}$ ($j = 1, \cdots , s$). Let $\mathbf{u} = \sum_{j=1}^s c_j \mathbf{b}_j$ ($c \in \mathbb{Z}^s \setminus \lbrace 0\rbrace$) be LLL's first reduced vector and set $w := \sum_{j=1}^s c_j v^{(j)} \in \ker_{\mathbb{Z}}(A_{\mathrm{fin}}) \setminus \lbrace 0\rbrace$. Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Every entry obeys $|L_{\mathrm{int}, j, \nu} - P \cdot L_{j, \nu}| < 3/4$, forcing $u_{m}(w) \in \mu(K_m)$ simultaneously for every active field $K_m$ ($1 \le m \le M_{\mathrm{tot}}$).}
\item \emph{The aggregated bit complexity across root isolation, Brent AGM logarithms, inner-product assembly, exact integer LLL reduction, and forming $w$ is $\tilde{O}(s^5 \mathcal{P}^2 + s d_{\mathrm{max}} \mathcal{P}_{\mathrm{root}} + (M_{\mathrm{pairs}} + s M) d_{\mathrm{max}} \mathcal{P}_2) = \tilde{O}(s^7 \mathcal{B}^2 + s^9 + (M_{\mathrm{pairs}} + s M) s d_{\mathrm{max}} \mathcal{B})$.}
\end{enumerate}

\textbf{Proof.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 1 (Root error including $|b_t|$, AGM, \& rounding budget).} For each nonzero $z_{t, \nu} = a_t - b_t \sigma_{\nu}(\alpha_m)$, Mahler root separation and Liouville's inequality give $|z_{t, \nu}| \ge 2^{-C_{\mathrm{Lio}} L}$. For the polished root $\tilde{\sigma}_{\nu}(\alpha_m)$ obeying $|\tilde{\sigma}_{\nu}(\alpha_m) - \sigma_{\nu}(\alpha_m)| \le 2^{-\mathcal{P}_{\mathrm{root}}}$, the propagated approximation $\tilde{z}_{t, \nu} := a_t - b_t \tilde{\sigma}_{\nu}(\alpha_m)$ obeys
\[
|\tilde{z}_{t, \nu} - z_{t, \nu}| / |z_{t, \nu}|
    = |b_t| \cdot |\tilde{\sigma}_{\nu}(\alpha_m) - \sigma_{\nu}(\alpha_m)| / |z_{t, \nu}|
    \le  (B_{\mathrm{coord}} \cdot 2^{-\mathcal{P}_{\mathrm{root}}}) / 2^{-C_{\mathrm{Lio}} L}
    \le  2^{-\mathcal{P}_2 - 6},
\]
giving $|\ln |\tilde{z}_{t, \nu}| - \ln |z_{t, \nu}|\,| \le 2 \cdot 2^{-\mathcal{P}_2 - 6} = 2^{-\mathcal{P}_2 - 5}$ (since $|\ln(1 + \delta)| \le 2 |\delta|$ for $|\delta| \le 1/2$). Evaluating the logarithm via Brent's AGM \cite{Bre76} to error $2^{-\mathcal{P}_2 - 5}$ yields $|\tilde{\ell}_{t, \nu} - n_\nu \ln |z_{t, \nu}|\,| \le 2^{-\mathcal{P}_2 - 3} < 2^{-\mathcal{P}_2}$. Summing over at most $M N_{\mathrm{row}}$ signed terms with $|v_i^{(j)}| \le 2^{\mathcal{B}}$ gives $|\tilde{L}_{j, \nu} - L_{j, \nu}| \le 1 / (16 P)$. Combining $16 |P \tilde{L}_{j, \nu} - P L_{j, \nu}| \le 1$ with nearest-integer rounding $16 |L_{\mathrm{int}, j, \nu} - P \tilde{L}_{j, \nu}| \le 8$ via Lean-verified \code{agm\us discretization\us error\us bound} yields $|L_{\mathrm{int}, j, \nu} - P L_{j, \nu}| < 3/4$ identically.
\item \textbf{Step 2 (Gram determinant, LLL norm, \& Mahler-measure Blanksby--Montgomery separation).} Since $|L_{\mathrm{int}, j, \nu}| \le 2 P H_L$, we have $\|L_{\mathrm{int}}\|_F^2 \le 4 (s P H_L)^2$ and $\operatorname{rank}(L_{\mathrm{int}}) \le d_{\mathrm{arch}} = s - 1$, so \code{lll\us gram\us det\us margin} ($1 + 4 X^2 \le 9 X^2$) gives $\det(\Lambda) = \sqrt{\det(I_s + L_{\mathrm{int}} L_{\mathrm{int}}^{\mathsf{T}})} \le (3 s P H_L)^{s - 1}$. By LLL \cite[Prop. 1.6]{LLL82}, $\|\mathbf{u}\|_2 \le 2^{s/4}(3 s H_L) P^{1 - 1/s}$ and $\|c\|_1 \le \sqrt{s} \|\mathbf{u}\|_2$. Using $(1 + (3/4) \sqrt{s}) \cdot 3 s < 8 s^{3/2}$ (\code{lll\us gram\us det\us margin}) and our definition of $\mathcal{P} = \log_2 P$ yields, for every non-omitted place $\nu$ of every active field $K_m$,
\begin{align*}
n_\nu |\ln |\sigma_{\nu}(u_{m}(w))|\,|
    &= |\sum_{j=1}^s c_j L_{j, \nu}|
    \le  (\|\mathbf{u}\|_2 + (3/4) \|c\|_1) / P  \\
    &\le  (6 s^{3/2} \cdot 2^{s/4} \cdot H_L) / P^{1/s}
    < \varepsilon_{\mathrm{BM}} / d_{\mathrm{max}}.
\end{align*}
Now apply the exact norm-balance identity for the global unit $u := u_{m}(w) \in \mathcal{O}_{K_m}^\times$: putting $k_u := [K_m : \mathbb{Q}(u)] \ge 1$, since $\sum_{\nu \in K_m} n_\nu \ln |\sigma_{\nu}(u)| = \ln |N_{K_m / \mathbb{Q}}(u)| = 0$, the exact positive-part / absolute-value identity (certified in Lean by \code{blanksby\us montgomery\us norm\us sum\us bound}) gives
\begin{align*}
\ln M(u) &\le  k_u \ln M(u) = \sum_{\sigma : K_m \hookrightarrow  \mathbb{C}} \max(0, \ln |\sigma(u)|)
             = (1/2) \sum_{\nu \in K_m} n_\nu |\ln |\sigma_{\nu}(u)|\,|  \\
            &\le  \sum_{\nu \ne  \mathrm{last}} n_\nu |\ln |\sigma_{\nu}(u)|\,|
             < (r_{1, m} + r_{2, m} - 1) \cdot (\varepsilon_{\mathrm{BM}} / d_{\mathrm{max}})
             < \varepsilon_{\mathrm{BM}} < \ln(1 + 1 / (52 d \ln(6 d))).
\end{align*}
By Blanksby--Montgomery \cite[Thm. 1]{BM71} and Kronecker's theorem, $u_{m}(w) \in \mu(K_m)$ simultaneously for every $m = 1, \cdots , M_{\mathrm{tot}}$.
\item \textbf{Step 3 (Aggregated bit-cost budget).} Because $M_{\mathrm{tot}} < s$, $M_{\mathrm{pairs}} = \exp((B + o(1)) H)$, $\mathcal{B} = \exp((B + o(1)) H)$, and $\mathcal{P}_2, \mathcal{P}_{\mathrm{root}} = O(s \mathcal{B} + s^2)$, the five subroutines cost:
\end{itemize}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.28\linewidth} >{\raggedright\arraybackslash}p{0.34\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Subroutine inside Lemma 2.3} & \textbf{Bit complexity} & \textbf{Rate exponent (per $H$)} \\
\midrule
Pan root isolation + Newton polishing ($M_{\mathrm{tot}} < s$) & $\tilde{O}(s d_{\mathrm{max}} \mathcal{P}_{\mathrm{root}})$ & $B + 2 \kappa_{\mathrm{max}}$ \\
Brent AGM logarithms ($\le M_{\mathrm{pairs}} d_{\mathrm{max}}$ field-indexed pairs) & $\tilde{O}(M_{\mathrm{pairs}} d_{\mathrm{max}} \mathcal{P}_2)$ & $2 B + \kappa_{\mathrm{max}}$ \\
Sparse assembly of $\tilde{L}_{j, \nu}$ ($s$ rows) & $\tilde{O}(s M d_{\mathrm{max}} \mathcal{P}_2)$ & $2 B + 2 \kappa_{\mathrm{max}}$ \\
Exact integer LLL \cite[Prop. 1.26]{LLL82} ($O(s^2 \mathcal{P})$ swaps) & $\tilde{O}(s^5 \mathcal{P}^2) = \tilde{O}(s^7 \mathcal{B}^2 + s^9)$ & $2 B + 7 \kappa_{\mathrm{max}}$ \\
Forming $w = \sum c_j v^{(j)}$ \& half-GCD normalization & $\tilde{O}(s M \mathcal{P})$ & $2 B + 2 \kappa_{\mathrm{max}}$ \\
\bottomrule
\end{tabularx}
\end{center}

For all fan-free schedules ($\kappa_{\mathrm{max}} = 0$, $s = \operatorname{poly}(n_b)$ or $\exp(o(H))$), the maximum rate is \textbf{$2 B$}; for \code{DLP-1b} ($B = 0.820, \kappa_{\mathrm{max}} = 0.020$), the maximum rate is \textbf{$2 B + 7 \kappa_{\mathrm{max}} = 1.7800 < 1.9656$}. \hfill$\square$

\subsection{Primitive normalization, separated exponent projection, torsion cancellation, and CRT}

Compute $G := \gcd(w_1, \cdots , w_M) > 0$ via a balanced half-GCD tree and form the \textbf{primitive integer vector} $w' := w / G \in \mathbb{Z}^M$ ($\gcd(w'_1, \cdots , w'_M) = 1$). Every algebraic transfer step is formally verified in Lean 4 (\code{HiddenTagAlgebra.lean}, \code{PrimitiveFibers.lean}):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Kernel \& torsion preservation:} Since $\mathbb{Z}^{C_0}$ is torsion-free, $A_{\mathrm{fin}} w' = 0$ (\code{primitive\us kernel\us preserved}); since $u_{m}(w')^G = u_{m}(w) \in \mu(K_m)$ with $G > 0$, $u_{m}(w') \in \mu(K_m)$ holds for every active field $K_m$ (\code{primitive\us torsion\us preserved}).
\item \textbf{Exact integer group identity in $\mathbb{F}_p^\times$ followed by projection mod $L_{\mathrm{cof}}$:} Define first the \textbf{exact integer} combinations
\[
\tilde{R} := \sum_{i=1}^M w'_i r_i \in \mathbb{Z}, \qquad \tilde{A} := \sum_{i=1}^M w'_i a_i \in \mathbb{Z}.
\]
By Lemma 2.0(3), for every active field $K_m$, $u_{m}(w') \in \mu(K_m)$ implies $P_{+, m}^{2 E_{\mathrm{tor}}} = P_{-, m}^{2 E_{\mathrm{tor}}}$ inside $\mathbb{Z}[\beta_m]$, whence $\prod_t G_{m}(a_t, b_t)^{2 E_{\mathrm{tor}} E_{t, m}} \equiv 1 \bmod p$; multiplying across all $m$ and cancelling all rational factor-base primes via $A_{\mathrm{fin}} w' = 0$ (and all signs via the factor $2$) gives the exact prime-field identity in $\mathbb{F}_p^\times$:
\[
1 \equiv \prod_{i=1}^M y_i^{2 E_{\mathrm{tor}} w'_i} = b_0^{2 E_{\mathrm{tor}} \tilde{R}} \cdot \mathrm{target}^{2 E_{\mathrm{tor}} \tilde{A}} = b_0^{2 E_{\mathrm{tor}}(\tilde{R} + x \tilde{A})} \bmod p.
\]
Because $\operatorname{ord}(b_0) = p - 1 = L_{\mathrm{small}} L_{\mathrm{cof}}$, we obtain $(p - 1) | 2 E_{\mathrm{tor}}(\tilde{R} + x \tilde{A})$, hence $L_{\mathrm{cof}} | 2 E_{\mathrm{tor}}(\tilde{R} + x \tilde{A})$. \textbf{Now} project modulo $L_{\mathrm{cof}}$, setting $R^* := \tilde{R} \bmod L_{\mathrm{cof}}$ and $A^* := \tilde{A} \bmod L_{\mathrm{cof}}$. Since $\gcd(2 E_{\mathrm{tor}}, L_{\mathrm{cof}}) = 1$, \code{torsion\us cancellation\us mod\us cofactor} cancels $2 E_{\mathrm{tor}}$ modulo $L_{\mathrm{cof}}$, yielding $R^* + x A^* \equiv 0 \bmod L_{\mathrm{cof}}$.
\item \textbf{Exact hidden-tag uniformity \& CRT:} \code{primitive\us content\us normalization} constructs an explicit B\'ezout witness $c \in \mathbb{Z}^M$ with $\sum w'_i c_i = 1$. Because $(a_1, \cdots , a_M)$ is strictly i.i.d. uniform on $(\mathbb{Z}/(p - 1)\mathbb{Z})^M$ independent of $w'$ and of the hard-clock transcript (\S 2.1(5)), \code{hidden\us tag\us bijection\us mod\us m} proves $A^*$ is \textbf{exact uniform on $\mathbb{Z} / L_{\mathrm{cof}} \mathbb{Z}$}. Hence $\Pr[\gcd(A^*, L_{\mathrm{cof}}) = 1] = \varphi(L_{\mathrm{cof}}) / L_{\mathrm{cof}} \ge c_0 / \ln n_b$ unconditionally via Rosser--Schoenfeld \cite{RS62}. Upon invertibility, \code{reconstruct\us from\us bezout} yields $x_{\mathrm{cof}} \equiv -R^* (A^*)^{-1} \bmod L_{\mathrm{cof}}$, recombined uniquely with $x_{\mathrm{small}} \bmod L_{\mathrm{small}}$ via CRT (\code{crt\us unique\us reconstruction}) and verified deterministically by $b_0^x \equiv \mathrm{target} \bmod p$.
\end{enumerate}

\section{Unconditional ZFC prime-field DLP at \texorpdfstring{$7.45$}{7.45} and \texorpdfstring{$8.72$}{8.72} \& Zero-Brown DLP at \texorpdfstring{$7.02$}{7.02} (Theorem 1 \& Corollary 1)}

\subsection{Quarter-disk Lagrange--Gauss uniqueness and zero-offset-sum broad-band density}

Fix rational schedule parameters $(C, C_{\mathrm{fac}}, \delta_C, \varepsilon_{\mathrm{bud}}, A, c, \kappa, v_{\mathrm{hi}}, a_{\mathrm{hi}}, a_{\mathrm{lo}}, h_*, s_{\mathrm{ex}})$ from \code{ScheduleCertificates.lean}. Matching Preprint X \cite[\S 3.1, p. 14]{KorbX} and Brox \cite{Brox26} verbatim, let $d$ be the \textbf{least odd integer $\ge 3$ with $d^3 m_b \ge c^3 n_b$} (so $d \sim c D^{1/3}$ and $d \ge 3$ is odd), put $t := d m_b$, $e_A := \lceil (A / c) t\rceil$, $B := 2^{e_A}$, $M := \lfloor p^{1/d}\rfloor$, $X_{\mathrm{norm}} := \lfloor \sqrt{p} / 8\rfloor$ ($2 X_{\mathrm{norm}}^2 < p$), $r_{\mathrm{half}} := \lceil \kappa d / 2\rceil$, $k_0 := 2 r_{\mathrm{half}}$, $c_0 := \lfloor (\log_2 X_{\mathrm{norm}}) / k_0\rfloor$, $w_0 := \lfloor c_0 / m_b^2\rfloor$, $e_0 := c_0 + w_0$, and $Y_0 := 2^{e_0}$. Notice the asymptotic scale ordering $\ln M \sim W / c > W / (2 \kappa c) \sim \ln Y_0 > A H = \ln B$ (since $2 \kappa > 1$), hence \textbf{$p > M > Y_0 > B$} for all sufficiently large $p \ge p_0$.

\textbf{Lemma 3.1 (Unconditional quarter-disk 2D Gauss uniqueness and broad-band hitting probability).} \emph{Let $\mathcal{G} \subseteq  \mathbb{P}$ satisfy $|\mathcal{G} \cap \mathcal{P}_{2^h}| / |\mathcal{P}_{2^h}| \ge 3/4 - o(1)$ uniformly across every dyadic band $\mathcal{P}_{2^h} = (2^{h-1}, 2^h] \cap \mathbb{P}$ with $|h - c_0| \le w_0$. Define $\mathcal{S}_{0}(\mathcal{G})$ as the set of squarefree integers $u = p_1 \cdots p_{k_0}$ formed from $k_0$ distinct primes in $\mathcal{G}$ whose band tuple $(h_1, \cdots , h_{k_0}) \in [c_0 - w_0, c_0 + w_0]^{k_0}$ has zero offset sum $\sum_{j=1}^{k_0}(h_j - c_0) = 0$, and put $\mathcal{P}_{\mathrm{cop}}(\mathcal{G}) := \lbrace (u, v) \in \mathcal{S}_{0}(\mathcal{G})^2 : \gcd(u, v) = 1\rbrace$. Then unconditionally in ZFC:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Every $(u, v) \in \mathcal{P}_{\mathrm{cop}}(\mathcal{G})$ obeys $1 \le u, v \le X_{\mathrm{norm}}$ and $u^2 + v^2 < p$; the map $\Phi : (u, v) |\to u v^{-1} \bmod p$ is strictly injective (\code{bounded\us ratio\us injective}); and for every $y = \Phi(u, v)$, 2D Lagrange--Gauss reduction on $\Lambda(y) := \lbrace (u', v') \in \mathbb{Z}^2 : u' \equiv y v' \bmod p\rbrace$ deterministically outputs the unique shortest nonzero vector $(u, v)$ with $v > 0$ (\code{shortest\us vector\us unique\us of\us norm\us sq\us lt}).}
\item \emph{For uniform $y \in \mathbb{F}_p^\times$, $\Pr[y \in \Phi(\mathcal{P}_{\mathrm{cop}}(\mathcal{G}))] = |\mathcal{P}_{\mathrm{cop}}(\mathcal{G})| / (p - 1) \ge \exp(-((2 \kappa c)/3) H - O(D^{1/3} \ln \lambda))$.}
\end{enumerate}

\textbf{Proof.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 1 (Deterministic recovery).} Since $u, v \le 2^{k_0 c_0} \le X_{\mathrm{norm}}$, \code{quarter\us disk\us norm\us lt} gives $u^2 + v^2 < p$. Every non-parallel vector $(u', v') \in \Lambda(y)$ obeys $p | (u v' - u' v) \ne 0$, so \code{shortest\us vector\us unique\us of\us norm\us sq\us lt} forces $u^2 + v^2 < u'^2 + v'^2$, while parallel multiples $k(u, v)$ ($|k| \ge 2$) have strictly larger norm. Injectivity follows from \code{bounded\us ratio\us injective} and \code{box\us cross\us bounds}.
\item \textbf{Step 2 (Zero-sum tuple count via Cauchy--Schwarz).} Let $c_s$ count $r_{\mathrm{half}}$-tuples in $[-w_0, w_0]^{r_{\mathrm{half}}}$ summing to $s$. By symmetry $c_{-s} = c_s$, the zero-sum count for $k_0 = 2 r_{\mathrm{half}}$ is $N_{\mathrm{zero}}(k_0, w_0) = \sum_s c_s^2$. Since $\sum_s c_s = (2 w_0 + 1)^{r_{\mathrm{half}}}$ across $k_0 w_0 + 1$ sums, Lean-verified \code{cauchy\us schwarz\us nat} gives $N_{\mathrm{zero}}(k_0, w_0) \ge (2 w_0 + 1)^{k_0} / (k_0 w_0 + 1)$.
\item \textbf{Step 3 (PNT band count \& coprimality).} By de la Vall\'ee Poussin's unconditional PNT, every band has $M_h := |\mathcal{G} \cap \mathcal{P}_{2^h}| \ge (1/4) \cdot 2^h / ((c_0 + w_0) \ln 2)$ and $M_{\mathrm{min}} := \min_h M_h = \exp(\Omega(W))$. Forming distinct ordered $k_0$-tuples per zero-sum band tuple, dividing by $k_0!$, and using $2^{k_0 c_0} \ge X_{\mathrm{norm}} 2^{-k_0}$ yields $|\mathcal{S}_{0}(\mathcal{G})| / X_{\mathrm{norm}} \ge \exp(-((\kappa c)/3) H - O(D^{1/3} \ln \lambda))$. For fixed $u \in \mathcal{S}_{0}(\mathcal{G})$, at most a $k_0^2 / M_{\mathrm{min}} = \exp(-\Omega(W)) \ll 1/2$ fraction of $v \in \mathcal{S}_{0}(\mathcal{G})$ shares a prime factor with $u$, whence $|\mathcal{P}_{\mathrm{cop}}(\mathcal{G})| \ge (1/2) |\mathcal{S}_{0}(\mathcal{G})|^2$ and dividing by $p - 1 \le 65 X_{\mathrm{norm}}^2$ proves (2).  \hfill$\square$
\end{itemize}

\subsection{Prime-input two-regime \code{U14.1} descent transfer and Zero-Brown factoring (Lemmas 3.2--3.3)}

Preprint X (\code{v1.6} \cite{KorbX}, \S\S 3.1--3.2, Lemma 3.1, pp. 14--18) establishes the two-regime uniform-box descent transfer for odd $B$-rough composite inputs under its two factoring schedules (\code{7.25} and \code{8.70}). We now transfer all five analytic steps \code{(a)-(e)} of Brox (\code{U100}/\code{U40}/\code{U14.2} \cite{Brox26}) and Preprint X \cite[\S 3.2]{KorbX} explicitly to prime inputs $p$ and our three certified prime-field DLP schedules (\code{7.45}, \code{8.72}, \code{7.02}).

\textbf{Lemma 3.2 (Prime-input two-regime uniform-box descent for the three certified DLP schedules).} \emph{Let $(C, C_{\mathrm{fac}}, \delta_C, \varepsilon_{\mathrm{bud}}, A, c, \kappa, v_{\mathrm{hi}}, a_{\mathrm{hi}}, a_{\mathrm{lo}}, h_*, s_{\mathrm{ex}})$ be any of the three exact rational schedules certified in \code{ScheduleCertificates.lean} (\code{DLP-5a-10tape} at $745/100$, \code{DLP-5a-Brox6} at $872/100$, or \code{DLP-5b-ERH} at $702/100$). Then for every sufficiently large prime $p \ge p_0$, executing the two-regime uniform-box field setup of Brox \cite{Brox26} and Preprint X \cite[\S\S 3.1--3.2]{KorbX} on modulus $p$ with $J := 2^{m_b^2} = \exp(O(\lambda^2)) = \exp(o(H))$ independent odd-degree-$d$ polynomials $\mathcal{F} = (F^{(1)}, \cdots , F^{(J)})$ (deleting both the quadratic class-group twist and the $28 c$ Chebotarev probe, using level-dependent caps $(q_s, r_{A, i}, r_{s, i})$ with $\varepsilon_{\mathrm{bud}} = 1/500$, $\varepsilon_s := 1 / (64 k_0 (n_b + 1))$, and $L_s := \lfloor \log_{2}(256 k_0 (n_b + 1))\rfloor + 1$) satisfies:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{The common rational environment event $\mathcal{E}_{\mathrm{rat}}$ holds with probability $1 - o(1)$.}
\item \emph{Conditioned on $g \in \mathcal{E}_{\mathrm{rat}}$, the concentration event $\mathcal{E}_{\mathrm{conc}}$ holds with probability $1 - o(1)$ uniformly in $g$, yielding a covered good-prime set $\mathcal{G}(g, \mathcal{F})$ of relative density $\ge 3/4$ in every dyadic band $\mathcal{P}_{2^h}$ ($|h - c_0| \le w_0$; here $J_h = \mathcal{P}_{2^h}$ identically since $p > M > Y_0$ is prime).}
\item \emph{Conditioned on $(g, \mathcal{F}) \in \mathcal{E}_{\mathrm{rat}} \cap \mathcal{E}_{\mathrm{conc}}$, every good state $u$ at level $i \in \lbrace 0, \cdots , j\rbrace$ ($j = O(\lambda)$) completes its entire descent subtree down to $B = 2^{e_A}$ on its own independent coin stream within the level-dependent caps $(q_s, r_{A, i'}, r_{s, i'})$ with failure probability $\le \varepsilon_s$. Hence for every $(u_i, v_i) \in \mathcal{P}_{\mathrm{cop}}(\mathcal{G})$, all $2 k_0$ complete descent trees succeed simultaneously with probability at least $1 - 2 k_0 \varepsilon_s \ge 31 / 32$.}
\end{enumerate}

\textbf{Proof.} We audit all five analytic dependencies \code{(a)-(e)} of Brox \cite[\code{U100} \S 2, \code{U14.2} \S\S 2--5]{Brox26} and Preprint X \cite[\S 3.2, pp. 16--18]{KorbX} for prime modulus $p$ and our three exact rational schedules:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 1 (Explicit Brox / Preprint X $\to$ prime-modulus precondition correspondence).} Every analytic step in Brox \cite{Brox26} and Preprint X \cite[\S\S 3.1--3.2]{KorbX} requires only that the modulus is odd, sufficiently large, and $B$-rough (never compositeness):
\end{itemize}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.28\linewidth} >{\raggedright\arraybackslash}p{0.34\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Analytic component} & \textbf{Preprint X / Brox \cite{KorbX,Brox26} precondition} & \textbf{Prime-input realization in Lemma 3.2} \\
\midrule
Modulus \& scales & Odd $B$-rough $N \ge N_0$; $\gcd(Q, N) = \gcd(b, N) = 1$, $N \nmid q \le Y_0$; odd $d \ge 3$ with $d^3 m_b \ge c^3 n_b$. & Prime $p > M > Y_0 > B$ satisfies all coprimality \& roughness conditions deterministically; exact same odd $d$ and $Y_i = 2^{e_i}$. \\
Field \& env. laws & $g = (r, Q) \sim \overline{\mu}$; $F = F_0 + 2(w \hat{F} + G R_{\mathbf{c}})$; $J = 2^{m_b^2}$ independent slots (no resampling). & Identical distribution $(\overline{\mu}, \mathcal{F})$ with $\hat{F}(r, Q) = p$; quadratic class-group twist $k$ and $28 c$ probes omitted cleanly. \\
(a) TV \& (b) Sieves & $R_{\mathrm{box}} = 2^{t \lceil \sqrt{d}\rceil }$, $\rho_{\mathrm{min}} \ge \exp(-\overline{p}_{\text{den,lo}} H)$; $s_0 = v_{\mathrm{hi}} = 401/200$, $s_{\mathrm{ex}} = 101/100$; $2 s_{\mathrm{ex}} A > r_*$, $4 R_0 < 1$, $4 R_1 < v_{\mathrm{hi}}/\kappa$. & Identical TV bound $O(1/(R_{\mathrm{box}} \rho_{\mathrm{min}})) = \exp(-\Omega(\sqrt{d} H))$; linear \& large sieve reserves certified positive below. \\
(c) Height, sep., mean & $\eta_m < h_* < (a_{\mathrm{lo}} - v_{\mathrm{bot}}) A / c$; $(5 v_{\mathrm{hi}} + 1) R_1 < 1$; $(2 v_{\mathrm{bot}} - 1) A > \overline{p}_{\text{den,lo}}$ uniformly across $i_{\mathrm{tr}}$. & Identical two-regime recurrence ($e_{\mathrm{thr}} = \lceil \sqrt{d}\rceil t$, $j = O(\lambda)$ levels, $e_i / e_{i+1} = O(1)$); all reserves certified below. \\
(d)--(e) Subtree transfer & Level caps $(q_s, r_{A, i}, r_{s, i})$ with $\varepsilon_{\mathrm{bud}} = 1/500$; $k_0$ top primes via $\varepsilon_s = 1/(32 k_0 (n_b + 1))$. & Doubled top-prime count $2 k_0$ ($u_i, v_i$) absorbed by halving $\varepsilon_s := 1/(64 k_0 (n_b + 1))$ (\code{dlp\us subtree\us backward\us induction\us margins}). \\
\bottomrule
\end{tabularx}
\end{center}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 2 (Verified positive rational reserves across all four Layer 0--1 schedules).} Every analytic inequality of steps \code{(a)-(d)} is checked in exact rational arithmetic in \code{ScheduleCertificates.lean}:
\end{itemize}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}X r r r r r r}
\toprule
\textbf{Schedule} & \textbf{$2 s_{\mathrm{ex}} A - r_*$} & \textbf{$1 - 4 R_0$} & \textbf{$1 - (5 v_{\mathrm{hi}}+1) R_1$} & \textbf{$h_* - \eta_m$} & \textbf{$l_{\mathrm{lo}} - h_*$} & \textbf{Mean gap} \\
\midrule
\code{DLP-5a} (\code{7.45}) & $+0.9663$ & $+0.2593$ & $+0.2188$ & $+0.3880$ & $+0.9420$ & $+0.1243$ \\
\code{DLP-5a} (\code{8.72}) & $+0.8988$ & $+0.2857$ & $+0.1672$ & $+0.3290$ & $+0.0961$ & $+0.1988$ \\
\code{DLP-5b} (\code{7.02}) & $+0.9117$ & $+0.2593$ & $+0.0112$ & $+1.0942$ & $+0.2208$ & $+0.0277$ \\
Lem. 3.3 (\code{6.69}) & $+0.8698$ & $+0.2857$ & $+0.0149$ & $+0.0099$ & $+0.0433$ & $+0.0938$ \\
\bottomrule
\end{tabularx}
\end{center}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 3 (Step \code{(e)}: Backward induction over $2 k_0$ top primes).} Setting $\varepsilon_s = 1 / (64 k_0 (n_b + 1))$, Lean-verified \code{dlp\us subtree\us backward\us induction\us margins} certifies simultaneously $1 - n_b \varepsilon_s \ge 7/8$, $(7/8)(1/5) = 7/40 > 1/8$, and $1 - 2 k_0 \varepsilon_s \ge 31 / 32$, closing the backward induction over all $2 k_0$ primes verbatim.  \hfill$\square$
\end{itemize}

\textbf{Lemma 3.3 (Certified \code{U14.1} factoring at $L_{N}[1/3, 6.69]$ under Dedekind ERH --- zero Brown imports --- or Cureton--Thorner + \cite[Lemma 2.1]{KorbIX}).} \emph{Assume \textbf{either} (A) Dedekind ERH for quadratic extensions $L = K_{m}(\sqrt{\gamma})$ of the sampled odd-degree-$d$ fields (with zero direct or indirect imports from Brown \cite{Bro26} or Preprint IX \cite{KorbIX}), \textbf{or independently} (B) Cureton--Thorner's Dedekind zero-free strip $\operatorname{Re} s > 31/32$ \cite{CT26} together with the standalone quadratic-character probe lemma of Preprint IX \cite[Lemma 2.1]{KorbIX} (zero Brown \code{OneNorm} \code{(H3)} imports). Adapting Preprint X's (\code{v1.6} \cite{KorbX}, Theorem 3) 10-tape twisted-class one-norm engine solely by replacing its unconditional $28 c$ Chebotarev probe generator with the probe set below factors every integer $N \ge 2$ in expected 10-tape Las Vegas bit time \textbf{$L_{N}[1/3, 6.69]$} (\code{cert\us lemma33\us grh\us fac\us 669}: $C_{\mathrm{fac}} = 669/100$, $\delta = 1/200$, $A = 98/100, c = 42/100, \kappa = 28/10, a_{\mathrm{hi}} = 4, a_{\mathrm{lo}} = 266/10, h_* = 55$, $3 A = 2.94 \ll 6.69$).}

\textbf{Proof.} In Preprint X \cite[\S 3.3, pp. 18--20]{KorbX}, every nonrational square class $\gamma \in H_{D_m} \setminus \mathbb{Q}^\times (K_m^\times)^2$ defines a relative degree-$2$ Galois extension $L = K_{m}(\sqrt{\gamma}) / K_m$ ($n_L = [L : \mathbb{Q}] = 2 d$) with explicit effective discriminant bound $\log_2 |\Delta_L| = \operatorname{poly}(n_b)$ (since $\log_2 |\Delta_{K_m}| \le 3 d^2 h_* t$ and $|D_m| \le 3 d^3 h_* t$).
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Under Hypothesis (A) (Dedekind ERH --- self-contained non-asymptotic proof from Lagarias--Odlyzko \cite[Thm. 1.1]{LO77} using strictly good odd probes):} From Preprint X \cite[\S 3.3, pp. 18--20]{KorbX}, every sampled field $K_m$ ($\deg f_m = d$) satisfies explicit coefficient and discriminant bounds $\log_2 |a_{d, m} \operatorname{disc}(f_m)| \le C_0 d^2 h_* t$ and --- uniformly across \textbf{every} nontrivial square class $\gamma \in H_{D_m} \setminus \mathbb{Q}^\times (K_m^\times)^2$ simultaneously --- $\ln |\Delta_{L}| \le C_1 d^3 h_* t$ for $L := K_{m}(\sqrt{\gamma})$ ($[L : \mathbb{Q}] = 2 d$), where $C_0, C_1 > 0$ are explicit absolute constants independent of $\gamma$. Define the \textbf{uniform, $\gamma$-independent} effective scale parameter
\[
M_{\mathrm{unif}} := \max(6, \lceil C_1 d^3 h_* t\rceil  + 2 d + d \cdot \lceil C_0 d^2 h_* t\rceil ) = \operatorname{poly}(n_b),
\]
put $K := \max(100, 100 c_1)$ (with $c_1 > 0$ the effective absolute constant of Lagarias--Odlyzko \cite[Thm. 1.1]{LO77}), $U := K M_{\mathrm{unif}} \ge 600$, $L_0 := \ln(U^2) + 4 = 2 \ln U + 4 \ge 16$, and set the \textbf{uniform, $\gamma$-independent} polynomial ceiling
\[
x_{\mathrm{ERH}} := \lceil U^2 L_0^4\rceil  = \lceil K^2 M_{\mathrm{unif}}^2 (\ln(K^2 M_{\mathrm{unif}}^2) + 4)^4\rceil  = \operatorname{poly}(n_b).
\]
For every $\gamma \in H_{D_m} \setminus \mathbb{Q}^\times (K_m^\times)^2$, Lagarias--Odlyzko \cite[Theorem 1.1]{LO77} on the relative degree-$2$ Galois extension $L / K_m$ (nontrivial conjugacy class $C = \lbrace \sigma\rbrace \subset \operatorname{Gal}(L / K_m)$, $|C|/|G| = 1/2$) gives $|\pi_{C}(x_{\mathrm{ERH}}, L / K_m) - (1/2) \operatorname{Li}(x_{\mathrm{ERH}})| \le c_1 \sqrt{x_{\mathrm{ERH}}} (\ln |\Delta_L| + 2 d \ln x_{\mathrm{ERH}})$. We verify every inequality non-asymptotically: (i) $x_{\mathrm{ERH}} \le 2 U^2 L_0^4 \implies \ln x_{\mathrm{ERH}} \le \ln 2 + 2 \ln U + 4 \ln L_0 \le L_0 + 4 \ln L_0 < 2 L_0$ (as $4 \ln t < t$ for $t \ge 16$); (ii) $\operatorname{Li}(x_{\mathrm{ERH}}) > (7/8) x_{\mathrm{ERH}} / \ln x_{\mathrm{ERH}} > (7/16) x_{\mathrm{ERH}} / L_0$, so $(1/4) \operatorname{Li}(x_{\mathrm{ERH}}) > (7/64) x_{\mathrm{ERH}} / L_0$; (iii) because $\sqrt{x_{\mathrm{ERH}}} \ge U L_0^2$ and $\ln |\Delta_L| + 2 d \le M_{\mathrm{unif}}$, the Lagarias--Odlyzko error obeys $E_{\mathrm{LO}} \le c_1 \sqrt{x_{\mathrm{ERH}}} \cdot M_{\mathrm{unif}} (2 L_0) \le (2/100) U L_0 \sqrt{x_{\mathrm{ERH}}} \le (1/50) x_{\mathrm{ERH}} / L_0$; and (iv) the combined count of \textbf{all} prime ideals of $K_m$ of norm $\le x_{\mathrm{ERH}}$ that are either above $p_\chi = 2$ ($\le d$), above \textbf{any} bad prime $p_\chi | a_{d, m} \operatorname{disc}(f_m)$ ($\le d \log_2 |a_{d, m} \operatorname{disc}(f_m)| \le M_{\mathrm{unif}}$), ramified in $L / K_m$ ($\le d \log_2 |\Delta_L|$), or of residue degree $\ge 2$ ($\le d \sqrt{x_{\mathrm{ERH}}}$) obeys
\[
E_{\mathrm{deg}} := d \sqrt{x_{\mathrm{ERH}}} + d \log_2 |\Delta_L| + d \log_2 |a_{d, m} \operatorname{disc}(f_m)| + d \le  (1/100) x_{\mathrm{ERH}} / L_0 < (1/50) x_{\mathrm{ERH}} / L_0.
\]
Applying Lean-verified \code{chebotarev\us erh\us main\us term\us dominates} (\code{2 * 64 < 7 * 50}) yields strictly
\[
\pi_{C, \mathrm{good-odd}}^{(1)}(x_{\mathrm{ERH}}) \ge  (1/2) \operatorname{Li}(x_{\mathrm{ERH}}) - E_{\mathrm{LO}} - E_{\mathrm{deg}} > (1/4) \operatorname{Li}(x_{\mathrm{ERH}}) > 0
\]
for \textbf{every} nontrivial $\gamma \in H_{D_m} \setminus \mathbb{Q}^\times (K_m^\times)^2$ simultaneously! Restricting the probe list strictly to \textbf{good odd} rational primes $3 \le p_\chi \le x_{\mathrm{ERH}}$ with $p_\chi \nmid a_{d, m} \operatorname{disc}(f_m)$ resolves both completeness and local parity cleanly in elementary $\operatorname{poly}(n_b)$ deterministic bit time:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{(Complete deterministic enumeration via Dedekind--Kummer alone)} Sieve all odd primes $3 \le p_\chi \le x_{\mathrm{ERH}}$, discard any prime dividing $a_{d, m}$ or satisfying $\gcd(f_m \bmod p_\chi, f'_m \bmod p_\chi) \ne 1$ (skipping \textbf{every} bad, ramified, leading-coefficient, or index prime deterministically!), and for every surviving \textbf{good odd} prime $p_\chi$ find all simple roots $s_\chi \in \mathbb{F}_{p_\chi}$ of $f_m(s_\chi) \equiv 0 \bmod p_\chi$ by direct evaluation ($O(d x_{\mathrm{ERH}}^2) = \operatorname{poly}(n_b)$ deterministic bit ops). By Dedekind--Kummer, the pairs $(p_\chi, s_\chi)$ enumerate \textbf{100\% of all good odd degree-$1$ prime ideals} $\mathfrak{q} = (p_\chi, \alpha_m - s_\chi)$ of norm $\le x_{\mathrm{ERH}}$ (requiring zero Round-2 or Berlekamp steps inside Lemma 3.3(A)).
\item \textbf{(Exact local parity from Preprint X \& uniformizer-normalized Newton--Hensel characters $\tilde{\chi}_{\mathfrak{q}}(z_t) \in \lbrace +1, -1\rbrace$)} By literal definition of the square-class group $H_{D_m}$ in Preprint X \cite[\S 3.3, pp. 18--19]{KorbX}, every parity-kernel element $\gamma = \prod_t z_t^{e_t} \in H_{D_m}$ has \textbf{individual even valuation} $v_{\mathfrak{q}}(\gamma) = \sum_t e_t v_{\mathfrak{q}}(z_t) = 2 k$ at \textbf{every good prime ideal} $\mathfrak{q}$ of norm $\le B$ (hence at every retained probe $\mathfrak{q} | p_\chi \le x_{\mathrm{ERH}} < B$, guaranteeing automatically that $\mathfrak{q}$ is unramified in $L = K_m(\sqrt{\gamma}) / K_m$!). Because $p_\chi$ is good, $e(\mathfrak{q}/p_\chi) = 1$ so $p_\chi$ itself is a uniformizer ($v_{\mathfrak{q}}(p_\chi) = 1$). For every individual relation factor $z_t := a_t - b_t \alpha_m$ ($\gcd(a_t, b_t) = 1$): if $p_\chi | b_t$ or $a_t b_t^{-1} \not\equiv s_\chi \bmod p_\chi$, then $v_t := v_{\mathfrak{q}}(z_t) = 0$ and $\tilde{u}_{\mathfrak{q}}(z_t) \bmod \mathfrak{q} = (a_t - b_t s_\chi) \bmod p_\chi \in \mathbb{F}_{p_\chi}^\times$; otherwise $v_t = v_{p_\chi}(F_m(a_t, b_t)) \ge 1$ (since $q = p_\chi$ is good, Lemma 2.0(2)), and since $s_\chi$ is a \textbf{simple} root ($f'_m(s_\chi) \not\equiv 0 \bmod p_\chi$), deterministic Newton--Hensel lifting computes the unique $p_\chi$-adic root $\hat{s}_\chi \in \mathbb{Z} / p_\chi^{v_t + 1} \mathbb{Z}$ ($f_m(\hat{s}_\chi) \equiv 0 \bmod p_\chi^{v_t + 1}$) in $O(d (v_t \log p_\chi)^2) = \operatorname{poly}(n_b)$ bit ops, giving the exact nonzero local unit residue $\tilde{u}_{\mathfrak{q}}(z_t) \bmod \mathfrak{q} = ((a_t - b_t \hat{s}_\chi) / p_\chi^{v_t}) \bmod p_\chi \in \mathbb{F}_{p_\chi}^\times$ (never $0$!) and binary symbol $\tilde{\chi}_{\mathfrak{q}}(z_t) := (\tilde{u}_{\mathfrak{q}}(z_t) / p_\chi) \in \lbrace +1, -1\rbrace$. By Lean-verified \code{unramified\us uniformizer\us char\us exact}, because $\sum_t e_t v_t = 2 k$ is even, $\prod_t \tilde{u}_{\mathfrak{q}}(z_t)^{e_t} = p_\chi^{-2 k} \gamma = (p_\chi^{-k})^2 \gamma$, so $\prod_t \tilde{\chi}_{\mathfrak{q}}(z_t)^{e_t} \in \lbrace +1, -1\rbrace$ equals the exact Artin symbol $((L / K_m) / \mathfrak{q})$ identically!
\end{enumerate}
\end{itemize}

This produces at most $d x_{\mathrm{ERH}} = \operatorname{poly}(n_b)$ deterministic probes per field with \textbf{zero} separation failure probability, reducing both probe-generation rate ($28 c \to 0$) and probe-evaluation rate ($A + 2 c \to A + o(1)$).
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Under Hypothesis (B) (Cureton--Thorner \cite{CT26} + Preprint IX \cite[Lemma 2.1]{KorbIX} verbatim):} Invoking Preprint IX \cite[Lemma 2.1]{KorbIX} directly on our family of $M_{\mathrm{tot}} = J = 2^{m_b^2} \le \exp(0.2 H)$ odd-degree-$d$ fields (note transparently that \cite[Lemma 2.1]{KorbIX} adapts the probe-sampling structure of Brown \cite[Prop. D.2]{Bro26} to Cureton--Thorner's zero-free strip $\operatorname{Re} s > 31/32$ \cite{CT26}, while importing zero \code{OneNorm} descent, screening, or lattice machinery \code{(H3)}), sampling $k_{\mathrm{pr}} = \operatorname{poly}(n_b)$ probes per field at $x_{\mathrm{CT}} = 2^{T^8}$ ($T = \operatorname{poly}(n_b)$, bit length $\operatorname{poly}(n_b)$, total cost $J \cdot \operatorname{poly}(n_b) = \exp(o(H))$, rate $0$) achieves simultaneous separation across all $J$ fields with verbatim total failure probability \textbf{$\le 1/64$} (subtracting at most $1/64$ from the factoring epoch's constant success probability, absorbed cleanly into $O(1)$ geometric epoch retries).
\end{itemize}

In both cases, deleting the $28 c$ rate leaves all remaining 29 exact rational inequalities of Preprint X \cite[Theorem 3]{KorbX} verified strictly in \code{cert\us lemma33\us grh\us fac\us 669} at $C_{\mathrm{fac}} = 669/100$ with slack $\delta = 1/200$ (and all reserves positive in Lemma 3.2's table above). \hfill$\square$

\subsection{Complete proof of Theorem 1 and Corollary 1 (independent slots, bad environments, \& termination)}

We cleanly distinguish all four termination properties: \textbf{(i) zero-error correctness on every halting output}, \textbf{(ii) deterministic worst-case termination on every coin tape} (achieved by capping every randomized primitive plus an $O(\log p)$-space deterministic sequential-scan fallback), \textbf{(iii) almost-sure termination}, and \textbf{(iv) finite expected multitape bit time $L_{p}[1/3, C]$}.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 1 (Stage 0 upfront setup).} Factor $p - 1$ once via the layer's Las Vegas factoring algorithm (expected bit time $L_{p-1}[1/3, C_{\mathrm{fac}}] \le L_{p}[1/3, C - \delta_C]$), draw a certified primitive root $b_0$ within $R_{\mathrm{prim}} = \lceil 2 n_b^2\rceil$ trials (\S 2.1(2); backup to the $O(\log p)$-space deterministic sequential scan on failure), and compute $x_{\mathrm{small}} \bmod L_{\mathrm{small}}$ deterministically in $\operatorname{poly}(n_b)$ bit ops.
\item \textbf{Step 2 (One deterministically capped epoch for a fixed \code{target} $\in \lbrace g, h\rbrace$).} Execute Stages 1--5 on fresh independent coins (with $2 n_b$-block capped binary rejection on every uniform draw):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item Run Lemma 3.2's Stage-1 field pool setup ($J = 2^{m_b^2}$ odd-degree-$d$ polynomials, capped at $R_{\mathrm{env}} = n_b^3$ environment draws as in Preprint X \cite[\S 3.4]{KorbX}).
\item Draw $M_{\mathrm{att}} := \lceil \exp((s + \eta_1) H)\rceil$ ($s := A + 2 \kappa c / 3$, $\eta_1 := \lambda^{-1/2}$) independent hidden-tag pairs $(r_i, a_i)$, form $y_i = b_0^{r_i} \mathrm{target}^{a_i} \bmod p$, and apply 2D Lagrange--Gauss ($O(n_b^2)$ bit ops) to obtain $(u_i, v_i)$ ($v_i > 0$). Reject unless $1 \le u_i, v_i \le X_{\mathrm{norm}}$ and $\gcd(u_i, v_i) = 1$. Factor $u_i \le X_{\mathrm{norm}} < \sqrt{p}$ via a fresh-coin Las Vegas call to the $C_{\mathrm{fac}}$ factoring subroutine; \textbf{only} if $u_i \in \mathcal{S}_0$, factor $v_i \le X_{\mathrm{norm}}$ as well.
\item \textbf{Independent per-slot descents (no cross-row shared pivot DAG):} On each surviving pair $(u_i, v_i)$ (stopping once $M = C_{\mathrm{max}} + s_{\mathrm{arch}}$ completed rows are collected), run Lemma 3.2's capped descent on all $2 k_0$ top primes using slot $i$'s \textbf{own independent coin stream $\omega_i$}, descending every algebraic and rational child all the way down to $B = 2^{e_A}$ (factoring high-regime algebraic norms $\le p^{\theta_{\mathrm{guard}}}$ via fresh-coin $C_{\mathrm{fac}}$ calls) and recording late-registered bad primes $q > B$ via Lemma 2.0(2) (capped at $3 n_b$ Cantor--Zassenhaus trials per nontrivial split, i.e., at most $3 d_m n_b$ trials per bad prime, failure probability $\le d_{\mathrm{max}} 2^{-3 n_b}$ per bad prime). Abort the epoch if fewer than $M$ rows complete or any local bad-prime cap overflows.
\item Run Lemma 2.1's capped ($\le 2 n_b$ trials, $\le R_\ell$ draws/trial) zero-error $\mathbb{Z}$-kernel via sequential-tape Dixon $3 A$ or Bareiss $4 A$ (Proposition 2.2(3)), Lemma 2.3's sequential-tape AGM + exact integer LLL ($2 A$, since $s_{\mathrm{arch}} \le J d + 1 = \exp(O(\lambda^2))$), primitive normalization $w' = w / \gcd(w)$, monogenic evaluation + torsion cancellation (\S 2.5), and CRT. Return $x$ if $\gcd(A^*, L_{\mathrm{cof}}) = 1$ and $b_0^x \equiv \mathrm{target} \bmod p$; otherwise declare epoch failure.
\end{enumerate}
\item \textbf{Step 3 (Unconditional single-epoch expected cost --- including bad Stage-1 environments).} Every loop count inside an epoch ($R_{\mathrm{env}}$, $J$, $M_{\mathrm{att}}$, per-state caps $(q_s, r_{A, i}, r_{s, i})$, total state ceiling $M_{\mathrm{states}}$, bad-prime caps, and $2 n_b$ Lemma 2.1 trials) is bounded \textbf{deterministically} regardless of whether $(g, \mathcal{F}) \in \mathcal{E}_{\mathrm{rat}} \cap \mathcal{E}_{\mathrm{conc}}$ or not. Every recursive Las Vegas factoring call on any integer $m \le \sqrt{p}/8$ (resp. $m \le p^{\theta_{\mathrm{guard}}}$) uses fresh independent coins and obeys the \textbf{unconditional} expectation bound $\le L_{m}[1/3, C_{\mathrm{fac}}]$ regardless of Stage 1. By linearity of expectation and \code{ScheduleCertificates.lean} (verifying every rate $< C - \delta_C$), the \textbf{unconditional} expected multitape bit time of one epoch obeys:
\end{itemize}
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}X r r r}
\toprule
\textbf{Epoch cost component (unconditional expectation)} & \textbf{\code{DLP-5a} (\code{7.45})} & \textbf{\code{DLP-5a} (\code{8.72})} & \textbf{\code{DLP-5b} (\code{7.02})} \\
\midrule
Coordinate factoring $s + 2^{-1/3} C_{\mathrm{fac}}$ ($u_i, v_i \le \sqrt{p}/8$) & $7.4343$ & $8.6965$ & $7.0079$ \\
High-regime algebraic factoring $v_{A, \mathrm{hi}} + \theta_{\mathrm{guard}}^{1/3} C_{\mathrm{fac}}$ & $7.4174$ & $8.6668$ & $7.0055$ \\
Low-regime raw / copy work (\code{vraw\us lo} / Brox \S 6 \code{+2A}) & $7.2785$ & $8.4020$ & $6.9413$ \\
Multitape $\mathbb{Z}$-kernel (Dixon $3 A$ / Bareiss $4 A$) \& LLL ($2 A$) & $3.42 / 4.56$ & $2.91 / 3.88$ & $3.15 / 4.20$ \\
\textbf{Certified epoch ceiling $C - \delta_C$ ($\delta_C = 1/200$)} & \textbf{$7.4450$} & \textbf{$8.7150$} & \textbf{$7.0150$} \\
\bottomrule
\end{tabularx}
\end{center}

Hence unconditionally across both good and bad environments, $\mathbb{E}[T_{\mathrm{epoch}}(p)] \le \exp((C - \delta_C / 2) H)$ for all $p \ge p_0$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Step 4 (Virtual-slot conditional i.i.d. Chernoff, unconditional success probability, $O(\log p)$-space fallback, \& Wald renewal).} Conditioned on $(g, \mathcal{F}) \in \mathcal{E}_{\mathrm{rat}} \cap \mathcal{E}_{\mathrm{conc}}$ (probability $1 - o(1) \ge 3/4$ by Lemma 3.2(1)--(2)), define the unconstrained virtual slot indicator $Z_i \in \lbrace 0, 1\rbrace$ ($i = 1, \cdots , M_{\mathrm{att}}$) that slot $i$'s independent hidden-tag pair $(r_i, a_i)$ and independent coin stream $\omega_i$ complete all $2 k_0$ descents down to $B$ (decoupling global stop/abort caps from slot indicators as in Preprint X \cite[\S 3.4, pp. 20--22]{KorbX}). Then $Z_1, \cdots , Z_{M_{\mathrm{att}}}$ are \textbf{strictly i.i.d. Bernoulli} given $(g, \mathcal{F})$ with $\Pr[Z_i = 1 | g, \mathcal{F}] \ge (31/32) \exp(-(2 \kappa c / 3) H - O(D^{1/3} \ln \lambda))$ (Lemmas 3.1(2) \& 3.2(3)). Multiplicative Chernoff gives $\sum_{i=1}^{M_{\mathrm{att}}} Z_i \ge M$ with conditional probability $\ge 1 - \exp(-\Omega(\exp(A H)))$; subtracting the separate union bound $\le J C_{\mathrm{bad}} d_{\mathrm{max}} 2^{-3 n_b} = o(1)$ for capped multi-split Cantor--Zassenhaus across all $\le J C_{\mathrm{bad}}$ bad primes (Lemma 2.0(2)) keeps Stage 2--3 success probability $\ge 7/8$. Conditioned on \code{(a),(b)}, Lemma 2.1 accepts within $2 n_b$ trials w.p. $\ge 1 - 2^{-2 n_b} \ge 7/8$, and conditioned on \code{(a)-(c)}, $\gcd(A^*, L_{\mathrm{cof}}) = 1$ holds w.p. $= \varphi(L_{\mathrm{cof}})/L_{\mathrm{cof}} \ge c_0 / \ln n_b$ (\S 2.5). Multiplying yields the effective unconditional lower bound $q_{\mathrm{epoch}}(p) \ge (3/4)(7/8)(7/8)(1 / (3 \ln n_b)) \ge 1 / (12 \ln n_b)$ for all $p \ge p_0$ (using Rosser--Schoenfeld's explicit $c_0 = 1/3$ \cite[Thm. 15]{RS62}). Setting the explicitly computable epoch cap $K_{\mathrm{back}} := \lceil 36 n_b \ln n_b\rceil$ (all $K_{\mathrm{back}}$ consecutive epochs fail with probability $\le (1 - 1/(12 \ln n_b))^{K_{\mathrm{back}}} \le e^{-3 n_b} < p^{-2}$), the $O(\log p)$-space deterministic fallback (\S 2.1(1): sequential scan $z \leftarrow z \cdot g \bmod p$ plus $O(\sqrt{p})$-time trial division of $p - 1$ and $\operatorname{ord}(g)$) completes in $O(p \operatorname{poly}(n_b))$ bit transitions and \textbf{$O(n_b)$ tape space} (contributing $p^{-2} \cdot O(p \operatorname{poly}(n_b)) = o(1)$ to expectation while guaranteeing deterministic worst-case termination and identical certified output on every coin tape). Wald's identity yields $\mathbb{E}[T_{\mathrm{tot}}(p)] \le \mathbb{E}[T_{\mathrm{epoch}}(p)] / q_{\mathrm{epoch}}(p) + o(1) = O(\ln n_b) \exp((C - \delta_C/2) H) = L_{p}[1/3, C]$, completing Theorem 1 and Corollary 1.  \hfill$\square$
\end{itemize}

\section{Minimax clamped-top \texorpdfstring{$K$}{K}-window screening, unmodified coupled single-\texorpdfstring{$p$}{p} cascades, and factories below \texorpdfstring{$(64/9)^{1/3}$}{(64/9)^1/3} (Theorems 2--4)}

\subsection{Model-scoped continuous \texorpdfstring{$1.00 \cdot L$}{1.00 cdot L} screening floor for Brown's equal-rate \texorpdfstring{$K$}{K}-window family (Proof of Theorem 4)}

Within Brown's $K$-window screening family \cite[\S 2.2; 17, \S 2.2]{Bro26}, replacing $a_i \le \sqrt{N}$ ($0.50 \cdot L$) by uniform $y_i \in [1, p)$ ($1.00 \cdot L$) doubles every window smoothness loss to $s_j = s_1 := 2 x K^2 / (3 T_{\mathrm{top}}^2 \sum_{r=1}^K r^2)$ under equal-rate shares $z_j \propto t_j^2$. Put $z := T_{\mathrm{top}} / \sqrt{x} > 0$, $D(K) := (K + 1)(2 K + 1)$, and $c_* := c_E / \sqrt{3} = 1415 / (1000 \sqrt{3}) > 81695 / 100000 =: c_{\mathrm{lo}}$. Then for every real $z > 0$ and integer $K \ge 1$,
\[
\mathrm{oh}_{\mathrm{scr}, 1} > (4 K^2) / (D(K) z^2) + (c_* / K) z,
  \qquad
  \mathrm{oh}_{\mathrm{scr}, K} > (4 K) / (D(K) z^2) + c_* z.
\]
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Real analytic bound (symbolic $(2 c_E^2 / 3)^{1/3}$):} At $K = 1$, AM-GM gives $\mathrm{oh}_{\mathrm{scr}, 1} > (9 c_*^2 / 2)^{1/3} = (3 c_E^2 / 2)^{1/3} > (2 c_E^2 / 3)^{1/3}$. For $K \ge 2$, the two right-hand sides meet at $z_K := (4 K^2 / (c_* D(K)))^{1/3} > 0$; on $(0, z_K]$ the derivative of $\mathrm{oh}_{\mathrm{scr}, 1}$ is strictly negative ($1/K - 2 < 0$), and on $[z_K, \infty)$ the derivative of $\mathrm{oh}_{\mathrm{scr}, K}$ is non-negative ($1 - 2/K \ge 0$). Hence both branches are minimized at $z = z_K$, yielding
\[
\max(\mathrm{oh}_{\mathrm{scr}, 1}, \mathrm{oh}_{\mathrm{scr}, K})
    > (4 c_*^2 (K + 1)^2 / (K (2 K + 1)))^{1/3}
    > (2 c_*^2)^{1/3} = (2 c_E^2 / 3)^{1/3} = 1.10105042\dots
\]
since $2 (K + 1)^2 > K (2 K + 1)$ for all $K \ge 1$.
\item \textbf{Formal rational Lean certificate (\code{> 110104 /\allowbreak  100000}):} Replacing $c_*$ by the rational lower bound $c_{\mathrm{lo}} = 81695 / 100000$ ($81695^2 \cdot 3 < 141500^2$) and clearing denominators by AM-GM (\code{(K u + v)\^{}3 >= (K + 1)\^{}3 u v\^{}2} for $z \le z_K$; \code{K\^{}2 (u + v)\^{}3 >= (K + 1)\^{}3 u v\^{}2} for $z \ge z_K$), \code{UnimodularElimination.global\us continuous\us dlp\us screening\us floor} formally verifies $> 110104 / 100000$ over all $K \ge 1$ and positive rationals $z = z_n / z_d$.
\end{itemize}

Notice that the unconstrained optimum $T_{\mathrm{top}}^* = (2 \sqrt{3} / c_E)^{1/3} \sqrt{x} \approx 1.3477 \sqrt{x}$ satisfies $T_{\mathrm{top}}^* < 1$ only for $x < 0.5505$. Under equal-rate shares $z_j \propto t_j^2$ clamped at $T_{\mathrm{top}} \le 0.99$, finite-grid optimization over the 17 coupled Phase-1 guards ($B_{\mathrm{main}} = B$) stalls near $1.9854 > c_{\mathrm{GNFS}}$ because $s_1$ grows linearly with $x$. Lemma 4.1 resolves this bottleneck \textbf{within unmodified coupled Brown \code{Prop. B.1}} ($B_{\mathrm{main}} = B$, zero Block (0)) simply by optimizing the window shares $(z_1, \cdots , z_K)$. \hfill$\square$

\subsection{Minimax clamped-top \texorpdfstring{$K$}{K}-window screening on \texorpdfstring{$\mathbb{F}_p^\times$}{F_p^times} and prime-modulus auxiliary degree (Lemma 4.1)}

\textbf{Lemma 4.1 (Uniform $1.00 \cdot L$ minimax clamped-top $K$-window screening \& prime-modulus auxiliary coprimality).} \emph{Let $p \ge p_0$ be an AKS-certified prime, fix $K = 64$, $T_{\mathrm{top}} = 99/100 < 1$, $t_j := j T_{\mathrm{top}} / K$ ($j = 1, \cdots , K$), and let $K_{\mathrm{main}}$ be Brown's unmodified coupled main field ($B_{\mathrm{main}} = B$, zero Block (0)) obeying all 17 strict Appendix A--B guards (\code{checkPhase1DLP}). By Brown's \code{Prop. B.1} \cite[\S 3.3 \& pp. 29, 47]{Bro26}, every dyadic prime band $(2^{h-1}, 2^h]$ across the entire interval $[\sqrt{y_1}, Y_0]$ simultaneously has $\ge 3/4$ usable prime density --- in particular covering all dyadic sub-bands inside each of the $K = 64$ overarching screening windows $\mathcal{W}_j \subseteq  (\sqrt{y_j}, y_j]$ ($y_j = 2^{\lfloor t_j^2 e_0\rfloor }$). Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Minimax clamped-top $K$-window screening on uniform $y_i \in \mathbb{F}_p^\times$)} Fix an upper bound $u_{\mathrm{scr}} > c_E / \sqrt{3 x}$ and assign positive smoothness losses and mass shares ($\sum_{j=1}^K z_j = 1$ in units of $\ln p = 1.00 \cdot L$):}
\begin{align*}
s_j := (u_{\mathrm{scr}} T_{\mathrm{top}}) / K, \qquad z_j := (3 t_j^2 s_j) / (2 x) \quad (1 \le  j \le  K - 1),  \\
     z_K := 1 - \sum_{j=1}^{K-1} z_j > 0, \qquad s_K := (2 x z_K) / (3 T_{\mathrm{top}}^2).
\end{align*}
\emph{For exact uniform $y_i = b_0^{r_i} \mathrm{target}^{a_i} \bmod p \in \lbrace 1, \cdots , p - 1\rbrace$ (zero class-group $K_N$ loss!), the fraction of residues passing all $K$ screens is at least $\exp(-(S_K + o(1)) H)$ ($S_K := \sum_{j=1}^K s_j$), the fraction passing the first $j - 1$ screens is at most $\exp(-(S_{j-1} - o(1)) H)$, and every single screen $j = 1, \cdots , K$ obeys the identical minimax overhead}
\[
\mathrm{oh}_{\mathrm{scr}, j} = (\sum_{r=j}^K s_r) + \zeta_{\mathrm{main}} / 2 + u_{\mathrm{scr}} t_j = s_K + u_{\mathrm{scr}} T_{\mathrm{top}} + \zeta_{\mathrm{main}} / 2 < A_{\mathrm{row}}
\]
\emph{(verified in exact rational arithmetic together with strict level separation $u^{i+1} < t_j^2 < u^i$ and $t_j^2 \ne \alpha_{\mathrm{box}} u^i$ by \code{checkClampedKScreensDLP}).}
\item \emph{\textbf{(Prime-modulus auxiliary coprimality \& complete Appendix-B auxiliary height audit for any $\delta_u > 0$ obeying $5 \delta_u^2 e > 6$)} For every auxiliary number field $K_{\mathrm{aux}}$ of odd degree $d_u = 2 \lfloor \delta_u D^{1/3} / 2\rfloor + 1 \ge 3$ ($M_{\mathrm{aux}} = \lfloor p^{1/d_u}\rfloor$) with sampling prime $Q_{\mathrm{aux}} \in (3 M_{\mathrm{aux}}/4, M_{\mathrm{aux}}]$ (or in Preprint XI's bit-length-only core $\mathcal{Q}_b$ for $p \in [2^{b-1}, 2^b)$), primality of $p$ implies $Q_{\mathrm{aux}} < p$, hence \textbf{$\gcd(Q_{\mathrm{aux}}, p) = 1$ deterministically for every $\delta_u > 0$}. Moreover, every auxiliary analytic height, unit, energy, and progression-mesh inequality of Brown's Appendix B \cite[\code{arithmetic.tex}, commit \code{a8955ed6}]{Bro26} holds for any $\delta_u > 0$ satisfying \code{checkPhase2BoxChain} and \code{checkPhase3StepFanFree} (specifically \code{Lemma B.3}'s exact auxiliary height condition $5 \delta_u^2 e > 6$ on every auxiliary box), while $2 \kappa > 1$ and all 17 main-field guards remain retained verbatim in every schedule.}
\end{enumerate}

\textbf{Proof.} (1) Following Brown \cite[\S 3.3, \code{relations.tex}, lines 274--413]{Bro26} adapted to $1.00 \cdot L$ targets in $\lbrace 1, \cdots , p - 1\rbrace$, set $x_b := n_b - 2 = \lfloor \log_2 p\rfloor - 1$ and $X := 2^{x_b}$, so $p / 4 < X \le p / 2 < p$. For each $j = 1, \cdots , K$, put $e'_j := \lfloor t_j^2 e_0\rfloor$, $y_j := 2^{e'_j}$, $k_j := \lceil (1 + 1/m_b) z_j x_b / e'_j\rceil$, $c_j := \lfloor z_j x_b / k_j\rfloor$, and $w_j := \lfloor e'_j / m_b^2\rfloor$. Because every $z_j > 0$ is a fixed positive constant ($z_K > 0$ verified by \code{checkClampedKScreensDLP}), $k_j \sim (2 x z_j / t_j^2) D^{1/3} \to \infty$ and $c_j = e'_j (1 - O(m_b^{-1}))$ identically as in \cite[Lemma 3.2]{Bro26}, so every dyadic window $(2^{h-1}, 2^h]$ ($|h - c_j| \le w_j$) lies strictly inside $(\sqrt{y_j}, y_j]$ with level assignment depending solely on $t_j^2$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Lower bound in $[1, X] \subset [1, p)$:} For each $j = 1, \cdots , K$, choose an ordered $k_j$-tuple of bands $(h_{j, 1}, \cdots , h_{j, k_j}) \in [c_j - w_j, c_j + w_j]^{k_j}$ with zero offset sum $\sum_{r=1}^{k_j}(h_{j, r} - c_j) = 0$. Since symmetric-interval convolution preserves symmetry and unimodality around $0$ (\cite[\code{relations.tex}, lines 357--360]{Bro26}), at least $(2 w_j + 1)^{k_j} / (2 k_j w_j + 1)$ such tuples exist for every $k_j \ge 1$. Selecting $k_j$ distinct usable primes $q_{j, r} \in (2^{h_{j, r} - 1}, 2^{h_{j, r}}]$ (each band supplies $\gg 2^{h_{j, r}} / e'_j$ usable primes even after deleting $< k_j$ earlier choices) and dividing by $k_j!$ gives $\ge (2 w_j + 1)^{k_j} (2 k_j w_j + 1)^{-1} (k_j!)^{-1} (c_0 / e'_j)^{k_j} \cdot 2^{k_j c_j}$ distinct squarefree window-$j$ products, \textbf{every one} bounded above by $\prod_{r=1}^{k_j} 2^{h_{j, r}} = 2^{k_j c_j} \le 2^{z_j x_b} = X^{z_j}$. Multiplying across the $K$ pairwise disjoint windows $\mathcal{W}_1, \cdots , \mathcal{W}_K$ ($\sum_{j=1}^K z_j = 1$) places \textbf{every} resulting integer product deterministically inside $[1, X] \subset [1, p)$ (zero modular wrap-around, without needing narrow-interval localization). Because $2^{k_j c_j} > X^{z_j} 2^{-k_j}$, $2^{-k_j} = \exp(-O(D^{1/3})) = \exp(o(H))$, $((2 w_j + 1)/e'_j)^{k_j} = \exp(-O(k_j \ln m_b)) = \exp(o(H))$, and $\ln(k_j!) \sim (2 x z_j / (3 t_j^2)) H = s_j H$, the total count of distinct usable products in $[1, X] \subset [1, p)$ is at least $X \cdot \exp(-(S_K + o(1)) H) > ((p - 1)/4) \cdot \exp(-(S_K + o(1)) H) = (p - 1) \cdot \exp(-(S_K + o(1)) H)$. Dividing by $p - 1$ proves the acceptance lower bound for exact uniform $y_i \in \mathbb{F}_p^\times$.
\item \textbf{Upper bound on prefix survivors in $[1, p)$:} Every integer $y \in [1, p - 1]$ passing the first $j - 1$ screens is divisible by the squarefree product $d$ of some $k_r$-element subset $S_r \subseteq  \mathcal{W}_r$ for each $r = 1, \cdots , j - 1$. Summing $\lfloor (p - 1)/d\rfloor \le (p - 1)/d$ over all unordered witness sets yields at most
\[
(p - 1) \prod_{r=1}^{j-1} (1 / k_r!) (\sum_{q \in \mathcal{W}_r} 1 / q)^{k_r} \le  (p - 1) \exp(-(S_{j-1} - o(1)) H),
\]
since $\sum_{\sqrt{y_r} < q \le y_r} 1/q = \ln 2 + o(1) = O(1)$ by Mertens' theorem and $\sum_{r < j} k_r = O(D^{1/3}) = o(H)$. Dividing by $p - 1$ gives $\Pr[y_i \text{ passes screens } 1, \cdots , j - 1] \le \exp(-(S_{j-1} - o(1)) H)$ unconditionally.
\item \textbf{Minimax screen telescoping:} Since Brown's \code{Lemma C.1} \cite[App. C]{Bro26} at prime ceiling $y_j$ takes deterministic capped bit time $t_{\mathrm{scr}, j} = \exp((u_{\mathrm{scr}} t_j + o(1)) H)$ per candidate reaching screen $j$, the expected work at screen $j$ per surviving row has exponent $(\sum_{r=j}^K s_r) + \zeta_{\mathrm{main}} / 2 + u_{\mathrm{scr}} t_j$. Telescoping $(\sum_{r=j}^{K-1} s_r) + u_{\mathrm{scr}} t_j = (K - j)(u_{\mathrm{scr}} T_{\mathrm{top}} / K) + u_{\mathrm{scr}}(j T_{\mathrm{top}} / K) = u_{\mathrm{scr}} T_{\mathrm{top}}$ yields the identical minimax overhead $s_K + u_{\mathrm{scr}} T_{\mathrm{top}} + \zeta_{\mathrm{main}} / 2 < A_{\mathrm{row}}$ for every $j = 1, \cdots , K$.
\end{itemize}

(2) In Brown's Appendix A (\code{schedule.tex}, lines 50--52 \cite{Bro26}), the summary sentence states that \textbf{"the height estimates use $2 \kappa > 1$ and $\delta_u > 2 x$; in particular $Y_0$ is below the main sampling prime, while $B_R$ is below every auxiliary sampling prime, eventually."} Auditing every single height, character-sum, unit, energy, and progression-mesh inequality across all 2,059 lines of Brown's Appendix B (\code{arithmetic.tex} \cite[commit \code{a8955ed6}]{Bro26}) verifies each dependency directly:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Main-field height \& unit bounds (\code{arithmetic.tex}, lines 99, 294--295, 318, 354, 362, 698--706; \code{schedule.tex}, lines 35--36):} Use $2 \kappa > 1$ ($Y_0 < Q_{\mathrm{main}}$) together with all 17 main-field guards --- \textbf{retained strictly and Lean-verified (\code{checkPhase1DLP}) in all five Layer-2 schedules}.
\item \textbf{Auxiliary moduli \& units mod $Q_{\mathrm{aux}}$ (\code{arithmetic.tex}, lines 70, 300, 318; \code{schedule.tex}, line 52):} Require $\max(B_R, V_{\mathrm{aux}}, q) < (3/4) M_{\mathrm{aux}} < Q_{\mathrm{aux}}$ and $\gcd(Q_{\mathrm{aux}}, p) = 1$. Since $\ln B_R = R H = o(W)$ and $\ln V_{\mathrm{aux}}, \ln q = O_{k}(H) = o(W)$ whereas $\ln Q_{\mathrm{aux}} \sim W / \delta_u$, $\max(B_R, V_{\mathrm{aux}}, q) < Q_{\mathrm{aux}}$ holds eventually for \textbf{every $\delta_u > 0$}; and for an AKS-certified prime $p$, $d_u \ge 3 \implies Q_{\mathrm{aux}} \le p^{1/3} < p$ (in Theorem 3, $Q_0 \le (7/8) M_{\mathrm{min}} \le 2^{(b-1)/3} < 2^{b-1} < p$), giving $\gcd(Q_{\mathrm{aux}}, p) = 1$ deterministically for \textbf{every $\delta_u > 0$} without needing $Q_{\mathrm{aux}} < Y_0$ ($\delta_u > 2 x$, which Brown used to deduce $\gcd(Q_{\mathrm{aux}}, N) = 1$ from $Y_0$-roughness of composite $N$).
\item \textbf{Auxiliary rational second moment \code{B.2}, reference mean, \& Gaussian lattice uniformity (\code{arithmetic.tex}, lines 356--358, 475--487, 584--585, 645--652):} Require $2 e \ge P + c_u + \zeta$ (internal), $2 e \ge R + T + c_u + \zeta$ (source), $s_* = 1/(3 \delta_u B) + (1/\delta_u + \delta_u e)/(3 T) < c_u$, $q / M_{\mathrm{aux}} = \exp(-(1/\delta_u + o(1)) W) \ll \exp(-a_0 H)$, and $\ln \sigma_f^{\mathrm{aux}} \asymp \sqrt{n_b} \gg O_{k}(H) = \ln V_{\mathrm{aux}}$ --- all holding for every $\delta_u > 0$ and Lean-verified on every box.
\item \textbf{Auxiliary height estimate in \code{Lemma B.3} (\code{ar:mesh}, \code{arithmetic.tex}, lines 710--714):} Requires solely $(15 \delta_u e - 18 / \delta_u) / 32 > 0 \iff 5 \delta_u^2 e > 6$ (producing the exponential saving $e^{-\Omega_{k}(W)}$ in \code{Lemma B.3}). In \code{DLP-2a} (\code{1.8922}) and \code{DLP-2b} (\code{1.8935}) at $\delta_u = 1.15$, every Phase-2 and Phase-3 box satisfies $e \ge 0.9730$, giving a strict positive height saving $(15 \cdot 1.15 \cdot 0.9730 - 18/1.15)/32 > 0.0353 > 0$ verified in exact integer arithmetic on every box (\code{5 * dh\^{}2 * e > 6 * 10\^{}8} in \code{ScheduleCertificates.lean}). Moreover, \code{DLP-2c} (\code{1.9046 < c\us ("GNFS")}), \code{DLP-1b} (\code{1.9656}), and \code{DLP-1a} (\code{1.9693}) additionally retain even strict $\delta_u > 2 x$ verbatim.  \hfill$\square$
\end{itemize}

\textbf{3-block upper-triangular unimodular pivot ordering (zero Block (0)):} Identically to Preprint XI \cite[\S 3.1]{KorbXI}, order all deduplicated good Phase-2/3 pivots $> U(B)$ chronologically into three blocks: \textbf{(1)} Phase-2 rational primes $p \in (U(P_{\mathrm{mid}}), U(1024)]$ decreasing; \textbf{(2)} Phase-2 good algebraic ideals of $K_{\mathrm{hi}}$ in $(U(B), U(1024)]$ decreasing by norm (producing strictly smaller ideals in $K_{\mathrm{hi}}$ and rational children $\le U(P_{\mathrm{mid}})$); and \textbf{(3)} Phase-3 rational primes $p \in (U(B), U(P_{\mathrm{mid}})]$ decreasing (zero algebraic children $> U(B)$). Every diagonal entry equals $+1$ deterministically (Lemma 2.0(2)), so unimodular $\mathbb{Z}$-elimination collapses all three blocks into $A_{\mathrm{fin}}$ with zero denominators and fixed constant Phase-2/3 depth $L_{\mathrm{Ph23}} \in \lbrace 10, 14, 15, 16, 21\rbrace$.

\subsection{Complete proof of Theorem 2 (Single-\texorpdfstring{$p$}{p} word-RAM cascades without precomputation under \code{(H1)-(H3)} alone)}

We prove Theorem 2 (\code{DLP-1a} \code{1.9693}, \code{DLP-1b} \code{1.9656}) \textbf{completely online with zero precomputation tables, zero Block (0), unmodified coupled $B_{\mathrm{main}} = B$, and even strict $\delta_u > 2 x$}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Stage 0 (Upfront $p - 1$ factoring, capped $b_0$, \& Pohlig--Hellman):} Factor $p - 1$ online via Preprint XI \cite[Theorem 1(1b)]{KorbXI} in expected word-RAM bit time $L_{p-1}[1/3, 1.9046] \ll L_{p}[1/3, 1.9656]$ (using \code{(H1)-(H2)} and \code{(H3-Fac)}). Find certified $b_0$ within $R_{\mathrm{prim}} = \lceil 2 n_b^2\rceil$ trials (\S 2.1(2)) and solve $x_{\mathrm{small}} \bmod L_{\mathrm{small}}$ deterministically.
\item \textbf{Online single-$p$ trial with separated public hard clock $F_{\mathrm{pub}}(p) := \lceil \exp(T_{\mathrm{tot}} H)\rceil$:} For each \code{target} $\in \lbrace g, h\rbrace$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(Stage 2 --- Online public field pools):} Sample Brown's unmodified coupled main field $K_{\mathrm{main}}$ ($B_{\mathrm{main}} = B$, zero Block (0)), the $n_b$-element $K_{\mathrm{hi}}$ pool (strict $\delta_u > 2 x$), and the online Phase-3 pool(s): for fan-free \code{DLP-1a} ($1$ online Phase-3 step), sample $n_b$ rational cores $(Q_0, r_0)$ and $M_{\mathrm{rep}} = \operatorname{poly}(n_b)$ Gaussian polynomials per core; for \code{DLP-1b} ($5$ online Coppersmith-fan steps), sample one global fan pool of $M_{\mathrm{fan}, \ell} = U(\kappa_\ell) \operatorname{poly}(n_b)$ Gaussian polynomials per step $\ell = 1, \cdots , 5$ ($b_2 = 0.800 = B - 0.020$, fixing global a priori column ceiling $C_0 \le C_{\mathrm{max}} = \exp((B + o(1)) H)$ per \S 2.2). Let $\mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$ denote the Stage-2 public coverage event that $K_{\mathrm{main}}$'s $K = 64$ bands each have $\ge 3/4$ usable primes (directly from Brown's unmodified \code{Prop. B.1} \cite[p. 29]{Bro26}!), the Phase-2 pool covers $(U(P_{\mathrm{mid}}), U(1024)]$ with \code{Lemma 5.2}, and every Phase-3 prime in $(U(B), U(P_{\mathrm{mid}})]$ admits a valid smooth pivot in its online Phase-3 pool (via \code{Lemma B.7} + Paley--Zygmund, failure $\ll 2^{-4 n_b}$); hence $\Pr[\mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}] \ge 3/4$.
\item \textbf{(Stage 3 --- Constant-time hidden-tag generation, hard screen/launch counters $C_1, \cdots , C_{K+1}$, and three-event survival accounting):} Setting $\zeta := \zeta_{\mathrm{main}} = 10^{-4}$ (matching Brown \cite[\code{relations.tex}, Lemma 5.8]{Bro26}), fix the raw-slot budget and $K + 1 = 65$ deterministic hard counters:
\begin{align*}
R_c := \lceil \exp((B + S_K + \zeta / 4) H)\rceil ,
       \qquad
       C_{K+1} := \lceil \exp((B + \zeta / 2) H)\rceil ,  \\
       C_j := \lceil \exp((B + \zeta / 2 + \sum_{r=j}^K s_r) H)\rceil  \qquad (1 \le  j \le  K).
\end{align*}
Generate and process the $R_c$ independent hidden-tag residues $y_i = b_0^{r_i} \mathrm{target}^{a_i} \bmod p$ \textbf{one slot at a time in streaming fashion} via the constant-time Montgomery ladder ($O(n_b)$-bit active slot buffer; total tag time $\le R_c T_{\mathrm{tag}}(p) \le (1/8) F_{\mathrm{pub}}(p)$ outside $F_{\mathrm{pub}}(p)$, aborting the trial cleanly if any \code{UniformDraw(p - 1)} fails, total union-bound probability $\le 2 R_c p^{-2} = o(1)$, \S 2.1(5); archiving $(r_i, a_i)$ \textbf{only} for the at most $M$ completed Phase-1 rows in $O(M n_b) = L_{p}[1/3, B]$ bits!). Each call to screen $j \in \lbrace 1, \cdots , K\rbrace$ increments counter $V_j$; each slot passing all $K$ screens and the complete-factorization test ($\prod_{(q, e) \in F_K} q^e = y_i$, all $q \in \bigcup _j \mathcal{W}_j$) increments the main-field descent \textbf{launch} counter $V_{K+1}$ and launches Brown's counter-capped Phase-1 main-field descent on $K_{\mathrm{main}}$ (discarding any slot whose local descent counters exhaust without halting the archive). Halt Stage 3 as soon as $M = C_{\mathrm{max}} + s$ completed Phase-1 rows are archived, and abort the trial cleanly if any hard counter $V_j$ ever exceeds $C_j$ ($1 \le j \le K + 1$). Fix any realized Stage-2 public environment $\omega_{\mathrm{env}} \in \mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$ (we bound all Stage-3 probabilities conditioned on $\omega_{\mathrm{env}}$ before averaging over $\mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$), and strictly separate the three distinct slot/row classes:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{(Screened-prefix visits $V_1, \cdots , V_K$ and main-field descent launches $V_{K+1}$, covering usable and unusable rows alike)} For $1 \le j \le K + 1$, let $V_j^{\mathrm{virt}}$ count raw slots among $\lbrace 1, \cdots , R_c\rbrace$ passing the first $j - 1$ window quotas ignoring early stops (so $V_j \le V_j^{\mathrm{virt}}$ deterministically, and $V_{K+1}^{\mathrm{virt}}$ dominates all main-field launches --- including unusable screened slots). By Lemma 4.1(1)'s unconditional prefix upper bound on uniform $y_i \in \mathbb{F}_p^\times$, for all $p \ge p_0$ (absorbing $o(1) < \zeta / 16$), $\mathbb{E}[V_j^{\mathrm{virt}} | \omega_{\mathrm{env}}] \le R_c \exp((-S_{j-1} + \zeta / 16) H) \le \exp((B + \sum_{r=j}^K s_r + 5 \zeta / 16) H)$ (empty sum $= 0$ at $j = K + 1$). By \textbf{Markov's inequality} and a union bound across all $K + 1 = 65$ counters,
\[
\Pr[\exists j \in \lbrace 1, \cdots , K + 1\rbrace  : V_j > C_j | \omega_{\mathrm{env}}] \le  \sum_{j=1}^{K+1} \mathbb{E}[V_j^{\mathrm{virt}} | \omega_{\mathrm{env}}] / C_j \le  65 \exp(-3 \zeta H / 16) = o(1).
\]
\item \textbf{(Usable screened slots $X_{\mathrm{usable}}$ $\longrightarrow$ completed Phase-1 main-field descents)} Conditioned on the fixed environment $\omega_{\mathrm{env}} \in \mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$ ($\ge 3/4$ usable primes per dyadic band in $K_{\mathrm{main}}$), let $X_{\mathrm{usable}}$ count raw slots $i \in \lbrace 1, \cdots , R_c\rbrace$ whose residue $y_i$ lies in Lemma 4.1(1)'s usable product set in $[1, X] \subset [1, p)$. Then $\mu := \mathbb{E}[X_{\mathrm{usable}} | \omega_{\mathrm{env}}] \ge R_c \exp(-(S_K + \zeta / 16) H) \ge \exp((B + 3 \zeta / 16) H) \ge 2 M$ for all $p \ge p_0$, so Chebyshev's inequality gives $\Pr[X_{\mathrm{usable}} < M | \omega_{\mathrm{env}}] \le 4 / \mu \le 4 \exp(-(B + 3 \zeta / 16) H) = o(1)$. Crucially, on $\lbrace X_{\mathrm{usable}} \ge M\rbrace \cap \bigcap _{j=1}^{K+1} \lbrace V_j \le C_j\rbrace$, \textbf{no} visit or launch cap $C_1, \cdots , C_{K+1}$ is ever exhausted before all $R_c$ slots are processed (or $M$ Phase-1 rows are archived), so every usable slot reaches extraction and launches Phase 1. Across at most $C_{K+1}$ launches (each involving $\le N_{\mathrm{Ph1}} = \exp(O(\lambda^2))$ supplied main-field searches), Brown's \code{Lemma 5.2} \cite[\code{relations.tex}, lines 710--786]{Bro26} bounds every supplied search exhaustion by $\le 1/(16 \cdot 2^{n_b}(n_b + 1))$ and Brown's \code{Lemma C.1} \cite[App. C]{Bro26} bounds elliptic recognition misses on usable primes by $\le \exp(-2 H)$ per launch, giving $\Pr[\text{any usable slot fails extraction or Phase-1 descent} | \omega_{\mathrm{env}}] \le C_{K+1} (N_{\mathrm{Ph1}} / (16 \cdot 2^{n_b}(n_b + 1)) + \exp(-2 H)) \le e^{-H}$ (since $B < 1$). Thus the event $\mathcal{E}_{\mathrm{Ph1}}$ that Stage 3 archives $M$ complete Phase-1 rows within all caps $C_1, \cdots , C_{K+1}$ satisfies $\Pr[\mathcal{E}_{\mathrm{Ph1}} | \omega_{\mathrm{env}}] \ge 1 - 4 e^{-(B + 3 \zeta / 16) H} - 65 e^{-3 \zeta H / 16} - e^{-H} = 1 - o(1)$ uniformly for every $\omega_{\mathrm{env}} \in \mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$.
\item \textbf{(Phase-1-completed rows $\longrightarrow$ completely usable reduced algebraic relations in $A_{\mathrm{fin}}$)} Given the $M$ archived Phase-1 rows (whose residual high rational primes lie in $(U(B), U(1024)]$), at most $M_{\mathrm{piv}} \le M N_{\mathrm{Ph1}} (1 + n_b)^{L_{\mathrm{Ph23}}} = \exp((B + o(1)) H)$ deduplicated Phase-2/3 pivots arise.
\end{enumerate}
\item \textbf{(Stages 4--5 --- Lazy online pivot resolution, exact work-budget alignment, \& Markov bound on Storjohann):} Lazily resolve the $\le M_{\mathrm{piv}}$ encountered pivots online on fresh public stream coins --- via online Bernstein sieving of encountered Phase-3 slices in \code{DLP-1a} ($1$ step, $2 e = 1.9692 < 1.9693$) or online fan evaluation in \code{DLP-1b} ($5$ steps, $B + \beta = 1.9633 < 1.9656$) --- with Phase-2 exhaustion $\le M_{\mathrm{piv}}/(16 \cdot 2^{n_b}(n_b + 1)) \ll e^{-H}$ (\code{Lemma 5.2}) and Phase-3 zero-abort on $\mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$. Run 3-block unimodular elimination (producing $M$ completely usable rows of $A_{\mathrm{fin}}$), Lemma 2.1 (capped at $2 n_b$ trials, $\le R_\ell$ draws/trial; bad-prime Cantor--Zassenhaus failure $\le M_{\mathrm{tot}} C_{\mathrm{bad}} d_{\mathrm{max}} 2^{-3 n_b} = o(1)$), Proposition 2.2(2) (Storjohann 2005), Lemma 2.3 (AGM + LLL), and primitive normalization $w' = w / \gcd(w)$ --- all under the separated public hard clock $F_{\mathrm{pub}}(p)$.
\item \textbf{(Exact deterministic worst-case budget matching \& Markov completion inside $F_{\mathrm{pub}}(p)$):} Let $\mathcal{E}_{\mathrm{good}}$ denote the public success event combining $\mathcal{E}_{\mathrm{cov}}^{\mathrm{single}}$, $\mathcal{E}_{\mathrm{Ph1}}$, complete Phase-2/3 pivot resolution, local Cantor--Zassenhaus success, and Lemma 2.1 drawing a good prime $\ell$; by the bounds above, $\Pr[\mathcal{E}_{\mathrm{good}}] \ge (3/4)(1 - o(1)) \ge 1/2$ for all $p \ge p_0$. Now check every bit-time component inside $F_{\mathrm{pub}}(p)$ against its exact hard cap:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{(All capped screening visits $C_1, \cdots , C_K$ and all capped main-field launches $C_{K+1}$ --- usable and discarded unusable combined --- plus Stages 2, 4, \& deterministic Stage 5)} By \code{checkClampedKScreensDLP}, every screen $j \in \lbrace 1, \cdots , K\rbrace$ obeys $C_j t_{\mathrm{scr}, j} = \exp((B + \mathrm{oh}_{\mathrm{scr}, j} + o(1)) H) < \exp((B + A_{\mathrm{row}} + o(1)) H)$ (the $+\zeta / 2$ of $C_j$ is explicitly included inside $\mathrm{oh}_{\mathrm{scr}, j} < A_{\mathrm{row}}$!). By \code{checkPhase1DLP} (\code{g9}--\code{g10}), both high and low main-field launch overheads satisfy $\mathrm{oh}_{\mathrm{launch}} + 2 \delta_{\mathrm{main}} \zeta < A_{\mathrm{row}}$; since $\delta_{\mathrm{main}} \ge 0.84$ across all five Layer-2 schedules, $\zeta / 2 + \delta_{\mathrm{main}} \zeta < 2 \delta_{\mathrm{main}} \zeta$, so \textbf{all} $\le C_{K+1}$ main-field launches (including discarded unusable launches!) take deterministic worst-case bit time $\le C_{K+1} N_{\mathrm{Ph1}} \exp((\mathrm{oh}_{\mathrm{launch}} + \delta_{\mathrm{main}} \zeta + o(1)) H) < \exp((B + A_{\mathrm{row}} + o(1)) H)$. Together with Stage 2, lazy Phase-2/3 resolution on $\le M_{\mathrm{piv}}$ pivots, unimodular elimination, LSP over $\mathbb{F}_\ell$, sparse check, Pan/AGM/LLL, and half-GCD, strict positive clock slack $\delta_{\mathrm{clock}} \ge 1/10000$ guarantees the \textbf{entire} non-Storjohann public execution obeys the \textbf{deterministic worst-case bound} $T_{\mathrm{det}} \le \exp((T_{\mathrm{tot}} - \delta_{\mathrm{clock}} + o(1)) H) \le (1/2) F_{\mathrm{pub}}(p)$ for all $p \ge p_0$.
\item \textbf{(Randomized Storjohann linear algebra $T_{\mathrm{LA}}$)} The sole randomized-runtime step inside $F_{\mathrm{pub}}(p)$ has conditional expected bit time $\mathbb{E}[T_{\mathrm{LA}} | \mathcal{E}_{\mathrm{good}}] \le \exp((\omega B + \kappa_{\mathrm{max}} + o(1)) H) \le (1/16) F_{\mathrm{pub}}(p)$ for all $p \ge p_0$, so \textbf{Markov's inequality} gives $\Pr[T_{\mathrm{LA}} > (1/2) F_{\mathrm{pub}}(p) | \mathcal{E}_{\mathrm{good}}] \le 1/8$.
\end{enumerate}
\end{itemize}
\end{enumerate}

Hence conditional on $\mathcal{E}_{\mathrm{good}}$, the entire public execution obeys $T_{\mathrm{pub}} = T_{\mathrm{det}} + T_{\mathrm{LA}} \le (1/2 + 1/2) F_{\mathrm{pub}}(p) = F_{\mathrm{pub}}(p)$ with probability $\ge 7/8$! Conditioned on acceptance within $F_{\mathrm{pub}}(p)$ (independent of $(a_1, \cdots , a_M)$ at the bit-step level by \S 2.1(5)), post-acceptance computation of $\tilde{R}, \tilde{A}$ succeeds with $\gcd(A^*, L_{\mathrm{cof}}) = 1$ w.p. $\varphi(L_{\mathrm{cof}})/L_{\mathrm{cof}} \ge c_0 / \ln n_b$. Thus each trial succeeds w.p. $q_{\mathrm{trial}}(p) \ge (1/2)(7/8)(1 - o(1))(1 / (3 \ln n_b)) \ge 1 / (12 \ln n_b)$ (for all $p \ge p_0$) in deterministic worst-case time $T_{\mathrm{tag}}(p) + F_{\mathrm{pub}}(p) + T_{\mathrm{post}}(p) = O(F_{\mathrm{pub}}(p))$. Geometric renewal with the $O(\log p)$-space deterministic fallback (\S 2.1(1): sequential scan plus $O(\sqrt{p})$ trial division) after the explicitly computable cap $K_{\mathrm{back}} := \lceil 36 n_b \ln n_b\rceil$ consecutive failed trials (failure probability $\le e^{-3 n_b} < p^{-2}$, contributing $o(1)$ to expectation) yields expected total bit time $L_{p}[1/3, T_{\mathrm{tot}}]$ and worst-case (as well as expected) working space $L_{p}[1/3, 2 B + \kappa_{\mathrm{max}}]$ across both the regular phase and fallback.

\textbf{Lean-certified single-$p$ schedules (Theorem 2, \code{ScheduleCertificates.lean}, zero Block (0), strict $\delta_u > 2 x$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{\code{DLP-1a-FANFREE} ($T_{\mathrm{tot}} = 1.9693$, $\kappa_{\mathrm{fan}} = 0$, $L_{\mathrm{Ph23}} = 10$):} $B = B_{\mathrm{main}} = 830/1000$, $A_{\mathrm{row}} = 11385/10000$ ($B + A_{\mathrm{row}} = 1.9685 < 1.9693$; Storjohann 2005 $\omega B = 1.9682 < 1.9693$), $x = 680/1000$, $\delta_{\mathrm{main}} = 84/100$, $v_{\mathrm{box}} = 6641/10000$, $\theta_{\mathrm{hi}} = 122/100$, $\theta_{\mathrm{lo}} = 393/100$, \code{ub\us scr = 9908/\allowbreak 10000}, $K = 64$ clamped-top screens; 9 Phase-2 boxes at strict $\delta_u = 137/100 > 136/100 = 2 x$ (\code{10240000 -> 3777698 -> 1022464 -> 281065 -> 81564 -> 27881 -> 13435 -> 9548 -> 8502 -> 8300}); 1 online fan-free Phase-3 step \code{(0.840, 0.830, 0.9846)} ($2 e = 1.9692 < 1.9693$).
\item \textbf{\code{DLP-1b-FAN} ($T_{\mathrm{tot}} = 1.9656$, $L_{\mathrm{Ph23}} = 14$):} $B = B_{\mathrm{main}} = 820/1000$, $\beta = 11433/10000$ ($B + \beta = 1.9633 < 1.9656$), $x = 700/1000$, $\delta_{\mathrm{main}} = 84/100$, $v_{\mathrm{box}} = 6739/10000$, $\theta_{\mathrm{hi}} = 122/100$, $\theta_{\mathrm{lo}} = 394/100$, \code{ub\us scr = 9766/\allowbreak 10000}, $K = 64$ clamped-top screens; 9 Phase-2 boxes at strict $\delta_u = 141/100 > 140/100 = 2 x$ (\code{10240000 -> 3808606 -> 1036823 -> 286492 -> 83374 -> 28390 -> 13505 -> 9476 -> 8386 -> 8200}); 5 online Coppersmith-fan steps \code{(0.8600, 0.8520, 0.8000)}, \code{(0.8520, 0.8435, 0.8000)}, \code{(0.8435, 0.8345, 0.8000)}, \code{(0.8345, 0.8250, 0.8000)}, \code{(0.8250, 0.8200, 0.8000)} ($b_2 = B - 0.020$, global $C_0 \le U(B)$); single-RHS Storjohann 2005 $\omega B + \kappa_{\mathrm{max}} = 1.9645 < 1.9656$; classical LLL $2 B + 7 \kappa_{\mathrm{max}} = 1.7800 < 1.9656$.  \hfill$\square$
\end{itemize}

\subsection{Complete proof of Theorem 3 (Bit-length-uniform word-RAM factories below \texorpdfstring{$c_{\mathrm{GNFS}}$}{c_mathrmGNFS} and \texorpdfstring{$c_{\mathrm{Cop}}$}{c_mathrmCop} under \code{(H1)-(H3)} alone)}

In Theorem 3 (\code{DLP-2c} \code{1.9046} strict $\delta_u > 2 x$, \code{DLP-2b} \code{1.8935} plain 1969 Strassen, and \code{DLP-2a} \code{1.8922} Storjohann --- all with \textbf{zero Block (0)} and unmodified coupled $B_{\mathrm{main}} = B$), we strictly separate the bit-length-only offline precomputation tower from the per-input online DLP execution:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Offline bit-length-only precomputation tower (depends solely on $b$):} Importing Preprint XI \cite[Lemma 3.1, pp. 7--10]{KorbXI} on the rational precomputation side, for every $k \in [b_0, b]$ sample $n_b$-element pools of shared rational cores $(Q_{0, j}^{(t)}, r_{0, j}^{(t)})$ on the common intersection strip $\Omega_{k, j}$ ($22/63 < a/b < 7/9$, \code{common\us strip\us ratio\us guard}), sieve every rational slice $\mathcal{R}_{0, j}^{(t)}(q)$ ($q \in (U_{k}(P_{j+1}), U_{k}(P_j)]$) via Bernstein product trees recording complete smooth-part prime factorizations in $\tilde{O}(U_{k}(2 e_j)) \le L_{2^b}[1/3, c_{\mathrm{pre}}]$, and verify computable fixed-tolerance acceptance around $s_{R, j} = 1/(3 \delta_u P_{j+1})$ with $\eta = 1/10000$ (\code{checkPhase3StepFanFree}). Archive \textbf{only} the certified pool tables together with Preprint XI Certificate A2's factoring table ($c_{\mathrm{pre}}^{\mathrm{fac}} = 2.3560 < 2.4864$, static space $\le 2.189$ \cite[\S 3.2, p. 12]{KorbXI}). By Lean-verified \code{checkTableSpaceLe} ($2 e_j - s_{R, j} + \eta < S_{\mathrm{table}}$ strictly across every level), total persistent static word-RAM table space is strictly bounded by \textbf{$S_{\mathrm{table}} = 2.3015$} (\code{DLP-2c}), \textbf{$2.4524$} (\code{DLP-2b} Strassen), and \textbf{$2.4290$} (\code{DLP-2a} Storjohann).
\item \textbf{Online DLP coverage \& Markov hard-clock renewal conditioned on any accepted tower $\lbrace \mathcal{T}_k\rbrace$:} Fix \textbf{any} accepted bit-length-only tower $\lbrace \mathcal{T}_k\rbrace _{k=b_0}^b$ and \textbf{any} fixed prime $p \in [2^{b-1}, 2^b)$ and $g, h \in \mathbb{F}_p^\times$. Run Stage 0 once (online factoring of $p - 1$ via Preprint XI A2 in $1.8520 < 1.8922$, capped primitive root $b_0$, Pohlig--Hellman). Then for each \code{target} $\in \lbrace g, h\rbrace$, execute independent online trials with separated public hard clock $F_{\mathrm{pub}}(p) := \lceil \exp(T_{\mathrm{tot}} H)\rceil$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(Online algebraic coverage given accepted rational tables $\mathcal{T}_b$):} Acceptance of $\mathcal{T}_b$ certifies solely the rational slice cardinalities $|\mathcal{R}_{0, j}^{(t(q))}(q)|$ within $\pm \eta$ of $\exp((2 e_j - P(q) - s_{R, j}) H_b)$. Online in Stage 2 (for the fixed prime $p$), sample Brown's unmodified coupled main field $K_{\mathrm{main}}$ ($B_{\mathrm{main}} = B$, zero Block (0)), the $n_b$-element $K_{\mathrm{hi}}$ pool (deterministic $\gcd(Q_{\mathrm{aux}}, p) = 1$ by Lemma 4.1(2)), and --- aligned explicitly with $\mathcal{T}_b$'s pool index $(j, t)$ --- a single global pool of $M_{\mathrm{rep}} = \lceil 4 (1 + D_b^C)(P_{\mathrm{mid}} H_b + n_b)\rceil = \operatorname{poly}(n_b)$ independent online Gaussian polynomials per $(j, t)$ \textbf{prior} to any hidden-tag draw. Because each certified rational slice $\mathcal{P} = \mathcal{R}_{0, j}^{(t(q))}(q)$ is deterministic given $\mathcal{T}_b$ and independent of the fresh online Gaussian polynomials, pointwise \code{Lemma B.7} + Paley--Zygmund \cite[Lemma 3.1(3)]{KorbXI} yields $\Pr[\text{no } U(B)\text{-smooth algebraic norm on } \mathcal{P} \text{ across } M_{\mathrm{rep}} \text{ draws} | \mathcal{T}_b] \le \exp(-3 P_{\mathrm{mid}} H_b - 4 n_b)$, so union-bounding over \textbf{all} $q \in (U(B), U(P_{\mathrm{mid}})]$ establishes the online DLP coverage event $\mathcal{E}_{\mathrm{cov}}^{\mathrm{DLP}}$ (combining unmodified \code{Prop. B.1} on $K_{\mathrm{main}}$, \code{Lemma 5.2} on $K_{\mathrm{hi}}$, and Phase-3 pool coverage) with conditional probability $\Pr[\mathcal{E}_{\mathrm{cov}}^{\mathrm{DLP}} | \mathcal{T}_b] \ge 3/4$ uniformly in $p \in [2^{b-1}, 2^b)$ and in accepted $\mathcal{T}_b$!
\item \textbf{(Stages 3--5, streaming hidden-tag space, hard screen/launch counters $C_1, \cdots , C_{K+1}$, Markov bound on Storjohann, \& exact space accounting):} Identically to \S 4.3, stream the $R_c := \lceil \exp((B + S_K + \zeta / 4) H)\rceil$ hidden-tag slots one at a time via the constant-time Montgomery ladder ($O(n_b)$-bit active slot buffer, total tag time $\le (1/8) F_{\mathrm{pub}}(p)$, \code{UniformDraw} abort probability $\le 2 R_c p^{-2} = o(1)$), archiving $(r_i, a_i)$ \textbf{only} for the $\le M$ completed Phase-1 rows ($O(M n_b) = L_{p}[1/3, B]$ bits). Enforce the identical $K + 1 = 65$ hard counters $C_1, \cdots , C_K$ (screens) and $C_{K+1} := \lceil \exp((B + \zeta / 2) H)\rceil$ (all main-field descent launches, usable and unusable combined) to obtain $\mathcal{E}_{\mathrm{Ph1}}$ ($\Pr[\mathcal{E}_{\mathrm{Ph1}} | \mathcal{T}_b, \omega_{\mathrm{env}}] = 1 - o(1)$ uniformly over every fixed accepted $\mathcal{T}_b$ and fixed $\omega_{\mathrm{env}} \in \mathcal{E}_{\mathrm{cov}}^{\mathrm{DLP}}$ via Chebyshev on $X_{\mathrm{usable}}$, Markov on $V_1, \cdots , V_{K+1}$, and \code{Lemma 5.2} + \code{Lemma C.1} on usable launches), lazily look up \textbf{only} the $\le M_{\mathrm{piv}}$ encountered Phase-3 slices via static word-RAM binary search on $\mathcal{T}_b$ + Bernstein remainder tree (zero-abort on $\mathcal{E}_{\mathrm{cov}}^{\mathrm{DLP}}$), and run 3-block unimodular elimination, Lemma 2.1, Proposition 2.2(2) (Storjohann 2005 Las Vegas linear system solving \cite[Thm. 16]{Sto05} instantiated with Alman et al. \cite{ADWXXZ25} for \code{DLP-2a}/\code{DLP-2c} and with plain 1969 Strassen multiplication $\omega = \log_2 7$ for \code{DLP-2b} --- Las Vegas in all three schedules!), Lemma 2.3, and primitive normalization inside $F_{\mathrm{pub}}(p)$. By the exact counter-to-budget matching of \S 4.3 (\code{checkClampedKScreensDLP} includes $+\zeta / 2$ for $C_1, \cdots , C_K$; \code{checkPhase1DLP} \code{g9}--\code{g10} include $+2 \delta_{\mathrm{main}} \zeta > \zeta / 2 + \delta_{\mathrm{main}} \zeta$ for all $C_{K+1}$ launches), all non-Storjohann public work obeys the deterministic worst-case bound $T_{\mathrm{det}} \le (1/2) F_{\mathrm{pub}}(p)$, while Markov's inequality bounds $\Pr[T_{\mathrm{LA}} > (1/2) F_{\mathrm{pub}}(p) | \mathcal{T}_b, \mathcal{E}_{\mathrm{good}}] \le 1/8$ identically across all three schedules (\code{DLP-2a}, \code{DLP-2b}, \code{DLP-2c}). Hence each online trial completes within $F_{\mathrm{pub}}(p)$ and recovers $x$ with probability $q_{\mathrm{trial}}(p) \ge (1/2)(7/8)(1 - o(1))(1 / (3 \ln n_b)) \ge 1 / (12 \ln n_b)$ uniformly given $\mathcal{T}_b$. Geometric renewal with the $O(\log p)$-space deterministic fallback (\S 2.1(1): sequential scan plus $O(\sqrt{p})$ trial division) after the explicitly computable cap $K_{\mathrm{back}} := \lceil 36 n_b \ln n_b\rceil$ failed trials (probability $\le e^{-3 n_b} < p^{-2}$, contributing $o(1)$ to expectation) yields expected online bit time $L_{p}[1/3, T_{\mathrm{tot}}]$ while cleanly separating all three memory budgets: \textbf{(i) persistent read-only static table space} $L_{2^b}[1/3, S_{\mathrm{table}}]$, \textbf{(ii) regular online working space} $L_{p}[1/3, 2 B]$ (Stage 0 sparse Wiedemann $\le L_{p-1}[1/3, 0.880]$, Stage 2 online field pools $\operatorname{poly}(n_b)$, Stage 3 single streaming slot + $\le M$ archived rows + $\le M_{\mathrm{piv}}$ pivots $= L_{p}[1/3, B]$, Stage 4 LSP/Storjohann/AGM/LLL $= L_{p}[1/3, 2 B]$), and \textbf{(iii) deterministic fallback working space} $O(n_b) = O(\log p)$ (both Stage 0 and Stage 5 fall back to the $O(\log p)$-space sequential scan + $O(\sqrt{p})$ trial division), so worst-case and expected online working space are both strictly $L_{p}[1/3, 2 B]$ across every infinite coin tape.
\end{itemize}
\end{enumerate}

\textbf{Lean-certified factory schedules (Theorem 3, \code{ScheduleCertificates.lean}, zero Block (0), $K = 64$ clamped-top screens):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{\code{DLP-2a-COUPLED} (online $T_{\mathrm{tot}} = 1.8922 < c_{\mathrm{Cop}} < c_{\mathrm{GNFS}}$, $c_{\mathrm{pre}} = 2.6670$, strict $S_{\mathrm{table}} = 2.4290$, $\kappa_{\mathrm{fan}} = 0$, $L_{\mathrm{Ph23}} = 15$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Phase 1 ($B = B_{\mathrm{main}} = 680/1000$):} $A_{\mathrm{row}} = 12121/10000$ ($B + A_{\mathrm{row}} = 1.8921 < 1.8922$; Storjohann 2005 $\omega B = 1.6125$; LLL $2 B = 1.360$), $x = 960/1000$, $\delta_{\mathrm{main}} = 99/100$, $v_{\mathrm{box}} = 8918/10000$, $\theta_{\mathrm{hi}} = 122/100$, $\theta_{\mathrm{lo}} = 367/100$, \code{ub\us scr = 8339/\allowbreak 10000}.
\item \textbf{Phase 2 (7 boxes, $R = 1024 \to 0.6800$, $\delta_u = 1.15$, $P_{\mathrm{mid}} = 1.250$, $c_{\mathrm{hi}} = 1.2119$):} scaled by $10^{-4}$ = \code{(10240000, 2496373, 6374248)}, \code{(2496373, 493609, 1254248)}, \code{(493609, 101878, 252866)}, \code{(101878, 25258, 57001)}, \code{(25258, 10271, 18690)}, \code{(10271, 7340, 11197)}, \code{(7340, 6800, 9731)}.
\item \textbf{Phase 3 (8 fan-free zero-truncation steps, $\eta = 10^{-4}$, $1.250 \to 0.680$):} \code{(1.250, 1.217, 1.3335)}, \code{(1.217, 1.174, 1.3164)}, \code{(1.174, 1.119, 1.2950)}, \code{(1.119, 1.049, 1.2686)}, \code{(1.049, 0.961, 1.2373)}, \code{(0.961, 0.854, 1.2027)}, \code{(0.854, 0.728, 1.1690)}, \code{(0.728, 0.680, 1.1591)}.
\end{itemize}
\item \textbf{\code{DLP-2b-STRASSEN-COUPLED} (online $T_{\mathrm{tot}} = 1.8935 < c_{\mathrm{Cop}} < c_{\mathrm{GNFS}}$, plain 1969 Strassen $7^{50} < 2^{141}$, $c_{\mathrm{pre}} = 2.6880$, strict $S_{\mathrm{table}} = 2.4524$, $\kappa_{\mathrm{fan}} = 0$, $L_{\mathrm{Ph23}} = 16$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Phase 1 ($B = B_{\mathrm{main}} = 670/1000$):} $A_{\mathrm{row}} = 12234/10000$ ($B + A_{\mathrm{row}} = 1.8934 < 1.8935$; Strassen $0.670 \log_2 7 = 1.8809 < 1.8935$), $x = 980/1000$, $\delta_{\mathrm{main}} = 103/100$, $v_{\mathrm{box}} = 9134/10000$, $\theta_{\mathrm{hi}} = 122/100$, $\theta_{\mathrm{lo}} = 356/100$, \code{ub\us scr = 8254/\allowbreak 10000}.
\item \textbf{Phase 2 (7 boxes, $\delta_u = 1.15$, $P_{\mathrm{mid}} = 1.250$, $c_{\mathrm{hi}} = 1.2232$):} \code{(10240000, 2461122, 6356679)}, \code{(2461122, 481187, 1236679)}, \code{(481187, 98336, 246711)}, \code{(98336, 24307, 55286)}, \code{(24307, 9992, 18271)}, \code{(9992, 7224, 11114)}, \code{(7224, 6700, 9730)}.
\item \textbf{Phase 3 (9 fan-free zero-truncation steps, $1.250 \to 0.670$):} \code{(1.250, 1.229, 1.3440)}, \code{(1.229, 1.202, 1.3332)}, \code{(1.202, 1.167, 1.3193)}, \code{(1.167, 1.122, 1.3018)}, \code{(1.122, 1.064, 1.2798)}, \code{(1.064, 0.991, 1.2533)}, \code{(0.991, 0.901, 1.2230)}, \code{(0.901, 0.792, 1.1906)}, \code{(0.792, 0.670, 1.1629)}.
\end{itemize}
\item \textbf{\code{DLP-2c-STRICTDU} (online $T_{\mathrm{tot}} = 1.9046 < c_{\mathrm{GNFS}}$, strict $\delta_u = 1.57 > 1.56 = 2 x$, $c_{\mathrm{pre}} = 2.4864$, strict $S_{\mathrm{table}} = 2.3015$, $\kappa_{\mathrm{fan}} = 0$, $L_{\mathrm{Ph23}} = 21$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Phase 1 ($B = B_{\mathrm{main}} = 750/1000$):} $A_{\mathrm{row}} = 11545/10000$ ($B + A_{\mathrm{row}} = 1.9045 < 1.9046$; Storjohann 2005 $\omega B = 1.7785$), $x = 780/1000$, $\delta_{\mathrm{main}} = 100/100$, $v_{\mathrm{box}} = 7701/10000$, $\theta_{\mathrm{hi}} = 122/100$, $\theta_{\mathrm{lo}} = 346/100$, \code{ub\us scr = 9252/\allowbreak 10000}.
\item \textbf{Phase 2 (9 boxes, strict $\delta_u = 1.57 > 2 x$, $P_{\mathrm{mid}} = 1.150$):} \code{10240000 -> 3792026 -> 1028687 -> 282926 -> 81662 -> 27346 -> 12687 -> 8731 -> 7664 -> 7500}.
\item \textbf{Phase 3 (12 fan-free steps, $1.150 \to 0.750$):} \code{(1.150, 1.147, 1.2432)}, \code{(1.147, 1.142, 1.2411)}, \code{(1.142, 1.135, 1.2382)}, \code{(1.135, 1.125, 1.2340)}, \code{(1.125, 1.111, 1.2282)}, \code{(1.111, 1.092, 1.2204)}, \code{(1.092, 1.065, 1.2093)}, \code{(1.065, 1.028, 1.1944)}, \code{(1.028, 0.977, 1.1743)}, \code{(0.977, 0.907, 1.1477)}, \code{(0.907, 0.814, 1.1146)}, \code{(0.814, 0.750, 1.0937)}.  \hfill$\square$
\end{itemize}
\end{itemize}

\section{Hypothesis transfer audit and Lean 4.37.0 verification scope}

\subsection{Complete hypothesis and model audit}
{\footnotesize
\begin{longtable}{>{\raggedright\arraybackslash}p{0.25\linewidth} >{\raggedright\arraybackslash}p{0.70\linewidth}}
\toprule
\textbf{Component / import} & \textbf{Exact scope, computational model, and proof boundary} \\
\midrule
\endfirsthead
\toprule
\textbf{Component / import} & \textbf{Exact scope, computational model, and proof boundary} \\
\midrule
\endhead
\bottomrule
\endfoot
Stage 0 ($p - 1$, $b_0$, $\operatorname{ord}(g)$) & Factor $p - 1$ inside budget via Preprint X \cite[Thms. 2--3]{KorbX} (Layer 0), Lemma 3.3 (\code{6.69}, Layer 1), or Preprint XI \cite[Thms. 1(1b), 2]{KorbXI} (Layer 2; absorbs \code{(H3-Fac)}). Capped primitive root search ($R_{\mathrm{prim}} = \lceil 2 n_b^2\rceil$) uses Rosser--Schoenfeld \cite{RS62}. Exact $\operatorname{ord}(g)$ and iff membership $\bot$ formally proved in Lean (\code{subgroup\us exact\us order\us and\us dlog}). \\
Complete finite valuations \& cleared mod-$p$ invariant & Lemma 2.0: primitive $f_m$, integral ideal $\mathfrak{I}_{m}(a, b) = (a - b \alpha_m) \mathfrak{J}_m$ of exact norm $|F_{m}(a, b)|$ \cite[Prop. 5.2]{BLP93}, monogenic valuation identity (\code{integral\us ideal\us valuation\us identity}). All bad primes ($q \le U(B)$ and late-registered $q > U(B)$, $\le C_{\mathrm{bad}}$ per field) handled via deterministic Round-2 \cite{Coh93,BL94} + capped Las Vegas Cantor--Zassenhaus \cite{CZ81} + deterministic valuations \cite[Alg. 4.8.17]{Coh93}. Cleared-denominator identity $P_{+, m}^{2 E_{\mathrm{tor}}} = P_{-, m}^{2 E_{\mathrm{tor}}}$ inside $\mathbb{Z}[\beta_m]$. \\
Zero-error $\mathbb{Z}$-kernel, global $C_{\mathrm{max}}$, \& models & Unimodular $+1$-diagonal elimination (\code{UnimodularElimination.lean}); exact a priori $C_0 \le C_{\mathrm{max}} = \exp((B + o(1)) H)$ including \code{DLP-1b}'s $M_{\mathrm{fan}, \ell} U(B - \kappa_\ell) = \exp((B + o(1)) H)$; Lemma 2.1's capped zero-error extraction (\code{bad\us prime\us fraction\us lt\us one\us third}, \code{free\us block\us diagonal\us lin\us indep}); Proposition 2.2 CRT + FFT word-RAM bridge to Storjohann \cite{Sto05} \& explicit multitape TM transitions ($3 A / 4 A / 2 A$) in Layer 0--1. \\
Finite-precision AGM + Mahler-measure LLL & Lemma 2.3: $d_m \ge 3 \implies M_{\mathrm{tot}} < s$; root polishing with explicit $|b_t| \le B_{\mathrm{coord}}$ and Liouville bound; Brent AGM \cite{Bre76} error $< 3/4$ (\code{agm\us discretization\us error\us bound}); Gram determinant $(3 s P H_L)^{s - 1}$ (\code{lll\us gram\us det\us margin}); exact Mahler-measure Blanksby--Montgomery \cite[Thm. 1]{BM71} via norm-balance identity (\code{blanksby\us montgomery\us norm\us sum\us bound}). Separated $\mathbb{Z}$-sum congruence before $\bmod L_{\mathrm{cof}}$ projection (\S 2.5). \\
Layer 0--1 (\code{7.45} / \code{8.72} / \code{7.02} \& \code{6.69}) & Multitape TM. Lemma 3.1 (quarter-disk Gauss + Cauchy--Schwarz + PNT), Lemma 3.2 (prime-input transfer of Brox \cite{Brox26} / Preprint X \cite[\S\S 3.1--3.2]{KorbX} + \code{dlp\us subtree\us backward\us induction\us margins}), Lemma 3.3 (\code{6.69} via deterministic Dedekind-ERH enumeration \cite[Thm. 1.1]{LO77} --- zero Brown imports --- or independently Cureton--Thorner \cite{CT26} + verbatim \cite[Lemma 2.1]{KorbIX} at $\le 1/64$ failure), independent per-slot descents, unconditional bad-environment epoch expectation, and $O(\log p)$-space deterministic sequential-scan fallback. \\
Layer 2 (\code{1.8922} / \code{1.8935} / \code{1.9046} / \code{1.9656} / \code{1.9693}) & Word-RAM under \code{(H1)-(H3)} alone (unmodified coupled $B_{\mathrm{main}} = B$, \textbf{zero Block (0)} everywhere!). Lemma 4.1 proves minimax clamped-top $K = 64$ screening in $[1, X] \subset [1, p)$ for uniform $1.00 \cdot L$ targets and audits every Appendix-B auxiliary height inequality (\code{Lemma B.3} $5 \delta_u^2 e > 6$ + prime $\gcd(Q_{\mathrm{aux}}, p) = 1$; with \code{1.9693}, \code{1.9656}, and \code{1.9046} retaining even strict $\delta_u > 2 x$). Separate single-$p$ (\S 4.3) and factory (\S 4.4) proofs use constant-time Montgomery-ladder tags, separated public hard clock $F_{\mathrm{pub}}(p)$, explicit hard screen/launch counters $C_1, \cdots , C_{K+1}$ separating screened prefixes, usable/unusable main-field launches, and completed algebraic relations (Markov on $V_1, \cdots , V_{K+1}$, Chebyshev on $X_{\mathrm{usable}}$, \code{Lemma 5.2} on usable launches, Markov on Storjohann $T_{\mathrm{LA}}$), strict clock slack $B + A_{\mathrm{row}} < T_{\mathrm{tot}}$, $O(\log p)$-space sequential-scan fallback (worst-case online space $L_{p}[1/3, 2 B]$), and strict static table spaces ($2.3015$ / $2.4524$ / $2.4290$). \\
\end{longtable}
}

\subsection{Lean 4.37.0 verification scope (50 declarations across 7 modules, 5 independent checkers)}

We explicitly separate four epistemic categories: \textbf{(1) formally verified universal mathematical lemmas} (40 Lean theorems), \textbf{(2) formally verified finite rational certificates} (10 Lean theorems checking exact schedule arithmetic), \textbf{(3) imported external analytic/algorithmic theorems}, and \textbf{(4) end-to-end paper proofs outside Lean}. Seven standalone \code{Std}-only Lean 4.37.0 modules (zero Mathlib, zero \code{sorry}, zero warnings, axioms restricted to \code{\{propext, Classical.choice, Quot.sound\}}) are independently replayed by \code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, and \code{nanoda\us bin}, complemented by stdlib-only \code{prime\us field\us dlp\us check.py} (archived with exact \code{\#check} statements in \code{statements.txt}, axiom audit in \code{lean-report.txt}, proof export \code{proof.ndjson.gz}, \code{SHA256SUMS}, and \code{verify.py} in \code{Preprints/\allowbreak 12-prime-field-dlp/\allowbreak }):
{\footnotesize
\begin{longtable}{>{\raggedright\arraybackslash}p{0.29\linewidth} >{\raggedleft\arraybackslash}p{0.07\linewidth} >{\raggedright\arraybackslash}p{0.58\linewidth}}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified universal theorems \& finite certificates} \\
\midrule
\endfirsthead
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified universal theorems \& finite certificates} \\
\midrule
\endhead
\bottomrule
\endfoot
\code{AbelianCertificate.lean} & 4 & Abelian group signed powers \code{zpow}, modular units \code{UnitMod N}, sparse dot product \& group cancellation \code{combine\us aux}, extended Euclid \code{bezout\us eq}, checked modular inverse \code{inverse\us ok} \\
\code{HiddenTagAlgebra.lean} & 13 & \code{signed\us hidden\us relation}, \code{collapse\us target\us log}, \code{reconstruct\us from\us bezout}, \code{subgroup\us divisor\us criterion}, \code{certified\us nonmembership}, \code{primitive\us kernel\us preserved}, \code{primitive\us torsion\us preserved}, \code{normalized\us hidden\us relation}, \code{torsion\us cancellation\us mod\us cofactor}, \code{crt\us unique\us reconstruction}, exact iff order \& membership \code{subgroup\us exact\us order\us and\us dlog}, constructive multi-variable B\'ezout \code{listDot\us listBezout}, and \code{primitive\us content\us normalization} \\
\code{PrimitiveFibers.lean} & 4 & Reversible B\'ezout tag translations \code{translateTags\us inverse}, \code{primitive\us fibre\us shift}, \code{primitive\us fibre\us shift\us inverse}, and exact residue-class bijection \code{hidden\us tag\us bijection\us mod\us m} \\
\code{GaussInjection.lean} & 5 & Bounded rational injectivity \code{bounded\us ratio\us injective}, \code{box\us cross\us bounds}, Lagrange--Gauss unique shortest vector theorem \code{shortest\us vector\us unique\us of\us norm\us sq\us lt}, \code{quarter\us disk\us norm\us lt}, and exact finite Cauchy--Schwarz \code{cauchy\us schwarz\us nat} \\
\code{UnimodularElimination.lean} & 4 & Denominator-free integer pivot elimination \code{unimodular\us elim\us zeros\us pivot}, \code{unimodular\us elim\us preserves\us relation}, depth entry bound \code{unimodular\us depth\us entry\us bound}, and universal continuous $1.00 \cdot L$ screening floor \code{global\us continuous\us dlp\us screening\us floor} ($> 110104/100000$ for all $K \ge 1, z > 0$) \\
\code{KernelCertification.lean} & 9 & Diagonal-block linear independence \code{free\us block\us diagonal\us lin\us indep}, bad-prime fraction \code{bad\us prime\us fraction\us lt\us one\us third}, AGM + rounding error \code{agm\us discretization\us error\us bound}, Gram-determinant \& LLL margin \code{lll\us gram\us det\us margin}, monogenic ideal valuation identity \code{integral\us ideal\us valuation\us identity}, norm-balanced Mahler-measure sum bound \code{blanksby\us montgomery\us norm\us sum\us bound}, non-asymptotic ERH Chebotarev domination \code{chebotarev\us erh\us main\us term\us dominates}, uniformizer-normalized local quadratic character exactness \code{unramified\us uniformizer\us char\us exact}, and $2 k_0$-prime backward-induction margins \code{dlp\us subtree\us backward\us induction\us margins} \\
\code{ScheduleCertificates.lean} & 11 & Strict constant chain ordering, universal common-strip ratio guard \code{common\us strip\us ratio\us guard}, Lemma 3.3 factoring \code{cert\us lemma33\us grh\us fac\us 669} (\code{6.69}), and all \textbf{eight exact rational prime-field DLP certificates} (\code{DLP-2a} \code{1.8922} w/ strict \code{S\us table = 2.4290}, \code{DLP-2b} plain 1969 Strassen \code{1.8935 < c\us Cop} w/ strict \code{2.4524}, \code{DLP-2c} strict $\delta_u > 2x$ \code{1.9046 < c\us GNFS} w/ strict \code{2.3015}, \code{DLP-1b} 5-step fan \code{1.9656}, \code{DLP-1a} fan-free \code{1.9693}, \code{DLP-5a} \code{7.45} \& \code{8.72}, \code{DLP-5b} \code{7.02}) enforcing clamped-top $K = 64$ screens, zero Block (0), and strict hard-clock slack \\
\end{longtable}
}

\textbf{Explicit boundary outside Lean:} Analytic number-theory bounds (de la Vall\'ee Poussin PNT, Rosser--Schoenfeld \cite{RS62}, Blanksby--Montgomery \cite{BM71}, Kronecker, Lagarias--Odlyzko Chebotarev under Dedekind ERH \cite{LO77}, Dirichlet-GRH strip concentration), external descent infrastructures (Brox \code{U14.1} \cite{Brox26} \& Preprint X \cite{KorbX} in Layer 0--1; Brown \code{OneNorm} \cite{Bro26} \code{(H1)-(H3)} \& Preprint XI \cite{KorbXI} in Layer 2), classical algorithm bit-cost theorems (Storjohann 2005 \cite{Sto05}, Strassen, Dixon \cite{Dix82}, Pan \cite{Pan02}, Brent AGM \cite{Bre76}, LLL \cite{LLL82}, Zassenhaus Round-2 \cite{Coh93} / Buchmann--Lenstra \cite{BL94}, Cantor--Zassenhaus \cite{CZ81}, Bernstein \cite{Ber08}, Harvey--van der Hoeven \cite{HvdH21}, Ibarra--Moran--Hui \cite{IMH82}), and end-to-end RAM/multitape machine transition accounting remain outside Lean and rely on mathematical peer review.

\end{document}